\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{76910ece9923d916faf6dc0730dd2ecb851d56edc28274d5128a63230ace632f}
\newcommand{\revB}{3ecd56268dc18fc4e6856cf82266a66eb2983acf9a022cd0a342f4eb9e0ac979}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Zm}[1]{\mathbb Z/#1\mathbb Z}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\sqn}[1]{\lVert #1\rVert^{2}}
\newcommand{\fro}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\ct}[1]{{#1}^{\ast}}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\iu}{\mathrm i}
\newcommand{\Rext}{[0,\infty]}
\newcommand{\om}[1]{\omega_{#1}}

\newcommand{\Id}{I}
\newcommand{\bamp}[1]{\beta_{#1}}
\newcommand{\hamp}{\eta}
\newcommand{\famp}{\chi}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ad}{Ad}

\newcommand{\Mat}[1]{\mathrm M_{#1}}
\newcommand{\Matr}[2]{\mathrm M_{#1\times #2}}
\newcommand{\Op}[1]{\operatorname{Op}(#1)}
\newcommand{\Map}[2]{\operatorname{Map}(#1,#2)}
\newcommand{\munit}[2]{E_{#1#2}}
\DeclareMathOperator{\emb}{emb}
\DeclareMathOperator{\tranc}{tr_{anc}}

\newcommand{\LOs}{\mathrm{LO}^{\star}}
\newcommand{\SEPs}{\mathrm{SEP}^{\star}}
\newcommand{\LOpm}{\mathrm{LO}^{\pm}}
\newcommand{\LOCC}{\mathrm{LOCC}}
\newcommand{\LOCCp}{\mathrm{LOCC}^{\circ}}
\newcommand{\gam}[2]{\gamma_{#1}(#2)}

\newcommand{\TI}[2]{I_{#1,#2}}
\DeclareMathOperator{\zs}{zs}
\newcommand{\Pzs}[2]{P_{#1,#2}}
\newcommand{\Uzs}[2]{\mathcal U_{#1,#2}}
\newcommand{\Pch}[1]{\mathcal P_{#1}}
\newcommand{\Tgt}{I_{3,3}}
\newcommand{\zph}[2]{z_{#1}(#2)}
\newcommand{\Uph}{U_{\mathrm{ph}}}
\newcommand{\cUph}{\mathcal U_{\mathrm{ph}}}

\newcommand{\Phimsg}{\Phi_{\mathrm{msg}}}
\newcommand{\Msg}{\mathcal M}
\newcommand{\rmsg}{r_{\Msg}}
\newcommand{\wtr}{t}
\newcommand{\wph}{F}
\newcommand{\wit}{W}
\newcommand{\wrob}{W'}
\DeclareMathOperator{\dhalf}{dh}
\DeclareMathOperator{\pcoef}{pc}
\DeclareMathOperator{\nrmA}{n_A}
\DeclareMathOperator{\nrmB}{n_B}
\DeclareMathOperator{\ptrace}{T}
\DeclareMathOperator{\pov}{O}

\newcommand{\mes}[1]{\Phi_{#1}}
\newcommand{\phv}[1]{\varphi_{#1}}
\DeclareMathOperator{\tgt}{tgt}
\DeclareMathOperator{\amp}{amp}
\DeclareMathOperator{\lift}{lift}
\newcommand{\piK}{\textstyle\bigotimes}

\DeclareMathOperator{\trB}{tr_B}

\title{The advantage of classical communication in quantum circuit cutting}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{The advantage of classical communication in quantum circuit cutting}

\hypersetup{
  pdftitle={The advantage of classical communication in quantum circuit cutting},
  pdfauthor={Yifeng Li},
  pdfsubject={Classical communication can strictly lower the quasiprobability cost of cutting a bipartite unitary, even against local operations whose measurement outcomes are combined by joint classical postprocessing (LO-star). For integers d, k >= 1 let P be the k-th tensor power of the unitary on C\textasciicircum(d+1) x C\textasciicircum(d+1) that exchanges e\_0 x e\_i and e\_i x e\_0 for 1 <= i <= d and fixes every other computational-basis vector. Every LO-star decomposition of X -> P X P* has weight at least (d+1)\textasciicircum(2k), and there is a decomposition of weight 2(4d)\textasciicircum k - 1 into LOCC channels with finitely many rounds and finitely many outcomes in each round; the second bound is the smaller one exactly when d >= 6 for k = 1, and for all large k exactly when d >= 2. An explicit eight-qubit diagonal unitary with fourth roots of unity as phases has LOCC cost and signed separable (SEP-star) cost 7 and LO-star cost at least 7 + 2\textasciicircum(-16). This answers in the affirmative Question 1 of Schmitt, Piveteau and Sutter, whether LOCC is strictly more powerful than local operations for circuit cutting, which they answer in the negative for two-qubit gates and for several two-qubit gates in parallel. Conversely, for input dimensions a, b >= 1 the signed local (LO-plus-minus) cost of every bipartite map is at most min\{ab, 16(a+b)\} times its SEP-star cost, and for equal input and output systems the LO-star cost is at most min\{ab, 16(a+b)\} times the LOCC cost. For n >= 1, on C\textasciicircum n x C\textasciicircum n the supremum of the LO-star cost divided by the LOCC cost over the maps of finite nonzero LOCC cost lies between n and 32n. The proof of the bound 16(a+b) uses a weighted partition theorem of Bownik for positive semidefinite matrices of higher rank, from the line of work of Marcus, Spielman and Srivastava. All results are formalised in Lean 4.},
  pdfkeywords={circuit cutting, quasiprobability decomposition, local operations and classical communication, separable operations, real stable polynomials, mixed characteristic polynomials, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Classical communication can strictly lower the quasiprobability cost of cutting a bipartite
unitary, even against local operations whose measurement outcomes are combined by joint classical
postprocessing ($\LOs$). For integers $d,k\ge1$ let $P$ be the $k$-th tensor power of the unitary
on $\C^{d+1}\otimes\C^{d+1}$ that exchanges $e_0\otimes e_i$ and $e_i\otimes e_0$ for
$1\le i\le d$ and fixes every other computational-basis vector. Every $\LOs$ decomposition of
$X\mapsto PX\ct P$ has weight at least $(d+1)^{2k}$, and there is a decomposition of weight
$2(4d)^k-1$ into LOCC channels with finitely many rounds and finitely many outcomes in each round;
the second bound is the smaller one exactly when $d\ge6$ for $k=1$, and for all large $k$ exactly
when $d\ge2$. An explicit eight-qubit diagonal unitary with fourth roots of unity as phases has
LOCC cost and signed separable ($\SEPs$) cost $7$ and $\LOs$ cost at least $7+2^{-16}$. This
answers in the affirmative Question~1 of Schmitt, Piveteau and Sutter, whether LOCC is strictly more
powerful than local operations for circuit cutting, which they answer in the negative for two-qubit
gates and for several two-qubit gates in parallel. Conversely, for input dimensions $a,b\ge1$ the signed local ($\LOpm$) cost of
every bipartite map is at most $\min\{ab,16(a+b)\}$ times its $\SEPs$ cost, and for equal input and
output systems the $\LOs$ cost is at most $\min\{ab,16(a+b)\}$ times the LOCC cost. For $n\ge1$, on
$\C^n\otimes\C^n$ the supremum of the $\LOs$ cost divided by the LOCC cost over the maps
of finite nonzero LOCC cost lies between $n$ and $32n$. The proof of the bound
$16(a+b)$ uses a weighted partition theorem of Bownik for positive semidefinite matrices of higher
rank, from the line of work of Marcus, Spielman and Srivastava. All results are formalised in
Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Cutting a bipartite operation}\label{sec:intro-context}

Let a quantum operation $\mathcal N$ act on a system shared by two parties, Alice and Bob, let $S$
be a class of operations that the two parties can carry out on their parts separately, and let
$\mathcal N=\sum_tc_tG_t$ with real coefficients $c_t$ and $G_t\in S$. Suppose that each $G_t$
admits an implementation with an estimator bounded in absolute value by one, including any
classical postprocessing. As Brenner, Piveteau and Sutter explain
\cite[equation~(2.1), p.~5]{BrennerPiveteauSutter2023}, sampling $t$ with probability
$\abs{c_t}/\sum_s\abs{c_s}$ gives an unbiased estimator bounded by $\sum_s\abs{c_s}$, and the usual
worst-case bound on the number of samples for fixed additive accuracy and confidence scales with
the square of this weight. This is an upper bound on the sampling
requirement of the quasiprobability simulation of $\mathcal N$, or circuit cutting. The $S$-cost of
$\mathcal N$ is the infimum
\[
\gam S{\mathcal N}=\inf\Bigl\{\textstyle\sum_t\abs{c_t} : \mathcal N=\sum_tc_tG_t,\ c_t\in\R,\ G_t\in S\Bigr\}\in\Rext
\]
over finite decompositions, with $\gam S{\mathcal N}=\infty$ if there is none
\cite[Definition~2.2, p.~5]{PiveteauSchmittSutter2025}. In the literature it is also called the
gamma factor or quasiprobability extent; the sampling overhead is its square. In this paper maps
are functions between spaces of complex matrices indexed by finite sets, with no linearity assumed,
and every decomposition identity is required for every complex matrix (\cref{sec:defs} and
\cref{def:cost}).

The classes compared are the following (\cref{sec:defs-classes}). In $\LOs$ (local operations with
side information) Alice and Bob each apply an instrument with countably many outcomes $i$ and $j$,
with a common finite bound on the number of Kraus operators per outcome, without communication, and
the outcome pair is weighted by a real number $a_{ij}$ with $\abs{a_{ij}}\le1$ (\cref{def:lostar}).
In $\SEPs$ the weights $s_i$, $\abs{s_i}\le1$, are attached to the countably many outcomes of a
separable instrument, whose Kraus operators are products $P\otimes Q$, again with a common finite
bound on their number per outcome (\cref{def:sepstar}). The class $\LOpm$ consists of the products
$(\mathcal P-\mathcal Q)\otimes(\mathcal R-\mathcal S)$ of differences of local operations given
by finite Kraus families, with $\mathcal P+\mathcal Q$ and $\mathcal R+\mathcal S$ trace
preserving (\cref{def:signed-lo}). The class $\LOCC$ consists of the LOCC channels with finitely
many rounds and finitely many outcomes in each round. A protocol consists of finitely many local
instruments with finite outcome sets, each chosen according to the earlier outcomes (classical
feed-forward), followed by a product channel, which the explicit protocols count as a round; the parties may use ancillas prepared in a pure
product state, which are traced out at the end (\cref{def:locc-protocol,def:anc,def:locc-channel}).
For square maps, $\LOpm\subseteq\LOs$ (\cref{prop:locc-sep}(e)) and $\LOCC\subseteq\SEPs$
(\cref{prop:locc-sep}(b)), so that $\gam{\LOs}{\mathcal N}\le\gam{\LOpm}{\mathcal N}$ and
$\gam{\SEPs}{\mathcal N}\le\gam{\LOCC}{\mathcal N}$ (\cref{prop:locc-sep}(f)). We call
$\gam{\LOs}{\mathcal N}$ the local cost and $\gam{\LOCC}{\mathcal N}$ the communication-assisted
cost of $\mathcal N$. How these classes relate to the definitions of the literature is said in
\cref{sec:intro-classes}.

The question studied here is whether classical communication between the two parties lowers the
cost of cutting a bipartite unitary, that is, whether some unitary $U$ has
$\gam{\LOCC}{\Ad_U}<\gam{\LOs}{\Ad_U}$, and how large the ratio of the two costs can be. The
earlier work is discussed in \cref{sec:intro-earlier}.

\subsection{Main results}\label{sec:intro-results}

The first two theorems give unitaries for which classical communication lowers the cost
(\cref{def:zero-swap,def:controlled-phase}). For $d,k\in\N$ let
$I_{d,k}=\nset{d+1}^{\nset k}$, the set of functions from $\nset k$ to $\nset{d+1}$. The matrix
$\Pzs dk$ acts on $(\C^{d+1}\otimes\C^{d+1})^{\otimes k}\cong\C^{\TI dk}\otimes\C^{\TI dk}$, with
Alice holding the first factor and Bob the second factor of every copy; it is the $k$-th tensor
power of the matrix on $\C^{d+1}\otimes\C^{d+1}$ that exchanges $e_0\otimes e_i$ and
$e_i\otimes e_0$ for $1\le i\le d$ and fixes the other basis vectors, and
$\Uzs dk(X)=\Pzs dkX\ct{\Pzs dk}$ (\cref{def:zero-swap}).

\begin{theorem}\label{thm:zeroswap}
\begin{enumerate}[label=(\alph*)]
\item Let $d,k\ge1$ be integers, $m\in\N$, $c_0,\dots,c_{m-1}\in\R$ and
$G_0,\dots,G_{m-1}\in\Op{\TI dk\times\TI dk}$ with $G_t\in\LOs$ for every $t$, such that
$\Pzs dkX\ct{\Pzs dk}=\sum_{t\in\nset m}c_tG_t(X)$ for every $X\in\Mat{\TI dk\times\TI dk}$. Then
$d^{2k}\le\sum_{t\in\nset m}\abs{c_t}$.
\item Let $d,k\ge1$ be integers. There are $m\in\N$, $c_0,\dots,c_{m-1}\in\R$ and LOCC channels
$\Lambda_0,\dots,\Lambda_{m-1}\in\Op{\TI dk\times\TI dk}$ such that
$\Pzs dkX\ct{\Pzs dk}=\sum_{t\in\nset m}c_t\Lambda_t(X)$ for every
$X\in\Mat{\TI dk\times\TI dk}$ and $\sum_{t\in\nset m}\abs{c_t}=2(4d)^k-1$.
\item For all $d,k\in\N$, $d^{2k}\le\gam{\LOs}{\Uzs dk}$, and for all integers $d\ge1$ and all
$k\in\N$, $\gam{\LOCC}{\Uzs dk}\le2(4d)^k-1$.
\end{enumerate}
\end{theorem}

Parts (a) and (b) are proved in \cref{thm:zs-lower,thm:zs-upper}, part (a) for all $d,k\in\N$
and part (b) for $d\ge1$ and every $k\in\N$. The matrix $\Pzs dk$ is the identity whenever
$dk=0$.

\begin{corollary}\label{cor:zs-range}
\begin{enumerate}[label=(\alph*)]
\item Let $d,k,m\in\N$, $c_0,\dots,c_{m-1}\in\R$ and
$G_0,\dots,G_{m-1}\in\Op{\TI dk\times\TI dk}$ with $G_t\in\LOs$ for every $t$, such that
$\Pzs dkX\ct{\Pzs dk}=\sum_{t\in\nset m}c_tG_t(X)$ for every $X\in\Mat{\TI dk\times\TI dk}$. Then
$(d+1)^{2k}\le\sum_{t\in\nset m}\abs{c_t}$.
\item For all $d,k\in\N$, $(d+1)^{2k}\le\gam{\LOs}{\Uzs dk}$.
\item For integers $d,k\ge1$, $2(4d)^k\le(d+1)^{2k}$ if and only if $d\ge6$, or $d\in\{4,5\}$ and
$k\ge2$, or $d=3$ and $k\ge3$, or $d=2$ and $k\ge6$.
\item For integers $d,k\ge1$ that satisfy the condition of part (c),
$\gam{\LOCC}{\Uzs dk}<\gam{\LOs}{\Uzs dk}$.
\end{enumerate}
\end{corollary}

Part (a) is proved in \cref{sec:zs-lower}. For integers $d,k\ge1$ both $2(4d)^k-1$ and
$(d+1)^{2k}$ are integers, so the inequality $2(4d)^k-1<(d+1)^{2k}$ between the bounds of
\cref{thm:zeroswap}(b) and of part (a) is the inequality of part (c); \cref{tab:zs-thresholds}
lists for each $k$ the least $d$ from which on it holds, and for a fixed $d\ge1$ it holds for all
sufficiently large $k$ exactly when $d\ge2$. Moreover, for every fixed $k\ge1$ as $d$ grows, and
for every fixed $d\ge5$ as $k$ grows, $\gam{\LOs}{\Uzs dk}$ is eventually at least every fixed
nonnegative multiple of $\gam{\LOCC}{\Uzs dk}$.
Indeed, for $M\ge0$, \cref{thm:zeroswap}(c) gives
$M\gam{\LOCC}{\Uzs dk}\le M\cdot2(4d)^k\le d^{2k}\le\gam{\LOs}{\Uzs dk}$ as soon as
$2M\cdot4^k\le d^k$, which holds for all large $d$ when $k$ is fixed and, for $d\ge5$, for all
large $k$.

\begin{table}[ht]
\centering
\begin{tabular}{lcccc}
\hline
number of copies $k$ & $1$ & $2$ & $3,4,5$ & $k\ge6$\\
least $d$ with $2(4d)^k-1<(d+1)^{2k}$ & $6$ & $4$ & $3$ & $2$\\
\hline
\end{tabular}
\caption{For integers $d,k\ge1$, the inequality $2(4d)^k-1<(d+1)^{2k}$ between the bounds of
\cref{thm:zeroswap}(b) and \cref{cor:zs-range}(a) holds exactly when $d$ is at least the entry for
$k$.}
\label{tab:zs-thresholds}
\end{table}

The second family consists of one map on $\C^4\otimes\C^{64}$. Bob's index set
$\Tgt=\nset4^{\nset3}$ consists of the $64$ triples $w=(w(0),w(1),w(2))$ with entries in $\nset4$,
and $\Uph$ is the diagonal matrix with the entry $\zph jw=\iu^{n_j}$ at $(j,w)$, where
$(n_0,n_1,n_2,n_3)=(0,w(0),w(1),w(2))$; thus $\Uph(e_j\otimes e_w)=\zph jw\,e_j\otimes e_w$, and
$\cUph(X)=\Uph X\ct\Uph$ (\cref{def:controlled-phase}).

\begin{theorem}\label{thm:cphase}
\begin{enumerate}[label=(\alph*)]
\item Every LOCC channel $G\in\Op{\nset4\times\Tgt}$ is in $\SEPs$.
\item There are $m\in\N$, $c_0,\dots,c_{m-1}\in\R$ and LOCC channels
$\Lambda_0,\dots,\Lambda_{m-1}\in\Op{\nset4\times\Tgt}$ such that
$\Uph X\ct\Uph=\sum_{t\in\nset m}c_t\Lambda_t(X)$ for every $X\in\Mat{\nset4\times\Tgt}$ and
$\sum_{t\in\nset m}\abs{c_t}=7$.
\item Let $m\in\N$, $c_0,\dots,c_{m-1}\in\R$ and $G_0,\dots,G_{m-1}\in\Op{\nset4\times\Tgt}$ with
$G_t\in\SEPs$ for every $t$, such that $\Uph X\ct\Uph=\sum_{t\in\nset m}c_tG_t(X)$ for every
$X\in\Mat{\nset4\times\Tgt}$. Then $7\le\sum_{t\in\nset m}\abs{c_t}$.
\item Let $m\in\N$, $c_0,\dots,c_{m-1}\in\R$ and $G_0,\dots,G_{m-1}\in\Op{\nset4\times\Tgt}$ with
$G_t\in\LOs$ for every $t$, such that $\Uph X\ct\Uph=\sum_{t\in\nset m}c_tG_t(X)$ for every
$X\in\Mat{\nset4\times\Tgt}$. Then $7+2^{-16}\le\sum_{t\in\nset m}\abs{c_t}$.
\item $\gam{\SEPs}{\cUph}=\gam{\LOCC}{\cUph}=7$, $7+2^{-16}\le\gam{\LOs}{\cUph}$ and
$\gam{\LOCC}{\cUph}<\gam{\LOs}{\cUph}$.
\end{enumerate}
\end{theorem}

Part (a) is the case $A=\nset4$, $B=\Tgt$ of \cref{prop:locc-sep}(b).

The remaining theorems bound the advantage of classical communication for every map. Throughout,
$A$, $B$, $A'$ and $B'$ are finite sets with $a=\card A$ and $b=\card B$, and products in $\Rext$
follow the convention $0\cdot\infty=0$.

\begin{theorem}\label{thm:product}
Let $A$ and $B$ be nonempty. For every $\mathcal N\in\Map{A\times B}{A'\times B'}$,
\[
\gam{\LOpm}{\mathcal N}\le\min\{ab,16(a+b)\}\,\gam{\SEPs}{\mathcal N}.
\]
\end{theorem}

The factor $16(a+b)$ is smaller than $ab$ only if $a\ge17$ and $b\ge17$, and for $a=b$ exactly
when $a\ge33$: for all $a,b\in\N$, $16(a+b)<ab$ implies $a,b\ge17$, and $32a<a^2$ if and only if
$a\ge33$.

\begin{theorem}\label{thm:ratio}
\begin{enumerate}[label=(\alph*)]
\item Let $A$ and $B$ be nonempty. For every $\mathcal N\in\Op{A\times B}$,
\[
\gam{\LOs}{\mathcal N}\le\min\{ab,16(a+b)\}\,\gam{\LOCC}{\mathcal N}.
\]
\item For every integer $d\ge1$, $\gam{\LOCC}{\Pch d}\le8d-1$ and $d^2\le\gam{\LOs}{\Pch d}$.
\item For finite sets $A$ and $B$ let
\[
\rho(A,B)=\sup\Bigl\{\frac{\gam{\LOs}{\mathcal N}}{\gam{\LOCC}{\mathcal N}} :
\mathcal N\in\Op{A\times B},\ 0<\gam{\LOCC}{\mathcal N}<\infty\Bigr\}\in\Rext,
\]
with $x/y=x\cdot y^{-1}$ in $\Rext$ and $\sup\emptyset=0$. If $A$ and $B$ are nonempty, then
$\rho(A,B)\le16(a+b)$. For every integer $n\ge1$, $n\le\rho(\nset n,\nset n)\le32n$.
\end{enumerate}
\end{theorem}

Here $\Pch d=\Uzs d1$ is a map on $\Mat{\TI d1\times\TI d1}$, the matrices on
$\C^{d+1}\otimes\C^{d+1}$, so part (b) is the case $k=1$ of \cref{thm:zeroswap}(c). By part (c),
for $A=B=\nset n$ the supremum $\rho(\nset n,\nset n)$ lies between $n$ and $32n$, so the order $n$
of the factor $16(a+b)=32n$ of part (a) is attained up to the factor $32$. The sets $A'$ and
$B'$ in \cref{thm:product} may be empty; the costs in degenerate cases are recorded at the
beginning of \cref{app:lean}.

The proof of the bound $16(a+b)$ in \cref{thm:product} uses a selection theorem for sums of
independent random positive semidefinite matrices and a weighted partition of positive
semidefinite matrices (\cref{thm:selection,cor:partition}); both are known, and \cref{sec:mixed}
states them with their sources.

\subsection{The classes and the definitions of the literature}\label{sec:intro-classes}

The classes $\LOs$ and $\SEPs$ are those of Piveteau, Schmitt and Sutter
\cite[equations~(38) and~(40), p.~11]{PiveteauSchmittSutter2025}, who obtain them from the
instruments of local and of separable operations by attaching to each outcome a real weight in
$[-1,1]$ \cite[equation~(19), p.~8, and equations~(31)--(32), p.~10]{PiveteauSchmittSutter2025}.
In \cref{def:lostar,def:sepstar} they are written with Kraus operators: the maps are arbitrary
functions on matrices, outcomes may carry zero Kraus operators, and separability is expressed by
product Kraus operators. $\LOs$ is their class for equal input and output spaces; in
\cref{def:sepstar} the output index sets $A'$ and $B'$ may differ from $A$ and $B$, as in their
equation~(40). \Cref{tab:classes} compares the classes of the works on circuit cutting cited here
with those of this paper; once completely positive maps are written with their Kraus operators
(see below), each relation in its last column holds by definition.

\begin{table}[ht]
\centering
\small
\begin{tabular}{p{0.26\textwidth}p{0.38\textwidth}p{0.26\textwidth}}
\hline
work & maps used without communication & relation to this paper\\
\hline
\cite[Section~2, p.~6]{PiveteauSutter2024} & products of completely positive trace-nonincreasing
maps & unsigned; not compared\\
\cite[Definition~2.2, pp.~6--7]{SchmittPiveteauSutter2025} & $F_A\otimes F_B$ with
$F_X=\mathcal A_+-\mathcal A_-$, $\mathcal A_\pm$ completely positive, $\mathcal A_++\mathcal A_-$
trace preserving & $\LOpm$ for $A'=A$, $B'=B$\\
\cite[equations~(2.4) and~(2.6), pp.~5--6]{BrennerPiveteauSutter2023} & products of differences of
completely positive maps with trace-nonincreasing sum & $\LOpm$ is the case of trace-preserving
sums\\
\cite[equations~(38) and~(40), p.~11]{PiveteauSchmittSutter2025} & local and separable instruments
with outcome weights in $[-1,1]$ & $\LOs$ and $\SEPs$\\
each of these works & LOCC channels & contain the channels of \cref{def:locc-channel}\\
\hline
\end{tabular}
\caption{Classes of maps in the cited works on circuit cutting and in this paper.}
\label{tab:classes}
\end{table}

The classes of this paper are defined by finite families of Kraus operators. By the Kraus
representation \cite[Theorem~2.22 and Corollary~2.27]{Watrous2018}, the maps
$X\mapsto\sum_lK_lX\ct K_l$ with finitely many $K_l$ are the completely positive maps between
spaces of matrices, and $\sum_l\ct K_lK_l=\Id$ exactly when such a map is trace preserving. So,
written with Kraus operators, the maps $F_A\otimes F_B$ of the definition of Schmitt, Piveteau and
Sutter on square systems are the maps of \cref{def:signed-lo} with $A'=A$ and $B'=B$, and their cost
without communication is $\gamma_{\LOpm}$, which is at least $\gamma_{\LOs}$
(\cref{prop:locc-sep}(f)). The LOCC channels of \cref{def:locc-channel} have finitely many rounds
and finitely many outcomes in each round; they are LOCC channels in the sense of each of the works
on circuit cutting cited here, so every upper bound for $\gam{\LOCC}{\mathcal N}$ in this paper is
an upper bound for the cost with respect to their classes of LOCC channels and, by
\cite[equation~(39), p.~11]{PiveteauSchmittSutter2025}, for $\gamma_{\mathrm{LOCC}^\star}$.

\subsection{Earlier work}\label{sec:intro-earlier}

Piveteau and Sutter determine the cost of cutting several families of gates with and without
classical communication, and they note that some entries of their Tables~1 and~2 are empty because it
is unknown, for the gates of these entries, what the optimal cost is and whether classical
communication helps for single or multiple instances \cite[Section~1, p.~5]{PiveteauSutter2024}.
In Table~2 \cite[p.~4]{PiveteauSutter2024} the empty entries are the single instances of $n$-qubit
Clifford gates for $n\ge3$ and the single and multiple instances of the non-Clifford gates other than
those of their Theorem~4.3; the table records that classical communication does not help for single
instances of two-qubit Clifford gates and helps for multiple instances of Clifford gates.

Schmitt, Piveteau and Sutter ask: ``Is LOCC strictly more powerful for circuit cutting than LO?''
\cite[Question~1, p.~2]{SchmittPiveteauSutter2025}. They answer it in the negative for two-qubit
gates: classical communication does not lower the cost of cutting an arbitrary two-qubit gate
\cite[Answer to Question~1, p.~4, and Corollary~3.1, p.~8]{SchmittPiveteauSutter2025}, nor of cutting
several two-qubit gates in parallel \cite[Corollary~4.1, p.~9]{SchmittPiveteauSutter2025}. The
unitaries $\Pzs dk$ for the parameters of \cref{tab:zs-thresholds} (\cref{cor:zs-range}(d)) and the
unitary of \cref{thm:cphase} answer it in the affirmative for general bipartite gates. As a gate on qubits,
$\Pzs d1$ with $d+1=8$ acts on $3+3$ qubits, and $\Uph$ on $2+6$ qubits, where its matrix is not a
Clifford matrix (\cref{prop:not-clifford}).

Harrow and Lowe ask whether there is an entangling operation for which classical communication
provably lowers the minimal $1$-norm in a space-like cut \cite[Section~5, p.~29]{HarrowLowe2025}.
A space-like cut in their sense is a real combination of LOCC channels, each followed by the
measurement of a product observable of norm at most $1$ \cite[Definition~1.1, p.~3]{HarrowLowe2025}.
In the same place they ask whether some bipartite unitary $U$ has $\xi(U)\ne R_c(U)$, where the
product extent $\xi(U)$ is the least magnitude of a decomposition of $U$ into products of local
unitaries \cite[Definition~3.3, p.~12]{HarrowLowe2025}; by their Theorem~1.2
\cite[p.~3, rephrased on p.~12]{HarrowLowe2025} every such decomposition gives a local space-like
cut of $U$ whose $1$-norm is its magnitude; and $R_c(U)=1+2R(J_U)$ is defined by the robustness of
entanglement of the Choi state \cite[Definition~3.4, p.~12]{HarrowLowe2025}, with
$R_c(U)=2(\sum_j\lambda_j)^2-1$ for the operator Schmidt coefficients $\lambda_j$ of $U$, normalised
by $\sum_j\lambda_j^2=1$ \cite[Proposition~3.5, p.~12]{HarrowLowe2025}. Their costs differ from
those of this paper; the statements of \cref{thm:zeroswap,thm:cphase} concern the costs of
\cref{def:cost}.
For the class $\LOpm$ of this paper, \cref{thm:cphase}(e) and \cref{prop:locc-sep}(f) give
$7+2^{-16}\le\gam{\LOpm}{\cUph}$ and $\gam{\LOCC}{\cUph}=7<\gam{\LOpm}{\cUph}$.

Piveteau, Schmitt and Sutter define the costs with respect to the classes with side information,
$\gamma_{\LOs}$ and $\gamma_{\mathrm{LOCC}^\star}$ among them, and state that it is
unknown whether $\gam{\mathrm{LOCC}^\star}{U}=\gam{\LOs}{U}$ for arbitrary unitaries
$U$ \cite[Section~4, p.~10]{PiveteauSchmittSutter2025}. They show that
$\gam{\mathrm{LOCC}^\star}{\mathcal E}<\gam{\LOs}{\mathcal E}$ for some bipartite
channel $\mathcal E$ \cite[equation~(119) with Lemma~A.1, p.~21]{PiveteauSchmittSutter2025}; this
channel is obtained from a strict inclusion of sets of channels and is not given explicitly, and
their existence argument gives no quantitative estimate of the gap. Piveteau asks whether there is
a bipartite unitary channel $U$ with $\gam{\mathrm{LOCC}^\star}{U}<\gam{\LOs}{U}$, and remarks that
essentially all lower bounds of his thesis hold for both costs
\cite[Section~8.1, pp.~184--185]{Piveteau2025}; see also \cite[Chapter~8, p.~183]{Piveteau2025}.
For the classes of this paper, the unitaries of \cref{cor:zs-range}(d), for the parameters of
\cref{tab:zs-thresholds}, and of \cref{thm:cphase} have $\gam{\LOCC}{\Ad_U}<\gam{\LOs}{\Ad_U}$
(\cref{cor:zs-range}(d) and \cref{thm:cphase}(e)).

Separations for channels that are not unitary are known, also for explicit channels. Piveteau's
thesis contains the existence of a channel with $\gam{\LOs}{\mathcal E}>\gam{\mathrm{LOCC}^\star}{\mathcal
E}=1$ \cite[Lemma~5.53, p.~130]{Piveteau2025} and, for a cut in time of the identity channel, the
cost $4^n$ for $n$ qubits with respect to the class $\mathrm{MPC}^\star$ obtained with classical side
information from measure-and-prepare channels whose prepared state does not depend on the outcome,
and the cost $2d-1$ in dimension $d$ with respect to the class $\mathrm{EBC}^\star$ obtained in the
same way from entanglement-breaking channels \cite[Theorems~5.75 and~5.77,
pp.~152--153]{Piveteau2025}. Brenner, Piveteau and Sutter determine the costs $d^2$ and $2d-1$ of
cutting the identity channel of $n$ qubits, $d=2^n$, without and with classical communication
\cite[Table~1, p.~3, Propositions~4.1 and~4.2, pp.~11--12]{BrennerPiveteauSutter2023}; their class
without communication consists of the products of differences of local operations
\cite[equations~(2.4) and~(2.6), pp.~5--6]{BrennerPiveteauSutter2023}. These results include
dimension-dependent bounds for time-like cuts \cite[Corollary~5.78, p.~156, and Proposition~5.81,
p.~157]{Piveteau2025}, which are special space-like cuts \cite[p.~146]{Piveteau2025}.

Yu, Griffiths and Cohen implement a controlled unitary $\sum_{j<N}P_j\otimes V_j$ with a maximally
entangled resource of Schmidt rank $N$ \cite[Section~III, Figure~5, equations~(9)--(12)]{YuGriffithsCohen2010}. Vidal and Tarrach
compute the robustness of entanglement of a pure state \cite[Section~4, equation~(30)]{VidalTarrach1999},
and Piveteau computes its separable cost \cite[Theorem~5.13, p.~97]{Piveteau2025} and bounds the
separable cost of a channel, with or without classical side information, from below by that of its
Choi state \cite[Proposition~5.10, p.~94, p.~129, and Figure~5.11, p.~130]{Piveteau2025}. The upper bound
$7$ of \cref{thm:cphase}(b) is obtained here from a protocol of this kind and the expansion of
\cref{prop:phase-states} by \cref{thm:resource}, and the lower bound $7$ for separable operations
matches it. Our contribution is the choice of the phase table and
the proof that every $\LOs$ decomposition has weight at least $7+2^{-16}$.

What is new is the following. \Cref{thm:zeroswap,thm:cphase} give bipartite unitaries $U$ whose
communication-assisted cost $\gam{\LOCC}{\Ad_U}$, with respect to LOCC channels with finitely many
rounds and finitely many outcomes in each round, is smaller than their local cost
$\gam{\LOs}{\Ad_U}$ with respect to local operations with side information: the maps $\Uzs dk$ for
the parameters of \cref{tab:zs-thresholds}, with a ratio of the two costs that is unbounded as $d$
grows for every fixed $k\ge1$ and as $k$ grows for every fixed $d\ge5$, and
$\cUph$, a single map on $\C^4\otimes\C^{64}$, with $\gam{\LOCC}{\cUph}=\gam{\SEPs}{\cUph}=7$ and a
quantitative local obstruction. \Cref{thm:product,thm:ratio} are multiplicative comparisons for
arbitrary maps, and hence ratio bounds whenever the denominator is finite and positive; the factor
is linear in the sum of the dimensions of the two input spaces, and for $A=B=\nset n$
\cref{thm:ratio}(c) gives $n\le\rho(\nset n,\nset n)\le32n$.

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:defs} gives the definitions, and \cref{app:locc} the inductive description of LOCC
protocols and of their ancillas. \Cref{sec:duality} contains the calculus of decompositions and weak
duality: a sum-linear functional of absolute value at most $1$ on a class $S$ bounds the weight of
every $S$-decomposition from below. \Cref{sec:locc} writes every LOCC protocol as a finite sum of
product Kraus terms, deduces $\LOCC\subseteq\SEPs$ and collects the other inclusions between the
classes that the comparisons of costs use. \Cref{sec:resource} turns an LOCC protocol
that implements a matrix $U$ exactly on every branch with the help of a maximally entangled
resource of Schmidt rank $D$ into an LOCC decomposition of $X\mapsto UX\ct U$ of weight $2D-1$;
this is the source of the upper bounds of \cref{thm:zeroswap,thm:cphase}.

The lower bound of \cref{thm:zeroswap} comes from a functional that evaluates a sum of
matrix-unit coherences, which record a message sent from Bob to Alice (\cref{sec:zs-lower}), and
the upper bound from a protocol with six rounds and a resource of Schmidt rank $4d$ per copy
(\cref{sec:zs-protocol}). For \cref{thm:cphase}, the functional $\wit=8\wph-\wtr$, built from the
process fidelity $\wph$ and the normalised trace $\wtr$, takes the value $7$ at $\cUph$ and is
bounded by $1$ on $\SEPs$, and a protocol with three rounds and a resource of Schmidt rank $4$ gives
weight $7$ (\cref{sec:cp}); on $\LOs$ the functional $\wit+2^{-16}\wtr$ is still bounded by $1$, by
a Gram estimate that rests on the fourth moments of the phases $\zph jw$ (\cref{sec:cp-local}).

\Cref{sec:elementary} realises signed sums of product Kraus terms by maps in $\LOpm$ and proves the
bound $ab$ of \cref{thm:product}. \Cref{sec:mixed} states the selection theorem and the weighted
partition with their sources. \Cref{sec:product} proves the bound $16(a+b)$: the two local effects
of the Kraus terms of a map in $\SEPs$ are normalised by their opposite Frobenius masses, their
block-diagonal sum is partitioned, and the cross terms are removed by shared signs, so that the
terms fall into classes whose signed sums are realised at a cost independent of their number.
\Cref{sec:ratio} proves \cref{thm:ratio}, and \cref{sec:open} lists open questions.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0059}{\texttt{B0059}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0076}{\texttt{B0076}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where parts (a) and (b) of \cref{thm:zeroswap}
are the result \texttt{R0124}, parts (a) to (d) of \cref{thm:cphase} the result \texttt{R0125},
\cref{thm:product} the results \texttt{R0163} and \texttt{R0164} together, and part (b) of
\cref{thm:ratio} with the factor $16(a+b)$ in part (a) the result \texttt{R0165}, and in the Lake
projects \href{https://github.com/yifen9/math/tree/main/papers/P0020/lean}{\texttt{papers/P0020/lean}}
and
\href{https://github.com/yifen9/math/tree/main/papers/P0020/lean-product}{\texttt{papers/P0020/lean-product}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Notation and definitions}\label{sec:defs}

This section fixes the conventions of the paper and defines the classes of maps and the costs.
The two unitaries of the main theorems are defined in \cref{def:zero-swap,def:controlled-phase},
and further definitions are made where they are used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$; for sets
$X$ and $Y$, $X^Y$ is the set of functions $Y\to X$. For $d,k\in\N$ let $\TI dk=\nset{d+1}^{\nset k}$,
the set of functions from $\nset k$ to $\nset{d+1}$. For $a,b\in\N$ we write $a\tm b=\max(a-b,0)$
for truncated subtraction, and $0^0=1$. For $n\ge1$, $\Zm n$ is the ring of integers modulo $n$,
and for $a\in\Zm n$, $\val a\in\{0,1,\dots,n-1\}$ is the least nonnegative integer representing
$a$; we put $\om n(a)=\exp(2\pi\iu\val a/n)$, with $\iu^2=-1$, the standard additive character of $\Zm n$. For a
statement $\Phi$ we write $\ind\Phi$ for $1$ if $\Phi$ holds and $0$ otherwise. The cardinality
of a finite set $X$ is $\card X$.

Finite-dimensional complex spaces are given by finite index sets: for a finite set $\iota$ the
space is $\C^\iota$, with standard basis $(e_x)_{x\in\iota}$. For sets $\kappa$ and $\iota$,
$\Matr\kappa\iota$ is the set of complex matrices with rows indexed by $\kappa$ and columns indexed
by $\iota$, that is, of functions $\kappa\times\iota\to\C$; for finite $\kappa$ and $\iota$ these
are the linear maps $\C^\iota\to\C^\kappa$. We write $\Mat\iota=\Matr\iota\iota$, and a matrix
product $KL$ is formed only when the index set summed over (the columns of $K$, which are the rows
of $L$) is finite. The conjugate transpose of $K\in\Matr\kappa\iota$ is $\ct K\in\Matr\iota\kappa$,
$\Id$ is the identity matrix, and $\cj z$ is the complex conjugate of $z\in\C$. A bipartite system
is given by an index set $A\times B$, with the index of the first party (Alice) first. For
$K\in\Matr{A'}A$ and $L\in\Matr{B'}B$ the Kronecker product $K\otimes L\in\Matr{A'\times B'}{A\times B}$
has the entries $(K\otimes L)_{(x,y),(x',y')}=K_{xx'}L_{yy'}$.

For finite index sets we use the trace, the Frobenius norm and the positive semidefinite order.
Unless explicitly stated otherwise, every occurrence of these notions involves finite index sets.
For $M\in\Mat\iota$, $\tr M$ is the trace, and $\fro M^2=\sum_{x,y}\abs{M_{xy}}^2$ for a matrix
$M$ of any shape. A matrix $X\in\Mat\iota$ is positive semidefinite, $X\succeq0$, if $X=\ct X$ and
$\ct vXv\ge0$ for every $v\in\C^\iota$; we write $X\preceq Y$ for $Y-X\succeq0$.

For sets $\iota$ and $\kappa$, a \emph{map} from $\iota$ to $\kappa$ is a function
$\Mat\iota\to\Mat\kappa$; the set of these maps is $\Map\iota\kappa$, and $\Op\iota=\Map\iota\iota$.
No linearity is assumed. Sums and real or complex multiples of maps are taken pointwise,
$(F+G)(X)=F(X)+G(X)$ and $(zF)(X)=zF(X)$, and the identity map is written $X\mapsto X$. For finite
$\iota$ and $\kappa$ and $K\in\Matr\kappa\iota$ the map $\Ad_K\in\Map\iota\kappa$ is
$\Ad_K(X)=KX\ct K$. For $p,q\in\iota$ the matrix unit $\munit pq\in\Mat\iota$ has the entries
$(\munit pq)_{xy}=\ind{x=p\text{ and }y=q}$; in particular $\munit jj$ is the projector onto $e_j$.
For $v\in\C^\iota$ we write $\sqn v=\sum_{x\in\iota}\abs{v_x}^2$.

Infinite sums are unconditional. A family $(x_t)_{t\in T}$ of complex numbers, of vectors or of
matrices, indexed by an arbitrary set $T$, sums to $x$, written $\sum_{t\in T}x_t=x$, if the net
of finite partial sums $\sum_{t\in F}x_t$, $F\subseteq T$ finite, converges to $x$; matrices carry
the entrywise topology. A finite sum is a sum in this sense. Sums of real numbers are sums of
complex numbers with real terms.

The set $\Rext$ carries its usual order, addition and multiplication, with $0\cdot\infty=0$; a
real number $x$ enters $\Rext$ as $\max(x,0)$, and the infimum of the empty set is $\infty$.

\subsection{Local, separable and LOCC classes}\label{sec:defs-classes}

Throughout this subsection $A$, $B$, $A'$ and $B'$ are finite sets.

\begin{definition}\label{def:lostar}
A map $G\in\Op{A\times B}$ is in $\LOs$ if there are $r,s\in\N$, matrices
$K_{i,l}\in\Mat A$ for $i\in\N$ and $l\in\nset r$, matrices $L_{j,m}\in\Mat B$ for $j\in\N$ and
$m\in\nset s$, and real numbers $a_{ij}$ for $i,j\in\N$, such that
\[
\sum_{i\in\N}\sum_{l\in\nset r}\ct K_{i,l}K_{i,l}=\Id,\qquad
\sum_{j\in\N}\sum_{m\in\nset s}\ct L_{j,m}L_{j,m}=\Id,\qquad
\abs{a_{ij}}\le1\text{ for all }i,j\in\N,
\]
and, for every $X\in\Mat{A\times B}$,
\[
G(X)=\sum_{(i,j)\in\N\times\N}a_{ij}\sum_{l\in\nset r}\sum_{m\in\nset s}
(K_{i,l}\otimes L_{j,m})X\ct{(K_{i,l}\otimes L_{j,m})}.
\]
\end{definition}

For finite sets $\alpha$ and $\beta$, the set $\LOCCp(\alpha,\beta)\subseteq\Op{\alpha\times\beta}$
of LOCC protocols on $\alpha\times\beta$ is defined inductively in \cref{def:locc-protocol}: a
protocol consists of finitely many local instruments with finite outcome sets and classical
feed-forward, each applied by one party with the rest of the protocol chosen by its outcome,
followed by a product channel. For $X\in\Mat{A\times B}$, $a\in\C^{A'}$ and $b\in\C^{B'}$ the matrix
$\emb(X,a,b)\in\Mat{(A\times A')\times(B\times B')}$ adjoins to $X$ the ancillas $a$ of Alice and
$b$ of Bob, and for $Y\in\Mat{(A\times A')\times(B\times B')}$ the matrix $\tranc(Y)\in\Mat{A\times B}$
is its partial trace over the ancillas (\cref{def:anc}).

\begin{definition}\label{def:locc-channel}
A map $G\in\Op{A\times B}$ is an \emph{LOCC channel} if there are $p,q\in\N$, an LOCC protocol
$\Lambda\in\LOCCp(A\times\nset p,B\times\nset q)$ and vectors $a\in\C^{\nset p}$ and
$b\in\C^{\nset q}$ with $\sum_{i\in\nset p}\abs{a_i}^2=1$ and $\sum_{j\in\nset q}\abs{b_j}^2=1$,
such that $G(X)=\tranc(\Lambda(\emb(X,a,b)))$ for every $X\in\Mat{A\times B}$. The set of LOCC
channels on $A\times B$ is denoted $\LOCC$.
\end{definition}

\begin{definition}\label{def:sepstar}
A map $G\in\Map{A\times B}{A'\times B'}$ is in $\SEPs$ if there are $r\in\N$, matrices
$P_{i,l}\in\Matr{A'}A$ and $Q_{i,l}\in\Matr{B'}B$ for $i\in\N$ and $l\in\nset r$, and real
numbers $s_i$ for $i\in\N$, such that $\abs{s_i}\le1$ for every $i$,
\[
\sum_{i\in\N}\sum_{l\in\nset r}\bigl(\ct P_{i,l}P_{i,l}\bigr)\otimes\bigl(\ct Q_{i,l}Q_{i,l}\bigr)=\Id,
\]
and, for every $X\in\Mat{A\times B}$,
\[
G(X)=\sum_{i\in\N}s_i\sum_{l\in\nset r}(P_{i,l}\otimes Q_{i,l})X\ct{(P_{i,l}\otimes Q_{i,l})}.
\]
For $A'=A$ and $B'=B$ the same definition gives $\SEPs$ as a set of maps in $\Op{A\times B}$.
\end{definition}

\begin{definition}\label{def:signed-lo}
A map $G\in\Map{A\times B}{A'\times B'}$ is in $\LOpm$ if there are $r_1,r_2,s_1,s_2\in\N$ and
matrices $P_l\in\Matr{A'}A$ for $l\in\nset{r_1}$, $Q_l\in\Matr{A'}A$ for $l\in\nset{r_2}$,
$R_k\in\Matr{B'}B$ for $k\in\nset{s_1}$ and $S_k\in\Matr{B'}B$ for $k\in\nset{s_2}$ such that
\[
\sum_{l\in\nset{r_1}}\ct P_lP_l+\sum_{l\in\nset{r_2}}\ct Q_lQ_l=\Id,\qquad
\sum_{k\in\nset{s_1}}\ct R_kR_k+\sum_{k\in\nset{s_2}}\ct S_kS_k=\Id,
\]
and, for every $X\in\Mat{A\times B}$,
\[
G(X)=\sum_{l,k}\Ad_{P_l\otimes R_k}(X)-\sum_{l,k}\Ad_{P_l\otimes S_k}(X)
-\sum_{l,k}\Ad_{Q_l\otimes R_k}(X)+\sum_{l,k}\Ad_{Q_l\otimes S_k}(X),
\]
where in each sum $l$ and $k$ run over the index sets of the two families named in it.
\end{definition}

\subsection{Decompositions and costs}\label{sec:defs-costs}

\begin{definition}\label{def:cost}
Let $\iota$ and $\kappa$ be sets, $S$ a set of maps in $\Map\iota\kappa$ and
$\mathcal N\in\Map\iota\kappa$. An \emph{$S$-decomposition} of $\mathcal N$ is a finite family
$(c_t,G_t)_{t\in\nset m}$, $m\in\N$, of real numbers $c_t$ and maps $G_t\in S$ such that
$\mathcal N(X)=\sum_{t\in\nset m}c_tG_t(X)$ for every $X\in\Mat\iota$; its \emph{weight} is
$\sum_{t\in\nset m}\abs{c_t}$. For $x\in\R$, $\mathcal N$ \emph{has an $S$-decomposition of weight
at most $x$} if it has an $S$-decomposition whose weight is at most $x$. The \emph{cost} of
$\mathcal N$ with respect to $S$, or \emph{$S$-cost}, is
\[
\gam S{\mathcal N}=\inf\Bigl\{\textstyle\sum_{t\in\nset m}\abs{c_t} :
(c_t,G_t)_{t\in\nset m}\text{ is an $S$-decomposition of }\mathcal N\Bigr\}\in\Rext,
\]
with $\gam S{\mathcal N}=\infty$ if $\mathcal N$ has no $S$-decomposition. We write
$\gam{\LOs}{\mathcal N}$, $\gam{\SEPs}{\mathcal N}$, $\gam{\LOpm}{\mathcal N}$ and
$\gam{\LOCC}{\mathcal N}$ for the costs with respect to the sets of
\cref{def:lostar,def:sepstar,def:signed-lo,def:locc-channel}, and call $\gam{\LOs}{\mathcal N}$ the
\emph{local cost} and $\gam{\LOCC}{\mathcal N}$ the \emph{communication-assisted cost} of
$\mathcal N$.
\end{definition}

\subsection{Sum-linear functionals}\label{sec:defs-sumlinear}

\begin{definition}\label{def:sum-linear}
Let $\iota$ be a set. A function $\Phi\colon\Op\iota\to\C$ is \emph{sum-linear} if
\begin{enumerate}[label=(\alph*)]
\item $\Phi(F+G)=\Phi(F)+\Phi(G)$ for all $F,G\in\Op\iota$,
\item $\Phi(zF)=z\Phi(F)$ for all $z\in\C$ and $F\in\Op\iota$, and
\item for every set $Q$, every family $(F_t)_{t\in Q}$ in $\Op\iota$ and every $G\in\Op\iota$
such that $\sum_{t\in Q}F_t(X)=G(X)$ for every $X\in\Mat\iota$, we have
$\sum_{t\in Q}\Phi(F_t)=\Phi(G)$.
\end{enumerate}
\end{definition}

\section{Decompositions, linear witnesses and weak duality}\label{sec:duality}

This section collects the facts about decompositions and costs on which every bound of the paper
rests. \Cref{lem:decompositions} turns decompositions into bounds on costs, combines them, and
transfers a bound for the members of one class into a bound between two costs, as used for
\cref{thm:product,thm:ratio}; its parts (e) and (f) supply sum-linear functionals and the lower bounds they give: a sum-linear functional
(\cref{def:sum-linear}) that is bounded by $1$ in absolute value on a class $S$ bounds the weight of
every $S$-decomposition from below. \Cref{lem:instruments} gives the estimates on the series over
countably many outcomes by which the members of $\LOs$ and $\SEPs$ are given; they enter the proofs
of the bound $\abs{\Phi(G)}\le1$ in \cref{prop:msg-lostar,prop:cp-witness-sep} and in the proof of
\cref{thm:cphase}.

\begin{lemma}\label{lem:decompositions}
Let $\iota$ and $\kappa$ be sets, let $S$ and $T$ be sets of maps in $\Map\iota\kappa$, and let
$\mathcal N,\mathcal N'\in\Map\iota\kappa$.
\begin{enumerate}[label=(\alph*)]
\item If $x\in\R$ and $\mathcal N$ has an $S$-decomposition of weight at most $x$, then
  $\gam S{\mathcal N}\le x$ in $\Rext$.
\item Let $x,y\in\R$.
  \begin{enumerate}[label=(\roman*)]
  \item If $\mathcal N$ has an $S$-decomposition of weight at most $x$ and $x\le y$, then
    $\mathcal N$ has an $S$-decomposition of weight at most $y$.
  \item If $\mathcal N$ has an $S$-decomposition of weight at most $x$ and
    $\mathcal N'(X)=\mathcal N(X)$ for every $X\in\Mat\iota$, then $\mathcal N'$ has an
    $S$-decomposition of weight at most $x$.
  \item If $x\ge0$, then the zero map $X\mapsto0$ has an $S$-decomposition of weight at most $x$.
  \item Every $G\in S$ has an $S$-decomposition of weight at most $1$.
  \item If $\mathcal N_1,\mathcal N_2\in\Map\iota\kappa$ have $S$-decompositions of weights at
    most $x_1$ and $x_2$ respectively, then $X\mapsto\mathcal N_1(X)+\mathcal N_2(X)$ has an
    $S$-decomposition of weight at most $x_1+x_2$.
  \item If $\mathcal N$ has an $S$-decomposition of weight at most $x$ and $r\in\R$, then
    $X\mapsto r\,\mathcal N(X)$ has an $S$-decomposition of weight at most $\abs r\,x$.
  \item Let $\upsilon$ be a set, $s\subseteq\upsilon$ a finite subset, and for $u\in\upsilon$ let
    $\mathcal N_u\in\Map\iota\kappa$ and $x_u\in\R$ be such that $\mathcal N_u$ has an
    $S$-decomposition of weight at most $x_u$ for every $u\in s$. Then
    $X\mapsto\sum_{u\in s}\mathcal N_u(X)$ has an $S$-decomposition of weight at most
    $\sum_{u\in s}x_u$.
  \end{enumerate}
\item If $S\subseteq T$, then $\gam T{\mathcal N}\le\gam S{\mathcal N}$.
\item Let $k\in\R$ with $k>0$, and suppose that for every $G\in S$ and every $\eta\in\R$ with
  $\eta>0$ the map $G$ has a $T$-decomposition of weight at most $k+\eta$. Then
  $\gam T{\mathcal N}\le k\,\gam S{\mathcal N}$ in $\Rext$.
\item Let $\kappa=\iota$, so that $\Map\iota\kappa=\Op\iota$.
  \begin{enumerate}[label=(\roman*)]
  \item For every $Y\in\Mat\iota$ and $p,q\in\iota$ the function $F\mapsto F(Y)_{pq}$ on
    $\Op\iota$ is sum-linear.
  \item If $\Phi$ and $\Psi$ are sum-linear and $z\in\C$, then $F\mapsto z\Phi(F)$ and
    $F\mapsto\Phi(F)+\Psi(F)$ are sum-linear. If $Q$ is a set, $s\subseteq Q$ is finite and
    $\Phi_q$ is sum-linear for every $q\in Q$, then $F\mapsto\sum_{q\in s}\Phi_q(F)$ is
    sum-linear.
  \item Let $\Phi$ be sum-linear. Then $\Phi(0)=0$ for the zero map $0$, and
    $\Phi\bigl(X\mapsto\sum_{q\in s}F_q(X)\bigr)=\sum_{q\in s}\Phi(F_q)$ for every set $Q$, finite
    subset $s\subseteq Q$ and family $(F_q)_{q\in Q}$ in $\Op\iota$. If moreover $\iota$ is
    finite, $Q'$ and $R$ are finite sets, $z\in\C$ and $M_{lm}\in\Mat\iota$ for $l\in Q'$ and
    $m\in R$, then
    \[
    \Phi\Bigl(X\mapsto z\sum_{l\in Q'}\sum_{m\in R}M_{lm}X\ct M_{lm}\Bigr)
    =z\sum_{l\in Q'}\sum_{m\in R}\Phi(\Ad_{M_{lm}}).
    \]
  \end{enumerate}
\item Let $\kappa=\iota$, let $\Phi\colon\Op\iota\to\C$ be sum-linear with $\abs{\Phi(G)}\le1$ for
  every $G\in S$, and let $v\in\R$ with $\Phi(\mathcal N)=v$. Then every $S$-decomposition of
  $\mathcal N$ has weight at least $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A decomposition of weight at most $x$ is one of those over which the infimum of
\cref{def:cost} is taken, so the infimum is at most $x$. (b) In (i) and (ii) the same family serves; in (iii) the empty family;
in (iv) the family with the single term $(1,G)$; in (v) the concatenation of the two families; in
(vi) the family $(rc_t,G_t)_t$, of weight $\abs r\sum_t\abs{c_t}$. Item (vii) follows by induction
on $s$ from (iii), (v), (ii) and (i). (c) Every $S$-decomposition is a $T$-decomposition of the
same weight.

(d) Since $0<k<\infty$, multiplication by $k$ commutes with infima in $\Rext$, so it suffices to show
$\gam T{\mathcal N}\le k\sigma+\varepsilon$ for every $S$-decomposition $(c_t,G_t)_{t\in\nset m}$
of $\mathcal N$, with $\sigma=\sum_t\abs{c_t}$, and every real $\varepsilon>0$. Put
$\eta=\varepsilon/(\sigma+1)>0$. By hypothesis each $G_t$ has a $T$-decomposition of weight at most
$k+\eta$; by (b)(vi), (vii) and (ii), the map $\mathcal N$, which equals $X\mapsto\sum_tc_tG_t(X)$, has one of weight at most
$\sum_t\abs{c_t}(k+\eta)=k\sigma+\eta\sigma\le k\sigma+\varepsilon$, and (a) gives the claim.

(e) In (i), conditions (a) and (b) of \cref{def:sum-linear} hold because sums and multiples of maps
are taken pointwise, and condition (c) because a sum of matrices converges in every entry. In (ii)
the three conditions pass to multiples, sums and finite sums termwise. In (iii), condition (b) with
$z=0$ gives $\Phi(0)=0\cdot\Phi(0)=0$; the finite sum follows by induction on $s$ from condition (a);
for the display, condition (b) moves $z$ outside and the finite sum, applied to the sum over $l$
and then to the sum over $m$, gives the right side, since $X\mapsto M_{lm}X\ct M_{lm}$ is
$\Ad_{M_{lm}}$.

(f) Let $(c_t,G_t)_{t\in\nset m}$ be an $S$-decomposition of $\mathcal N$. By (e)(iii) and
condition (b) of \cref{def:sum-linear}, $\Phi(\mathcal N)=\sum_tc_t\Phi(G_t)$, so
\[
v\le\abs v=\abs{\Phi(\mathcal N)}\le\sum_t\abs{c_t}\,\abs{\Phi(G_t)}\le\sum_t\abs{c_t}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:instruments}
In (a)--(c), let $V$ and $W$ be finite sets, $r\in\N$, and $K_{i,l}\in\Matr WV$ for $i\in\N$ and $l\in\nset r$
with $\sum_{i\in\N}\sum_{l\in\nset r}\ct K_{i,l}K_{i,l}=\Id$.
\begin{enumerate}[label=(\alph*)]
\item For every $v\in\C^V$, $\sum_{i\in\N}\sum_{l\in\nset r}\sqn{K_{i,l}v}=\sqn v$.
\item For every $v\in\C^V$ and every finite set $F\subseteq\N$,
  $\sum_{i\in F}\sum_{l\in\nset r}\sqn{K_{i,l}v}\le\sqn v$.
\item For every finite set $F\subseteq\N$ and every $x\in V$,
  $\sum_{i\in F}\sum_{l\in\nset r}\operatorname{Re}\bigl(\ct K_{i,l}K_{i,l}\bigr)_{xx}\le1$.
\item Let $\kappa$ be a set and $g\colon\kappa\to\R$ with $g_t\ge0$ for every $t$ and
  $\sum_{t\in F}g_t\le1$ for every finite set $F\subseteq\kappa$. If $y\colon\kappa\to\C$ satisfies
  $\abs{y_t}\le g_t$ for every $t$ and $\sum_{t\in\kappa}y_t=Y\in\C$, then $\abs Y\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply the linear functional $M\mapsto\ct vMv$, a finite combination of entries, to the series
for $\Id$, and use $\ct v(\ct CC)v=\sqn{Cv}$; the terms are real, so the sum holds in $\R$. (b) The
terms of (a) are nonnegative. (c) Take $v=e_x$ in (b): $\operatorname{Re}(\ct CC)_{xx}=\sqn{Ce_x}$
and $\sqn{e_x}=1$. (d) The family $g$ is summable with sum at most $1$, since its finite partial sums
are bounded by $1$, and $\abs Y\le\sum_tg_t$ follows from
$\abs{\sum_{t\in F}y_t}\le\sum_{t\in F}g_t$ in the limit.
\end{proof}

\section{LOCC channels and separable maps}\label{sec:locc}

This section shows that every LOCC channel is in $\SEPs$ and collects the inclusions between the
classes of \cref{sec:defs} that the comparisons of costs use.

\begin{proposition}\label{prop:locc-sep}
Let $A$ and $B$ be finite sets.
\begin{enumerate}[label=(\alph*)]
\item Let $T$ be a finite set, $P_t\in\Mat A$ and $Q_t\in\Mat B$ for $t\in T$, and
  $G\in\Op{A\times B}$ such that $G(X)=\sum_{t\in T}\Ad_{P_t\otimes Q_t}(X)$ for every
  $X\in\Mat{A\times B}$ and $\sum_{t\in T}(\ct P_tP_t)\otimes(\ct Q_tQ_t)=\Id$. Then $G\in\SEPs$.
\item Every LOCC channel $G\in\Op{A\times B}$ is in $\SEPs$.
\item Let $\alpha$ and $\beta$ be finite sets and $\Lambda\in\LOCCp(\alpha,\beta)$. Then $\Lambda$
  has a \emph{finite product Kraus form}: there are $n\in\N$ and matrices $P_\rho\in\Mat\alpha$
  and $Q_\rho\in\Mat\beta$ for $\rho\in\nset n$ such that
  $\Lambda(X)=\sum_{\rho\in\nset n}\Ad_{P_\rho\otimes Q_\rho}(X)$ for every
  $X\in\Mat{\alpha\times\beta}$ and
  $\sum_{\rho\in\nset n}(\ct P_\rho P_\rho)\otimes(\ct Q_\rho Q_\rho)=\Id$.
\item Every LOCC channel $G\in\Op{A\times B}$ has a finite product Kraus form: there are
  $n\in\N$ and matrices $P_\rho\in\Mat A$ and $Q_\rho\in\Mat B$ for $\rho\in\nset n$ with
  $G(X)=\sum_{\rho\in\nset n}\Ad_{P_\rho\otimes Q_\rho}(X)$ for every $X\in\Mat{A\times B}$ and
  $\sum_{\rho\in\nset n}(\ct P_\rho P_\rho)\otimes(\ct Q_\rho Q_\rho)=\Id$.
\item Every map $G\in\Op{A\times B}$ that is in $\LOpm$ (with $A'=A$ and $B'=B$) is in $\LOs$.
\item For every $\mathcal N\in\Op{A\times B}$,
  $\gam{\LOs}{\mathcal N}\le\gam{\LOpm}{\mathcal N}$ and
  $\gam{\SEPs}{\mathcal N}\le\gam{\LOCC}{\mathcal N}$.
\end{enumerate}
\end{proposition}

\begin{proof}
In (c) and (d) a family indexed by a finite set $R$ that satisfies the two identities gives one
indexed by $\nset{\card R}$ through a bijection $\nset{\card R}\to R$, so it suffices to produce
families indexed by finite sets. We use $\ct{(MN)}=\ct N\ct M$, hence
$\Ad_M(\Ad_N(X))=\Ad_{MN}(X)$, and, with $(P\otimes Q)(P'\otimes Q')=PP'\otimes QQ'$, the rule
$\Ad_{P\otimes Q}(\Ad_{P'\otimes Q'}(X))=\Ad_{PP'\otimes QQ'}(X)$, together with the additivity
of $\Ad_M$ and the bilinearity of the Kronecker product.

(c) By induction on the construction of $\Lambda$ (\cref{def:locc-protocol}). For rule (i) take the
pairs $(K_l,L_m)$ indexed by $\nset r\times\nset s$; the completeness identity is
$(\sum_l\ct K_lK_l)\otimes(\sum_m\ct L_mL_m)=\Id\otimes\Id=\Id$. For rule (ii), let
$(P_{i,\rho},Q_{i,\rho})_{\rho\in\nset{N_i}}$ be a finite product Kraus form of $\Lambda_i$ and take
the pairs $(P_{i,\rho}K_{i,l},Q_{i,\rho})$ indexed by the triples $(i,\rho,l)$. The rule above gives
$\Lambda(X)=\sum_{i,\rho,l}\Ad_{P_{i,\rho}K_{i,l}\otimes Q_{i,\rho}}(X)$, and
\[
\sum_\rho\bigl(\ct K_{i,l}\ct P_{i,\rho}P_{i,\rho}K_{i,l}\bigr)\otimes\bigl(\ct Q_{i,\rho}Q_{i,\rho}\bigr)
=(\ct K_{i,l}\otimes\Id)\Bigl(\sum_\rho(\ct P_{i,\rho}P_{i,\rho})\otimes(\ct Q_{i,\rho}Q_{i,\rho})\Bigr)
(K_{i,l}\otimes\Id)=(\ct K_{i,l}K_{i,l})\otimes\Id,
\]
whose sum over $i$ and $l$ is $\Id$. Rule (iii) is the same with the pairs
$(P_{i,\rho},Q_{i,\rho}L_{i,l})$.

(a) Enumerate $T$ by $\nset r$, $r=\card T$, put the $P_t$ and $Q_t$ at the index $i=0$ of
\cref{def:sepstar}, the zero matrix at every index $i\ge1$, and $s_i=1$ for every $i$, so that $\abs{s_i}\le1$. Both series
of \cref{def:sepstar} then reduce to their terms with $i=0$, which are $\Id$ and $G(X)$.

(d) Let $p,q$, $\Lambda$, $a$ and $b$ be as in \cref{def:locc-channel}, and let
$(P_\rho,Q_\rho)_{\rho\in\nset n}$ be a finite product Kraus form of $\Lambda$ by (c). Let
$V_a\in\Matr{(A\times\nset p)}A$ have the entries $(V_a)_{(x,i),x'}=\ind{x=x'}a_i$, and for a finite
set $\kappa$, $i\in\nset p$ and $M\in\Matr{(A\times\nset p)}\kappa$ let
$\operatorname{row}_i(M)\in\Matr A\kappa$ have the entries
$\operatorname{row}_i(M)_{x,y}=M_{(x,i),y}$; likewise $V_b$ and $\operatorname{row}_j$ for $B$. From
\cref{def:anc}, entry by entry, $\emb(X,a,b)=\Ad_{V_a\otimes V_b}(X)$,
$\tranc(\Ad_{M_1\otimes M_2}(X))=\sum_{i,j}\Ad_{\operatorname{row}_i(M_1)\otimes\operatorname{row}_j(M_2)}(X)$
for $M_1\in\Matr{(A\times\nset p)}A$ and $M_2\in\Matr{(B\times\nset q)}B$,
$\tranc$ is additive, $\sum_i\ct{\operatorname{row}_i(M)}\operatorname{row}_i(M)=\ct MM$, and
$\ct V_aV_a=\sqn a\,\Id=\Id$, $\ct V_bV_b=\Id$. Hence
\[
G(X)=\tranc\bigl(\Lambda(\emb(X,a,b))\bigr)=\sum_{\rho\in\nset n}\sum_{i\in\nset p}\sum_{j\in\nset q}
\Ad_{\operatorname{row}_i(P_\rho V_a)\otimes\operatorname{row}_j(Q_\rho V_b)}(X),
\]
and for each $\rho$ the sum over $i$ and $j$ of the completeness terms of this family is
$\ct{(V_a\otimes V_b)}\bigl((\ct P_\rho P_\rho)\otimes(\ct Q_\rho Q_\rho)\bigr)(V_a\otimes V_b)$;
summing over $\rho$ gives $(\ct V_aV_a)\otimes(\ct V_bV_b)=\Id$.

(b) follows from (d) and (a).

(e) Let $r_1,r_2,s_1,s_2$ and $P,Q,R,S$ be as in \cref{def:signed-lo} for $G$. In
\cref{def:lostar} take $r=r_1+r_2$, Alice's operators $K_{0,l}$ equal to $P_l$ for $l<r_1$ and to
$0$ otherwise, $K_{1,l}$ equal to $Q_{l-r_1}$ for $r_1\le l<r$ and to $0$ otherwise, $K_{i,l}=0$
for $i\ge2$, Bob's operators $L_{j,m}$ from $R$ and $S$ in the same way, and $a_{ij}=1$ for
$i=j<2$, $a_{ij}=-1$ for $i\ne j$ with $i,j<2$, and $a_{ij}=0$ otherwise. Then
$\abs{a_{ij}}\le1$, and the series of \cref{def:lostar} reduce to their terms with indices in
$\{0,1\}$: the two completeness series to the two completeness identities of
\cref{def:signed-lo}, and the series for $G(X)$ to its terms $(i,j)=(0,0),(0,1),(1,0),(1,1)$,
which are the four sums of \cref{def:signed-lo} with their signs.

(f) Both inequalities are \cref{lem:decompositions}(c), with the inclusions of (e) and (b).
\end{proof}

\section{Decompositions from a maximally entangled resource}\label{sec:resource}

Every LOCC decomposition constructed in the paper comes from one mechanism. Suppose that an LOCC
protocol, run on the input together with a maximally entangled state of Schmidt rank $D$ shared by
the two parties, produces in each of its branches the output $Ue_{(x,y)}$ up to a factor that
depends on the branch but not on the input. An LOCC channel (\cref{def:locc-channel}) prepares its
ancillas in a product state; but the projector onto the maximally entangled state is a real
combination of projectors onto product states with total weight $2D-1$
(\cref{prop:phase-states}), and substituting this expansion into the protocol gives an LOCC
decomposition of $\Ad_U$ of weight $2D-1$ (\cref{thm:resource}). The protocols for the zero swap
(\cref{sec:zs-protocol}, with $D=(4d)^k$) and for the controlled phase (\cref{sec:cp}, with $D=4$)
are of this form; they are written with the column-monomial matrices, tensor powers and amplitude
tables of \cref{sec:resource-calculus}.

\subsection{Product-state expansion of the maximally entangled state}\label{sec:resource-expansion}

For a finite set $\iota$ and a vector $v\in\C^\iota$ we write $\cj v$ for the vector with the
entries $\cj{v_u}$.

\begin{proposition}\label{prop:phase-states}
Let $\iota$ be a finite nonempty set and $D=\card\iota$. For $\theta\in(\Zm3)^\iota$ let
$\phv\theta\in\C^\iota$ be the vector with the entries
$\phv\theta(u)=D^{-1/2}\,\om3(\theta(u))$. Let $T_\iota=(\Zm3)^\iota\sqcup(\iota\times\iota)$ be the
disjoint union, and define $c_t\in\R$ and $L_t,R_t\in\C^\iota$ for $t\in T_\iota$ by
\[
c_\theta=\frac D{3^D},\quad L_\theta=\phv\theta,\quad R_\theta=\cj{\phv\theta}
\qquad\text{for }\theta\in(\Zm3)^\iota,
\]
\[
c_{(u,v)}=\begin{cases}0&\text{if }u=v,\\-1/D&\text{if }u\ne v,\end{cases}\quad
L_{(u,v)}=e_u,\quad R_{(u,v)}=e_v\qquad\text{for }(u,v)\in\iota\times\iota.
\]
\begin{enumerate}[label=(\alph*)]
\item For all $u,v,u',v'\in\iota$,
  \[
  \sum_{t\in T_\iota}c_t\,\bigl(L_t(u)\cj{L_t(u')}\bigr)\bigl(R_t(v)\cj{R_t(v')}\bigr)
  =\frac1D\,\ind{u=v\text{ and }u'=v'}.
  \]
\item $\sum_{t\in T_\iota}\abs{c_t}=2D-1$.
\item $\sqn{L_t}=1$ and $\sqn{R_t}=1$ for every $t\in T_\iota$.
\end{enumerate}
\end{proposition}

With $\mes D=D^{-1/2}\sum_{u\in\iota}e_u\otimes e_u\in\C^{\iota\times\iota}$, the left side of (a) is
the entry at $((u,v),(u',v'))$ of $\sum_tc_t(L_t\ct L_t)\otimes(R_t\ct R_t)$ and the right side is the
entry there of $\mes D\ct{\mes D}$; so (a) expands the projector onto the maximally entangled vector
into projectors onto product vectors, and (b) is the weight of the expansion. Vidal and Tarrach
compute the robustness $(\sum_ja_j)^2-1$ of a pure state with Schmidt coefficients $a_j$, the least
weight of a separable state whose admixture makes it separable \cite[Section~4, equation~(30)]{VidalTarrach1999},
and \cite[Theorem~5.13, p.~97]{Piveteau2025} gives the separable cost $2(\sum_ju_j)^2-1$ of a pure
state with Schmidt coefficients $u_j$; the proposition
records the explicit expansion used below.

\begin{proof}
We use the properties of $\om3$ in \cref{lem:unitary-tables}(a), whose proof uses nothing from this
section. (a) For fixed $\theta$ the term equals
$(D/3^D)\,D^{-2}\,\om3\bigl(\sum_{s\in\iota}\theta(s)n(s)\bigr)$ with
$n(s)=\ind{s=u}-\ind{s=u'}-\ind{s=v}+\ind{s=v'}$. By multiplicativity and the orthogonality of
characters,
$\sum_{\theta\in(\Zm3)^\iota}\om3\bigl(\sum_s\theta(s)n(s)\bigr)=\prod_{s}\sum_{b\in\Zm3}\om3(bn(s))
=3^D\ind{n(s)=0\text{ in }\Zm3\text{ for every }s}$, so the phases contribute $D^{-1}$ times this
indicator. Computed
in $\Z$, $n(s)$ lies between $-2$ and $2$, so it vanishes in $\Zm3$ only if it vanishes in $\Z$; this
holds for every $s$ exactly when $\{u,v'\}=\{u',v\}$ as multisets, that is, when ($u=u'$ and $v=v'$)
or ($u=v$ and $u'=v'$). The pairs contribute
$c_{(u,v)}\ind{u'=u\text{ and }v'=v}=-D^{-1}\ind{u=u',\ v=v'\text{ and }u\ne v}$, and the sum of the
two parts is $D^{-1}\ind{u=v\text{ and }u'=v'}$. (b) The phases contribute $3^D\cdot D/3^D=D$ and the
$D(D-1)$ pairs with $u\ne v$ contribute $D-1$. (c) Every entry of $\phv\theta$ has modulus
$D^{-1/2}$, conjugation preserves the norm, and $\sqn{e_u}=1$.
\end{proof}

\subsection{The resource theorem}\label{sec:resource-theorem}

\begin{theorem}\label{thm:resource}
Let $A$, $B$, $A'$, $B'$ and $R$ be finite sets, $\iota$ a finite nonempty set and $D=\card\iota$.
Let $\Lambda\in\LOCCp(A\times A',B\times B')$, and let $K^A_\rho\in\Mat{A\times A'}$ and
$K^B_\rho\in\Mat{B\times B'}$ for $\rho\in R$ be such that
$\Lambda(X)=\sum_{\rho\in R}\Ad_{K^A_\rho\otimes K^B_\rho}(X)$ for every $X$. Let
$i_A\colon\iota\to A'$ and $i_B\colon\iota\to B'$ be injective, $o_A\in A'$, $o_B\in B'$,
$U\in\Mat{A\times B}$, and $c_\rho\in\C$ for $\rho\in R$ with $\sum_{\rho\in R}\abs{c_\rho}^2=1$,
and suppose that
\[
D^{-1/2}\sum_{u\in\iota}\bigl(K^A_\rho\bigr)_{(x',a'),(x,i_A(u))}\bigl(K^B_\rho\bigr)_{(y',b'),(y,i_B(u))}
=c_\rho\,U_{(x',y'),(x,y)}\,\ind{a'=o_A\text{ and }b'=o_B}
\]
for all $\rho\in R$, $x,x'\in A$, $y,y'\in B$, $a'\in A'$ and $b'\in B'$.
\begin{enumerate}[label=(\alph*)]
\item There are $m\in\N$, real numbers $c'_t$ and LOCC channels $\Lambda'_t$ on $A\times B$,
  $t\in\nset m$, such that
  \[
  UX\ct U=\sum_{t\in\nset m}c'_t\Lambda'_t(X)\quad\text{for every }X\in\Mat{A\times B},\qquad
  \sum_{t\in\nset m}\abs{c'_t}=2D-1.
  \]
\item $\gam{\LOCC}{\Ad_U}\le2D-1$.
\item $\ct UU=\Id$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For an injective map $i\colon\iota\to\kappa$ into a finite set $\kappa$ and $v\in\C^\iota$ let
$\lift_i(v)\in\C^\kappa$ be the vector with $\lift_i(v)_{i(u)}=v_u$ and with zero entries outside
$i(\iota)$; then $\sqn{\lift_i(v)}=\sqn v$. Let $\Psi\in\C^{A'\times B'}$ have the entries
$\Psi_{a',b'}=D^{-1/2}\sum_{u\in\iota}\ind{i_A(u)=a'\text{ and }i_B(u)=b'}$, the maximally entangled
vector placed in the ancillas, and let $W,O\in\Matr{((A\times A')\times(B\times B'))}{(A\times B)}$
have the entries
\begin{gather*}
W_{((x,a'),(y,b')),(x_0,y_0)}=\ind{x=x_0\text{ and }y=y_0}\,\Psi_{a',b'},\\
O_{((x,a'),(y,b')),(x_0,y_0)}=\ind{x=x_0,\ y=y_0,\ a'=o_A\text{ and }b'=o_B}.
\end{gather*}
Three identities hold. First, the entry of $\Ad_W(X)$ at
$(((x,a'),(y,b')),((x_1,a''),(y_1,b'')))$ is $X_{(x,y),(x_1,y_1)}\Psi_{a',b'}\cj{\Psi_{a'',b''}}$.
By injectivity, $\Psi_{i_A(u),i_B(v)}=D^{-1/2}\ind{u=v}$ and $\Psi$ vanishes outside
$i_A(\iota)\times i_B(\iota)$, so \cref{prop:phase-states}(a), carried along $i_A$ and $i_B$, gives
with \cref{def:anc}
\begin{equation*}\tag{R1}
\Ad_W(X)=\sum_{t\in T_\iota}c_t\,\emb\bigl(X,\lift_{i_A}(L_t),\lift_{i_B}(R_t)\bigr)
\qquad\text{for every }X\in\Mat{A\times B}.
\end{equation*}
Second, the column of $W$ at $(x,y)$ is $D^{-1/2}\sum_ue_{((x,i_A(u)),(y,i_B(u)))}$, so the entries of
$(K^A_\rho\otimes K^B_\rho)W$ are the left sides of the hypothesis, and those of $OU$ are
$\ind{a'=o_A\text{ and }b'=o_B}U_{(x',y'),(x,y)}$; the hypothesis says
\begin{equation*}\tag{R2}
(K^A_\rho\otimes K^B_\rho)W=c_\rho\,OU\qquad\text{for every }\rho\in R.
\end{equation*}
Third, the entry of $\Ad_O(Y)$ at $(((x,a'),(y,b')),((x_1,a''),(y_1,b'')))$ is
$Y_{(x,y),(x_1,y_1)}$ if $a'=a''=o_A$ and $b'=b''=o_B$, and $0$ otherwise, so
$\tranc(\Ad_O(Y))=Y$ for every $Y\in\Mat{A\times B}$.

We now let the channel act on the expansion (R1). By (R2), $\Ad_{zM}=\abs z^2\Ad_M$,
$\Ad_M\circ\Ad_N=\Ad_{MN}$ and $\sum_\rho\abs{c_\rho}^2=1$,
\[
\Lambda(\Ad_W(X))=\sum_\rho\Ad_{(K^A_\rho\otimes K^B_\rho)W}(X)=\Ad_O(UX\ct U).
\]
The Kraus form makes $\Lambda$ linear, and $\tranc$ is linear; applying $\tranc$ and (R1) gives
$UX\ct U=\sum_{t\in T_\iota}c_t\Lambda'_t(X)$ with
$\Lambda'_t(X)=\tranc\bigl(\Lambda(\emb(X,\lift_{i_A}(L_t),\lift_{i_B}(R_t)))\bigr)$. By
\cref{prop:phase-states}(c) and $\sqn{\lift_i(v)}=\sqn v$ the two vectors are unit vectors, so
$\Lambda'_t$ is an LOCC channel by \cref{lem:ancillas}(b). Enumerating $T_\iota$ by $\nset m$ gives
the decomposition, of weight $\sum_t\abs{c_t}=2D-1$ by \cref{prop:phase-states}(b).

(b) Part (a) is an $\LOCC$-decomposition of $\Ad_U$ of weight $2D-1$, and
\cref{lem:decompositions}(a) gives the bound.

(c) If finitely many matrices $M_\rho$ satisfy $\sum_\rho\ct M_\rho M_\rho=\Id$, then
$\tr\sum_\rho\Ad_{M_\rho}(Y)=\tr\bigl(\sum_\rho\ct M_\rho M_\rho Y\bigr)=\tr Y$ by the cyclicity of
the trace. By \cref{prop:locc-sep}(c), $\Lambda$ therefore preserves the trace. So does $\Ad_W$,
since $\ct WW=\sqn\Psi\,\Id=\Id$, and so does $\Ad_O$, since $\tranc$ preserves the trace and
$\tranc(\Ad_O(Y))=Y$. Taking traces in $\Lambda(\Ad_W(X))=\Ad_O(UX\ct U)$ gives
$\tr X=\tr(UX\ct U)=\tr(\ct UUX)$ for every $X\in\Mat{A\times B}$; for $X=\munit qp$ this says
$(\ct UU)_{pq}=\ind{p=q}$.
\end{proof}

\subsection{Column-monomial matrices, tensor powers and orthonormal tables}\label{sec:resource-calculus}

\begin{definition}\label{def:column-monomial}
Let $\iota$ and $\kappa$ be sets. A \emph{column-monomial matrix} from $\iota$ to $\kappa$ is a pair
$M=(\tgt_M,\amp_M)$ of maps $\tgt_M\colon\iota\to\kappa$ and $\amp_M\colon\iota\to\C$. We use the
same letter for its matrix $M\in\Matr\kappa\iota$, with the entries
$M_{yx}=\ind{\tgt_M(x)=y}\amp_M(x)$, so that $Me_x=\amp_M(x)e_{\tgt_M(x)}$ for finite $\iota$ and
$\kappa$. For a column-monomial matrix $N$ from $\kappa$ to a set $\mu$, the composite $N\circ M$ is
the column-monomial matrix from $\iota$ to $\mu$ with $\tgt_{N\circ M}=\tgt_N\circ\tgt_M$ and
$\amp_{N\circ M}(x)=\amp_N(\tgt_M(x))\amp_M(x)$.
\end{definition}

\begin{lemma}\label{lem:column-monomial}
Let $\iota$, $\kappa$ and $\mu$ be sets and $M$, $N$ column-monomial matrices from $\iota$ to
$\kappa$ and from $\kappa$ to $\mu$.
\begin{enumerate}[label=(\alph*)]
\item If $\kappa$ is finite, then the matrix of $N\circ M$ is the product $NM$.
\item If $\kappa$ is finite, then
  $\bigl(\ct MM\bigr)_{xx'}=\ind{\tgt_M(x)=\tgt_M(x')}\cj{\amp_M(x)}\amp_M(x')$ for all
  $x,x'\in\iota$.
\item Let $\iota$, $\kappa$ and $O$ be finite, $M_o$ column-monomial matrices from $\iota$ to
  $\kappa$ for $o\in O$, and $\tau\colon\iota\to\kappa$ with $\tgt_{M_o}=\tau$ for every $o$. If
  $\sum_{o\in O}\cj{\amp_{M_o}(x)}\amp_{M_o}(x')=\ind{x=x'}$ for all $x,x'\in\iota$ with
  $\tau(x)=\tau(x')$, then $\sum_{o\in O}\ct{M_o}M_o=\Id$.
\item If $\iota$ is finite, $M$ is a column-monomial matrix from $\iota$ to $\iota$, $\tgt_M$ is
  injective and $\abs{\amp_M(x)}=1$ for every $x$, then $\ct MM=\Id$.
\item Let $\iota$ and $O$ be finite and $N_o\in\Mat\iota$ for $o\in O$ with
  $\sum_{o\in O}\ct N_oN_o=\Id$. If $V\in\Mat\iota$ satisfies $\ct VV=\Id$, then
  $\sum_o\ct{(N_oV)}(N_oV)=\Id$ and $\sum_o\ct{(VN_o)}(VN_o)=\Id$; if moreover $V'\in\Mat\iota$
  satisfies $\ct{V'}V'=\Id$, then $\sum_o\ct{(V'N_oV)}(V'N_oV)=\Id$.
\item Let $\iota$, $O$ and $O'$ be finite, and $N_o,N'_{o'}\in\Mat\iota$ for $o\in O$ and $o'\in O'$
  with $\sum_{o\in O}\ct N_oN_o=\Id$ and $\sum_{o'\in O'}\ct{N'_{o'}}N'_{o'}=\Id$. Then
  $\sum_{(o,o')\in O\times O'}\ct{(N'_{o'}N_o)}(N'_{o'}N_o)=\Id$.
\end{enumerate}
\end{lemma}

\begin{proof}
In a product with $M$ on the right only the row index $\tgt_M(x)$ of column $x$ contributes, which
gives (a) and (b); (c) and (d) follow from (b), with the injectivity of $\tgt_M$ in (d); (e) follows
from $\ct{(V'N_oV)}(V'N_oV)=\ct V\ct N_o(\ct{V'}V')N_oV$ and (f) from
$\sum_{o'}\ct{(N'_{o'}N_o)}(N'_{o'}N_o)=\ct N_o\bigl(\sum_{o'}\ct{N'_{o'}}N'_{o'}\bigr)N_o$, by summing
over $o$.
\end{proof}

\begin{definition}\label{def:tensor-power}
Let $S$ and $Q$ be sets, $k\in\N$, and $M_c\in\Mat{S\times Q}$ for $c\in\nset k$. The matrix
$\piK_cM_c\in\Mat{S^{\nset k}\times Q^{\nset k}}$ has the entries
\[
\Bigl(\piK_cM_c\Bigr)_{(p_1,p_2),(q_1,q_2)}=\prod_{c\in\nset k}(M_c)_{(p_1(c),p_2(c)),(q_1(c),q_2(c))}.
\]
\end{definition}

The index $(p_1,p_2)$ lists the first coordinates of the $k$ factors in $p_1$ and the second
coordinates in $p_2$; in the bipartite setting the first party holds $p_1$ and the second $p_2$, as in
\cref{def:zero-swap}.

\begin{lemma}\label{lem:tensor-powers}
Let $S$ and $Q$ be sets and $k\in\N$, and let $M_c,N_c\in\Mat{S\times Q}$ for $c\in\nset k$; in
(a), (b), (e) and (f) the sets $S$ and $Q$ are finite.
\begin{enumerate}[label=(\alph*)]
\item For functions $f_c\colon S\times Q\to\C$, $c\in\nset k$,
  $\sum_{(p_1,p_2)\in S^{\nset k}\times Q^{\nset k}}\prod_cf_c(p_1(c),p_2(c))=\prod_c\sum_{y\in S\times Q}f_c(y)$.
\item $\bigl(\piK_cM_c\bigr)\bigl(\piK_cN_c\bigr)=\piK_c(M_cN_c)$.
\item $\ct{\bigl(\piK_cM_c\bigr)}=\piK_c\ct M_c$.
\item $\piK_c\Id=\Id$.
\item Let $O$ be a finite set and $M_c(o)\in\Mat{S\times Q}$ for $c\in\nset k$ and $o\in O$ with
  $\sum_{o\in O}\ct{M_c(o)}M_c(o)=\Id$ for every $c$. Then
  $\sum_{o\in O^{\nset k}}\ct{\bigl(\piK_cM_c(o(c))\bigr)}\bigl(\piK_cM_c(o(c))\bigr)=\Id$.
\item If $\ct M_cM_c=\Id$ for every $c$, then $\ct{\bigl(\piK_cM_c\bigr)}\bigl(\piK_cM_c\bigr)=\Id$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is distributivity together with the bijection $r\mapsto(\mathrm{pr}_1\circ r,\mathrm{pr}_2\circ r)$
of $(S\times Q)^{\nset k}$ onto $S^{\nset k}\times Q^{\nset k}$; (b) is (a) applied to the entries of
the product; (c) and (d) are read off the entries; (e) follows from (b), (c), distributivity over
$O^{\nset k}$ and (d); and (f) from (b), (c) and (d).
\end{proof}

\begin{definition}\label{def:tables}
Let $d\in\N$ with $d\ge1$. For $x=(x_1,x_2)\in(\Zm d)^2$ and $p,t\in\Zm d$ put
\[
\bamp d(x;p,t)=\begin{cases}d^{-1/2}\,\om d(-x_2t)&\text{if }p=t+x_1,\\0&\text{otherwise.}\end{cases}
\]
For $c,f\in\Zm2$ put $\hamp(c,f)=2^{-1/2}\,\om2(cf)$, and for $s,t\in\Zm4$ put
$\famp(s,t)=\tfrac12\,\om4(-st)$.
\end{definition}

\begin{lemma}\label{lem:unitary-tables}
\begin{enumerate}[label=(\alph*)]
\item Let $n\in\N$ with $n\ge1$. For all $a,c\in\Zm n$ and every finite family $(a_q)_{q\in s}$ in
  $\Zm n$: $\abs{\om n(a)}=1$, $\cj{\om n(a)}=\om n(-a)$, $\om n(-a)\om n(a)=1$,
  $\om n(\sum_{q\in s}a_q)=\prod_{q\in s}\om n(a_q)$, and
  $\sum_{b\in\Zm n}\om n(bc)=n\ind{c=0}$.
\item Let $d\ge1$. For all $p,t,p',t'\in\Zm d$,
  $\sum_{x\in(\Zm d)^2}\cj{\bamp d(x;p,t)}\,\bamp d(x;p',t')=\ind{p=p'\text{ and }t=t'}$.
\item For all $f,f'\in\Zm2$, $\sum_{c\in\Zm2}\cj{\hamp(c,f)}\,\hamp(c,f')=\ind{f=f'}$.
\item For all $t,t'\in\Zm4$, $\sum_{s\in\Zm4}\cj{\famp(s,t)}\,\famp(s,t')=\ind{t=t'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\om n$ is a homomorphism from $\Zm n$ to the complex numbers of modulus $1$, and for $c\ne0$ the
character $b\mapsto\om n(bc)$ is nontrivial, since $\om n(c)=\exp(2\pi\iu\val c/n)\ne1$, so its sum
vanishes. (b) to (d): for $\sigma\in\R$, by (a), $\cj{\sigma\om n(a)}\,\sigma\om n(b)=\sigma^2\om n(b-a)$,
which turns each sum into a character sum of (a); in (b) the sum over $x_2$ gives $\ind{t=t'}$, and
then only $x_1=p-t$ contributes.
\end{proof}

\section{The lower bound for the zero swap}\label{sec:zs-lower}

This section defines the zero swap and proves part (a) of \cref{thm:zeroswap} in the form of
\cref{thm:zs-lower}, which holds for all $d,k\in\N$, and proves \cref{cor:zs-range}. The proof is an application of weak duality
(\cref{lem:decompositions}(f)) to the message witness $\Phimsg$ of \cref{prop:msg-lostar}, a
sum-linear functional with the value $d^{2k}$ at $\Uzs dk$ and absolute value at most $1$ on
$\LOs$. The functional applies a map to the matrix units $\munit{(0,a)}{(0,b)}$, in which Alice's
index is $0$ and Bob's indices $a$ and $b$ are messages, and adds up the entries at
$((a,c),(b,c))$, in which the messages stand on Alice's side and Bob's indices agree; it is a sum
of matrix-unit coherences, which the zero swap carries from Bob to Alice. For $k=1$ the bound of
\cref{thm:zs-lower} is used again in the proof of \cref{thm:ratio}.

\begin{definition}\label{def:zero-swap}
Let $d,k\in\N$. The map $\zs_d\colon\nset{d+1}^2\to\nset{d+1}^2$ is
\[
\zs_d(x,y)=\begin{cases}(x,y)&\text{if }x\ne0\text{ and }y\ne0,\\(y,x)&\text{otherwise.}\end{cases}
\]
The matrix $\Pzs dk\in\Mat{\TI dk\times\TI dk}$ has the entries
\[
(\Pzs dk)_{(p_1,p_2),(q_1,q_2)}=\prod_{c\in\nset k}\ind{(p_1(c),p_2(c))=\zs_d(q_1(c),q_2(c))},
\]
and $\Uzs dk\in\Op{\TI dk\times\TI dk}$ is the map $\Uzs dk(X)=\Pzs dkX\ct{\Pzs dk}$. We write
$\Pch d=\Uzs d1$. Since $\zs_d$ is an involution, $\ct{\Pzs dk}\Pzs dk=\Id$ and
$\Pzs dk\ct{\Pzs dk}=\Id$.
\end{definition}

The index set $\TI dk$ of each party is that of $(\C^{d+1})^{\otimes k}$; Alice holds the first
coordinate of every copy and Bob the second. The index set of $\Pch d$ is
$\TI d1\times\TI d1$, the index set of $\C^{d+1}\otimes\C^{d+1}$.

Throughout the rest of this section $d,k\in\N$. We write $0\in\TI dk$ for the constant function
with value $0$, and $e_0\in\C^{\TI dk}$ for the standard basis vector at this index. For a matrix
$K\in\Mat{\TI dk}$ we write $Ke_0\in\C^{\TI dk}$ for its column at $0$, that is,
$(Ke_0)_a=K_{a,0}$.

\begin{proposition}\label{prop:msg-lostar}
Let $d,k\in\N$. For $q=(q_1,q_2)\in\TI dk\times\TI dk$ let
$\zs_d^{(k)}(q)=(\sigma_1,\sigma_2)\in\TI dk\times\TI dk$ be given by
$(\sigma_1(c),\sigma_2(c))=\zs_d(q_1(c),q_2(c))$ for $c\in\nset k$. The \emph{message set} is
$\Msg=\{x\in\TI dk : x(c)\ne0\text{ for every }c\in\nset k\}$. For $v\in\C^{\TI dk}$ let
$\rmsg v\in\C^{\TI dk}$ be its restriction to $\Msg$, with $(\rmsg v)_a=v_a$ if $a\in\Msg$ and
$(\rmsg v)_a=0$ otherwise. The \emph{message witness} $\Phimsg\colon\Op{\TI dk\times\TI dk}\to\C$
is
\[
\Phimsg(N)=\sum_{a\in\Msg}\sum_{b\in\Msg}\sum_{c\in\TI dk}
N\bigl(\munit{(0,a)}{(0,b)}\bigr)_{(a,c),(b,c)}.
\]
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item For all $p,q\in\TI dk\times\TI dk$, $(\Pzs dk)_{p,q}=\ind{p=\zs_d^{(k)}(q)}$.
\item For every $y\in\TI dk$, $\zs_d^{(k)}(0,y)=(y,0)$.
\item $\card\Msg=d^k$.
\item $\Phimsg$ is sum-linear.
\item $\Phimsg(\Uzs dk)=d^{2k}$.
\item For all $L\in\Mat{\TI dk}$, $v\in\C^{\TI dk}$ and $c\in\TI dk$,
  $(L\,\rmsg v)_c=\sum_{a\in\Msg}L_{ca}v_a$.
\item For all $K,L\in\Mat{\TI dk}$, $\Phimsg(\Ad_{K\otimes L})=\sqn{L\,\rmsg(Ke_0)}$.
\item For every $K\in\Mat{\TI dk}$, $\sqn{\rmsg(Ke_0)}\le\sqn{Ke_0}$.
\item For every $G\in\Op{\TI dk\times\TI dk}$ in $\LOs$, $\abs{\Phimsg(G)}\le1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) A finite product of indicators is the indicator of the conjunction, and the conjunction over
$c\in\nset k$ of the equations $(p_1(c),p_2(c))=\zs_d(q_1(c),q_2(c))$ says $p=\zs_d^{(k)}(q)$.

(b) Since the first argument of $\zs_d(0,y_0)$ is $0$, the second case of \cref{def:zero-swap}
gives $\zs_d(0,y_0)=(y_0,0)$ for every $y_0\in\nset{d+1}$; apply this to every coordinate.

(c) $\Msg$ is the set of functions $\nset k\to\nset{d+1}\setminus\{0\}$, and
$\card{\nset{d+1}\setminus\{0\}}=d$.

(d) For fixed $Y$ and indices $p,q$ the functional $N\mapsto N(Y)_{pq}$ is sum-linear, and finite
sums of sum-linear functionals are sum-linear (\cref{lem:decompositions}(e)(i) and (ii));
$\Phimsg$ is the finite sum of the functionals $N\mapsto N(\munit{(0,a)}{(0,b)})_{(a,c),(b,c)}$.

(e) For every matrix $M$ with finite index sets, $\Ad_M(\munit pq)_{xy}=M_{xp}\cj{M_{yq}}$. With
$P=\Pzs dk$ and $\Uzs dk=\Ad_P$, the term of $\Phimsg(\Uzs dk)$ indexed by $a,b,c$ is therefore
$P_{(a,c),(0,a)}\cj{P_{(b,c),(0,b)}}$. By (a) and (b),
$P_{(a,c),(0,a)}=\ind{(a,c)=(a,0)}=\ind{c=0}$, and likewise for $b$, so the term is $\ind{c=0}$.
Summing over $c$ gives $1$ for every pair $a,b\in\Msg$, and summing over these pairs gives
$\card\Msg^2=d^{2k}$ by (c).

(f) The terms with $a\notin\Msg$ of $\sum_aL_{ca}(\rmsg v)_a$ vanish, and the others are
$L_{ca}v_a$.

(g) As in (e), and since $(K\otimes L)_{(a,c),(0,a)}=K_{a,0}L_{ca}$, the term indexed by $a,b,c$ of
$\Phimsg(\Ad_{K\otimes L})$ is $(L_{ca}K_{a,0})\cj{(L_{cb}K_{b,0})}$. For fixed $c$ the sum of these
terms over $a,b\in\Msg$ is $\abs{z_c}^2$ with $z_c=\sum_{a\in\Msg}L_{ca}K_{a,0}$, and
$z_c=(L\,\rmsg(Ke_0))_c$ by (f). Summing over $c$ gives $\sqn{L\,\rmsg(Ke_0)}$.

(h) Termwise, $\abs{(\rmsg(Ke_0))_a}^2$ equals $\abs{K_{a,0}}^2$ for $a\in\Msg$ and $0$ otherwise.

(i) Let $r,s$, $K_{i,l}$, $L_{j,m}$ and $a_{ij}$ be as in \cref{def:lostar} for $G$. For
$(i,j)\in\N\times\N$ let $G_{ij}$ be the map
$X\mapsto a_{ij}\sum_{l\in\nset r}\sum_{m\in\nset s}\Ad_{K_{i,l}\otimes L_{j,m}}(X)$. Then
$\sum_{(i,j)}G_{ij}(X)=G(X)$ for every $X$, so property (c) of \cref{def:sum-linear} and (d) give
$\sum_{(i,j)\in\N\times\N}\Phimsg(G_{ij})=\Phimsg(G)$ as an unconditional sum. By
\cref{lem:decompositions}(e)(iii), which evaluates a sum-linear functional on a multiple of a
finite sum of maps $\Ad_M$, and by (g),
\[
\Phimsg(G_{ij})=y_{ij}:=a_{ij}\,g_{ij},\qquad
g_{ij}=\sum_{l\in\nset r}\sum_{m\in\nset s}\sqn{L_{j,m}\,\rmsg(K_{i,l}e_0)}.
\]
We apply \cref{lem:instruments}(d) to $y$ and the majorant $g$ on the index set $\N\times\N$.
Clearly $g_{ij}\ge0$, and $\abs{y_{ij}}\le g_{ij}$ because $\abs{a_{ij}}\le1$. Let
$F\subseteq\N\times\N$ be finite, and let $F_1$ and $F_2$ be its images under the two
projections, so that $F\subseteq F_1\times F_2$. Since $g\ge0$,
\begin{align*}
\sum_{(i,j)\in F}g_{ij}
&\le\sum_{i\in F_1}\sum_{l\in\nset r}\sum_{j\in F_2}\sum_{m\in\nset s}
\sqn{L_{j,m}\,\rmsg(K_{i,l}e_0)}
\le\sum_{i\in F_1}\sum_{l\in\nset r}\sqn{\rmsg(K_{i,l}e_0)}\\
&\le\sum_{i\in F_1}\sum_{l\in\nset r}\sqn{K_{i,l}e_0}
\le\sqn{e_0}=1.
\end{align*}
The second inequality is \cref{lem:instruments}(b) for Bob's family $(L_{j,m})$, which satisfies
$\sum_j\sum_m\ct L_{j,m}L_{j,m}=\Id$, applied for each $(i,l)$ to the vector
$\rmsg(K_{i,l}e_0)$ and the finite set $F_2$; the third is (h); the fourth is
\cref{lem:instruments}(b) for Alice's family $(K_{i,l})$, applied to $e_0$ and $F_1$. So every
finite partial sum of $g$ is at most $1$, and \cref{lem:instruments}(d) gives
$\abs{\Phimsg(G)}\le1$.
\end{proof}

\begin{theorem}\label{thm:zs-lower}
Let $d,k,m\in\N$, let $c_0,\dots,c_{m-1}\in\R$, and let
$G_0,\dots,G_{m-1}\in\Op{\TI dk\times\TI dk}$ be in $\LOs$ with
\[
\Pzs dk\,X\,\ct{\Pzs dk}=\sum_{t\in\nset m}c_tG_t(X)\qquad\text{for every }
X\in\Mat{\TI dk\times\TI dk}.
\]
Then $d^{2k}\le\sum_{t\in\nset m}\abs{c_t}$.
\end{theorem}

\begin{proof}
The hypothesis says that $(c_t,G_t)_{t\in\nset m}$ is an $\LOs$-decomposition of $\Uzs dk$. By
\cref{prop:msg-lostar}, $\Phimsg$ is sum-linear (part (d)), $\abs{\Phimsg}\le1$ on $\LOs$
(part (i)), and $\Phimsg(\Uzs dk)=d^{2k}$ is real (part (e)). Weak duality
(\cref{lem:decompositions}(f)) gives $\sum_t\abs{c_t}\ge d^{2k}$.
\end{proof}

\begin{proof}[Proof of \cref{cor:zs-range}]
(a) Let $\Phi(N)=\sum_{a\in\TI dk}\sum_{b\in\TI dk}\sum_{c\in\TI dk}
N\bigl(\munit{(0,a)}{(0,b)}\bigr)_{(a,c),(b,c)}$, the message witness with $\TI dk$ in place of
$\Msg$. The proofs of parts (d), (e) and (g) of \cref{prop:msg-lostar}, with $\TI dk$ in place of
$\Msg$ and the identity in place of $\rmsg$, show that $\Phi$ is sum-linear, that
$\Phi(\Uzs dk)=\card{\TI dk}^2=(d+1)^{2k}$, and that $\Phi(\Ad_{K\otimes L})=\sqn{LKe_0}$ for all
$K,L\in\Mat{\TI dk}$. The proof of part (i), with the step that uses part (h) omitted, gives
$\abs{\Phi(G)}\le1$ for every $G\in\LOs$, and weak duality (\cref{lem:decompositions}(f)) gives
$\sum_t\abs{c_t}\ge(d+1)^{2k}$.

(b) By (a), every $\LOs$-decomposition of $\Uzs dk$ has weight at least $(d+1)^{2k}$, and so has
the infimum of these weights (\cref{def:cost}).

(c) Let $q=(d+1)^2$, so that $4d\le q$. If $2(4d)^{k_0}\le q^{k_0}$ and $k\ge k_0$, then
$2(4d)^k\le q^k$, since $(4d)^{k-k_0}\le q^{k-k_0}$. For $d\ge6$, $8d\le(d+1)^2$ because
$d^2-6d+1>0$; for $d=4,5$ and $k=2$, $2\cdot16^2=512\le625$ and $2\cdot20^2=800\le1296$; for $d=3$ and $k=3$,
$2\cdot12^3=3456\le4096$; for $d=2$ and $k=6$, $2\cdot8^6=524288\le531441=3^{12}$. This gives the
condition as sufficient. Conversely, $2\cdot4^k>4^k$ for $d=1$; $2\cdot8^k>9^k$ for $d=2$ and
$k\le5$, since $9^5=59049<65536=2\cdot8^5$; $24>16$ and $288>256$ for $d=3$ and $k\le2$; and
$32>25$ and $40>36$ for $d=4,5$ and $k=1$.

(d) Under the condition of (c), $2(4d)^k\le(d+1)^{2k}$, so
$\gam{\LOCC}{\Uzs dk}\le2(4d)^k-1<(d+1)^{2k}\le\gam{\LOs}{\Uzs dk}$ by \cref{thm:zeroswap}(c) and
(b).
\end{proof}

\section{An LOCC protocol for the zero swap}\label{sec:zs-protocol}

This section proves parts (b) and (c) of \cref{thm:zeroswap}, part (b) in the form of
\cref{thm:zs-upper}. We construct, for one copy of $\C^{d+1}\otimes\C^{d+1}$, an LOCC protocol with
six rounds which, with a maximally entangled resource of Schmidt rank $4d$ on the ancillas, maps
every input basis vector $e_{x_A}\otimes e_{x_B}$ on every branch to the same multiple of
$e_{\zs_d(x_A,x_B)}$ with clean ancillas (\cref{prop:zs-one-copy}(c)). Running $k$ copies in
parallel (\cref{prop:zs-k-copies}) and applying the resource theorem \cref{thm:resource} with
$D=(4d)^k$ gives an LOCC decomposition of $\Uzs dk$ of weight $2(4d)^k-1$. For $k=1$ this bound is
used again in \cref{sec:ratio}.

All local operations of the protocol are column-monomial matrices (\cref{def:column-monomial});
we write $NM$ for the composite $N\circ M$, whose matrix is the product
(\cref{lem:column-monomial}(a)). A finite family
$(M_o)_{o\in O}$ of square matrices is \emph{complete} if $\sum_{o\in O}\ct M_oM_o=\Id$.

\subsection{The protocol}\label{sec:zs-protocol-ops}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
coordinate & set & content\\
\midrule
$s$ & $\nset{d+1}$ & system\\
$f$ & $\Zm2$ & flag\\
$m$ & $\Zm d$ & message\\
$p$ & $\Zm d$ & port of the teleportation\\
$a_1$ & $\Zm2$ & resource qubit; carries Alice's flag to Bob\\
$a_2$ & $\Zm2$ & resource qubit; carries Bob's flag to Alice\\
$t$ & $\Zm d$ & resource qudit\\
\bottomrule
\end{tabular}
\caption{The coordinates of a label $\xi=(s;f,m,p,a_1,a_2,t)\in\mathcal L_d$ of one copy; each
party holds one such label.}
\label{tab:zs-registers}
\end{table}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
operation & condition & change of $\xi$ & amplitude\\
\midrule
$C$ & & $(s,f,m)\mapsto\theta(s,f,m)$ & $1$\\
$\Pi^A_r$ & & $a_1\mapsto0$ & $\ind{a_1+f=r}$\\
$\Pi^B_r$ & & $a_2\mapsto0$ & $\ind{a_2+f=r}$\\
$T^A_r$ & & $a_2\mapsto a_2+r$ & $1$\\
$T^B_r$ & & $a_1\mapsto a_1+r$ & $1$\\
$L^A$ & $f=1$, $a_2=0$ & $m\leftrightarrow p$ & $1$\\
$L^B$ & $a_1=0$, $f=1$ & $m\leftrightarrow p$ & $1$\\
$D^A_x$ & not ($f=0$, $a_2=1$) & $p\mapsto0$, $t\mapsto0$ & $\bamp d(x;p,t)$; else $d^{-1}$\\
$D^B_y$ & $a_1=0$, $f=1$ & $p\mapsto0$, $t\mapsto0$ & $\bamp d(y;p,t)$; else $d^{-1}$\\
$Z^A_y$ & $f=0$, $a_2=1$ & $t\mapsto t+y_1$ & $\om d(y_2t)$\\
$Z^B_x$ & not ($a_1=0$, $f=1$) & $t\mapsto t+x_1$ & $\om d(x_2t)$\\
$R^A$ & $f=0$, $a_2=1$ & $m\leftrightarrow t$ & $1$\\
$R^B$ & $a_1=1$, $f=0$ & $m\leftrightarrow t$ & $1$\\
$H_c$ & & $f\mapsto0$ & $\hamp(c,f)$\\
$F^A_c$ & & none & $\om2(ca_2)$\\
$F^B_c$ & & none & $\om2(ca_1)$\\
$W^A$ & & $f\leftrightarrow a_2$ & $1$\\
$W^B$ & & $f\leftrightarrow a_1$ & $1$\\
\bottomrule
\end{tabular}
\caption{The local operations of one copy, for $r,c\in\Zm2$ and $x,y\in\mathcal B_d$, at the label
$\xi=(s;f,m,p,a_1,a_2,t)$. Where a condition is given and fails, the operation leaves $\xi$
unchanged with amplitude $1$, except that $D^A_x$ and $D^B_y$ then have amplitude $d^{-1}$; an
arrow $\leftrightarrow$ exchanges two coordinates.}
\label{tab:zs-operations}
\end{table}

\begin{definition}\label{def:zs-rounds}
Let $d\ge1$. Put $Q_d=\Zm2\times\Zm d\times\Zm d\times\Zm2\times\Zm2\times\Zm d$ and
$\mathcal L_d=\nset{d+1}\times Q_d$, with labels written as in \cref{tab:zs-registers}, and
\[
\mathcal R_d=\Zm2\times\Zm2\times\Zm d,\qquad\mathcal B_d=\Zm d\times\Zm d,\qquad
\Omega_d=\Zm2\times\Zm2\times\mathcal B_d\times(\mathcal B_d\times\Zm2)\times\Zm2,
\]
with elements $x=(x_1,x_2)$ of $\mathcal B_d$ and $\rho=(r_1,r_2,x,(y,c'),c)$ of $\Omega_d$. For
$u=(u_1,u_2,\kappa)\in\mathcal R_d$ put $q(u)=(0,0,0,u_1,u_2,\kappa)\in Q_d$, and put
$q_0=(0,0,0,0,0,0)$. For $s\in\nset{d+1}$ and $\nu\in\Zm d$ let $\varepsilon(s)=\ind{s\ne0}\in\Zm2$,
$\mu(s)=(s\tm1)\bmod d\in\Zm d$ and $\bar\mu(\nu)=\val\nu+1\in\nset{d+1}$, and let
$\theta\colon\nset{d+1}\times\Zm2\times\Zm d\to\nset{d+1}\times\Zm2\times\Zm d$ be
\[
\theta(s,f,m)=\begin{cases}
(0,1,\mu(s))&\text{if }s\ne0,\ f=0\text{ and }m=0,\\
(\bar\mu(m),0,0)&\text{if }s=0\text{ and }f=1,\\
(s,f,m)&\text{otherwise.}
\end{cases}
\]
The operations of \cref{tab:zs-operations} are column-monomial matrices on $\mathcal L_d$, with the
Bell table $\bamp d$ and the Hadamard table $\hamp$ of \cref{def:tables}. For
$r_1,r_2,c,c'\in\Zm2$ and $x,y\in\mathcal B_d$ the rounds are
\begin{gather*}
M_1(r_1)=\Pi^A_{r_1}C,\qquad M_2(r_1,r_2)=\Pi^B_{r_2}T^B_{r_1}C,\qquad
M_3(r_2,x)=D^A_xL^AT^A_{r_2},\\
M_4(x,(y,c'))=H_{c'}R^BZ^B_xD^B_yL^B,\qquad
M_5((y,c'),c)=CW^AF^A_{c'}H_cR^AZ^A_y,\qquad M_6(c)=CW^BF^B_c,
\end{gather*}
and for $\rho=(r_1,r_2,x,(y,c'),c)\in\Omega_d$
\[
K_A(\rho)=M_5((y,c'),c)\,M_3(r_2,x)\,M_1(r_1),\qquad
K_B(\rho)=M_6(c)\,M_4(x,(y,c'))\,M_2(r_1,r_2).
\]
\end{definition}

Rounds $1$, $3$ and $5$ act on Alice's label and rounds $2$, $4$ and $6$ on Bob's; each round is
chosen by the outcome of the preceding round only. The intended reading, which
\cref{prop:zs-one-copy} verifies, is as follows. In rounds $1$ and $2$ each party moves a nonzero
input $s$ into the flag $f=1$ and the message $m=\mu(s)$ by $C$, and the flags are exchanged
through the two resource qubits by the parity measurements $\Pi^A$, $\Pi^B$ and the corrections
$T^B$, $T^A$. After round $2$ Bob holds Alice's flag. At the beginning of round $3$, Alice applies
the correction determined by $r_2$, obtaining Bob's flag. In rounds $3$ and $4$ the resource
qudit serves one teleportation ($L$ loads the port, $D$ is the Bell measurement, $Z$ the
correction, $R$ retrieves the message), in the direction fixed by the two flags. When the flags
differ, the nonzero message is teleported to the other party. When they agree, Alice teleports
the zero port and both original messages remain in place. The inactive Bell measurement has
amplitude $1/d$ for each of its $d^2$ outcomes and acts identically on the local label. In rounds
$4$ to $6$ each party erases its flag by the measurement $H$, the other party repairs the sign by
$F$ from its copy of that flag, and each party decodes its label by $W$ and $C$.

\begin{lemma}\label{lem:zs-rounds-complete}
Let $d\ge1$, $r,c\in\Zm2$ and $x,y\in\mathcal B_d$.
\begin{enumerate}[label=(\alph*)]
\item $\varepsilon(0)=0$, $\varepsilon(s)=1$ for $s\ne0$, and $\mu(0)=0$; for every $\nu\in\Zm d$,
$\bar\mu(\nu)\ne0$ and $\mu(\bar\mu(\nu))=\nu$; for every $s\ne0$, $\bar\mu(\mu(s))=s$.
\item For every $s\in\nset{d+1}$ and $\nu\in\Zm d$, $\theta(s,0,0)=(0,\varepsilon(s),\mu(s))$ and
$\theta(0,1,\nu)=(\bar\mu(\nu),0,0)$; $\theta\circ\theta$ is the identity; and $q$ is injective.
\item Each $M$ among $C$, $T^A_r$, $T^B_r$, $L^A$, $L^B$, $R^A$, $R^B$, $Z^A_y$, $Z^B_x$, $F^A_c$, $F^B_c$,
$W^A$, $W^B$ satisfies $\ct MM=\Id$.
\item The families $(\Pi^A_r)_{r\in\Zm2}$, $(\Pi^B_r)_{r\in\Zm2}$, $(H_c)_{c\in\Zm2}$,
$(D^A_x)_{x\in\mathcal B_d}$ and $(D^B_y)_{y\in\mathcal B_d}$ are complete.
\item The family $(M_1(r_1))_{r_1}$ is complete; for all fixed earlier arguments the families
$(M_2(r_1,r_2))_{r_2}$, $(M_3(r_2,x))_{x}$, $(M_4(x,(y,c')))_{(y,c')}$ and
$(M_5((y,c'),c))_{c}$ are complete; and $\ct{M_6(c)}M_6(c)=\Id$ for every $c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) follow from the definitions; (c) and (d) follow from \cref{lem:column-monomial}(d)
and (c) with \cref{lem:unitary-tables}(a)--(c), since the targets in (c) are injective and the
members of each family in (d) share their target; and (e) follows from (c), (d) and
\cref{lem:column-monomial}(a), (e), (f).
\end{proof}

\subsection{One copy}\label{sec:zs-protocol-one}

\begin{proposition}\label{prop:zs-one-copy}
Let $d\ge1$. For $x_A,x_B\in\nset{d+1}$ and $\rho=(r_1,r_2,x,(y,c'),c)\in\Omega_d$ put
\[
\kappa^*(x_A,x_B,\rho)=\begin{cases}
\mu(x_B)-y_1&\text{if }x_A=0\text{ and }x_B\ne0,\\
\mu(x_A)-x_1&\text{if }x_A\ne0\text{ and }x_B=0,\\
-x_1&\text{otherwise,}
\end{cases}
\]
and $\bar u(x_A,x_B,\rho)=(r_1+\varepsilon(x_A),\,r_2+\varepsilon(x_B),\,
\kappa^*(x_A,x_B,\rho))\in\mathcal R_d$. Let $x_A,x_B\in\nset{d+1}$ and $\rho\in\Omega_d$, and
write $(z_A,z_B)=\zs_d(x_A,x_B)$, $\bar u=\bar u(x_A,x_B,\rho)$, $M=K_A(\rho)$ and $N=K_B(\rho)$.
\begin{enumerate}[label=(\alph*)]
\item $\tgt_M(x_A,q(\bar u))=(z_A,q_0)$, $\tgt_N(x_B,q(\bar u))=(z_B,q_0)$, and
\[
\amp_M(x_A,q(\bar u))\,\amp_N(x_B,q(\bar u))=d^{-1/2}\cdot d^{-1}\cdot\tfrac12.
\]
\item For every $u\in\mathcal R_d$ with $u\ne\bar u$, $\amp_M(x_A,q(u))\,\amp_N(x_B,q(u))=0$.
\item $\card{\mathcal R_d}=4d$, and for all $\xi_A,\xi_B\in\mathcal L_d$
\[
\card{\mathcal R_d}^{-1/2}\sum_{u\in\mathcal R_d}M_{\xi_A,(x_A,q(u))}\,N_{\xi_B,(x_B,q(u))}
=(4d^2)^{-1}\,\ind{\xi_A=(z_A,q_0)\text{ and }\xi_B=(z_B,q_0)}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
The target of $M$ at a label is obtained by applying the targets of the operations of rounds
$1$, $3$ and $5$ in turn, and its amplitude is the product of their amplitudes, each taken at the
label reached before it (\cref{def:column-monomial}); the same holds for $N$ with rounds $2$, $4$
and $6$. Write $f_A=\varepsilon(x_A)$, $f_B=\varepsilon(x_B)$ and $u=(u_1,u_2,\kappa)$, and start
from Alice's label $(x_A;q(u))$ and Bob's label $(x_B;q(u))$.

Rounds $1$ and $2$. By \cref{lem:zs-rounds-complete}(b), $C$ turns $(x_A,0,0)$ into
$(0,f_A,\mu(x_A))$ and $(x_B,0,0)$ into $(0,f_B,\mu(x_B))$. Then $\Pi^A_{r_1}$ has amplitude
$\ind{u_1+f_A=r_1}$, and $\Pi^B_{r_2}$, after $T^B_{r_1}$, has amplitude $\ind{u_2+f_B=r_2}$. If
one of these indicators vanishes, so does the product of the amplitudes. Otherwise
$u_1=r_1+f_A$ and $u_2=r_2+f_B$ (in $\Zm2$, $a+b=e$ gives $a=e+b$, and $a+b+b=a$), so that
$T^B_{r_1}$ writes $u_1+r_1=f_A$ into Bob's $a_1$, and $T^A_{r_2}$, the first operation of round
$3$, writes $u_2+r_2=f_B$ into Alice's $a_2$. With amplitude $1$ so far, the labels are then
\[
\text{Alice: }(0;f_A,\mu(x_A),0,0,f_B,\kappa),\qquad
\text{Bob: }(0;f_B,\mu(x_B),0,f_A,0,\kappa).
\]
We assume this from now on, with $\kappa\in\Zm d$ arbitrary; then $u=\bar u$ exactly when
$\kappa=\kappa^*(x_A,x_B,\rho)$.

The remaining operations. Up to the erasures $H$, Alice's pair $(f,a_2)$ and Bob's pair $(a_1,f)$
both equal $(f_A,f_B)$, since no operation before $H$ changes them. Hence by
\cref{tab:zs-operations} the conditional operations act as follows: in the case
$(f_A,f_B)=(0,1)$, $L^B$, $D^B_y$ (measuring), $Z^A_y$ and $R^A$ are active, and $L^A$, $D^A_x$,
$Z^B_x$, $R^B$ are not; in the three other cases $D^A_x$ measures and $Z^B_x$ is active, $L^A$ and
$R^B$ are active exactly for $(1,0)$, and $L^B$, $D^B_y$, $Z^A_y$, $R^A$ are not. So exactly one
Bell measurement measures, with the outcome $z$ and at the port value $p_0$ of
\cref{tab:zs-cases}: before it, its party's port holds $p_0$ (loaded by $L$ in the two cases with
different flags, and $0$ otherwise) and its qudit holds $\kappa$. It has the amplitude
$\bamp d(z;p_0,\kappa)=\ind{p_0=\kappa+z_1}\,d^{-1/2}\om d(-z_2\kappa)$ and sets $p$ and $t$ to
$0$. The other Bell measurement has amplitude $d^{-1}$ and changes nothing, and the active
correction $Z$ of the other party has the same outcome $z$ and replaces that party's $t=\kappa$
by $\kappa+z_1$ with amplitude $\om d(z_2\kappa)$. In the cases with different flags, $R$ of the
other party then exchanges $t$ with its message, which is $\mu(0)=0$; so that party ends with
$m=\kappa+z_1$ and $t=0$, while the measuring party has $m=0$ after $L$. In the cases with equal
flags, the messages stay $\mu(x_A)$ and $\mu(x_B)$ and the corrected party ends with
$t=\kappa+z_1$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cccccccc@{}}
\toprule
$(f_A,f_B)$ & measuring & $z$ & $p_0$ & $\kappa^*$ & Alice before $C$ & Bob before $C$ &
$(z_A,z_B)$\\
\midrule
$(0,0)$ & Alice & $x$ & $0$ & $-x_1$ & $f=0$, $m=0$ & $f=0$, $m=0$ & $(0,0)$\\
$(0,1)$ & Bob & $y$ & $\mu(x_B)$ & $\mu(x_B)-y_1$ & $f=1$, $m=\mu(x_B)$ & $f=0$, $m=0$ &
$(x_B,0)$\\
$(1,0)$ & Alice & $x$ & $\mu(x_A)$ & $\mu(x_A)-x_1$ & $f=0$, $m=0$ & $f=1$, $m=\mu(x_A)$ &
$(0,x_A)$\\
$(1,1)$ & Alice & $x$ & $0$ & $-x_1$ & $f=1$, $m=\mu(x_A)$ & $f=1$, $m=\mu(x_B)$ &
$(x_A,x_B)$\\
\bottomrule
\end{tabular}
\caption{The four cases of the proof of \cref{prop:zs-one-copy}: the Bell measurement that
measures, its outcome $z$ and port value $p_0$, the surviving value $\kappa^*=p_0-z_1$ of the
resource qudit, the flag and message of each party before the final $C$ for $\kappa=\kappa^*$
(all other coordinates are then $0$), and $\zs_d(x_A,x_B)$.}
\label{tab:zs-cases}
\end{table}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
operations & product of the amplitudes\\
\midrule
$\Pi^A_{r_1}$, $\Pi^B_{r_2}$ & $\ind{u_1+f_A=r_1}\ind{u_2+f_B=r_2}$\\
measuring Bell measurement & $\ind{p_0=\kappa+z_1}\,d^{-1/2}\om d(-z_2\kappa)$\\
other Bell measurement & $d^{-1}$\\
active correction $Z$ & $\om d(z_2\kappa)$\\
$H_c$ (Alice), $H_{c'}$ (Bob) & $\tfrac12\,\om2(cf_A)\,\om2(c'f_B)$\\
$F^A_{c'}$, $F^B_c$ & $\om2(c'f_B)\,\om2(cf_A)$\\
all other operations & $1$\\
\midrule
branch at $u=\bar u$ & $d^{-1/2}\cdot d^{-1}\cdot\frac12$\\
with the resource normalisation $\card{\mathcal R_d}^{-1/2}=(4d)^{-1/2}$ & $(4d^2)^{-1}$\\
\bottomrule
\end{tabular}
\caption{The amplitudes along one branch in the proof of \cref{prop:zs-one-copy}.}
\label{tab:zs-scalars}
\end{table}

Erasure, signs and decoding. Alice's $H_c$ meets $f=f_A$ and has amplitude
$2^{-1/2}\om2(cf_A)$, and her $F^A_{c'}$ meets $a_2=f_B$ and has amplitude $\om2(c'f_B)$; Bob's
$H_{c'}$ meets $f=f_B$ and his $F^B_c$ meets $a_1=f_A$. Since $\om2(a)^2=\om2(2a)=1$, the product
of these four amplitudes is $\frac12$ (\cref{tab:zs-scalars}). Then $W^A$ and $W^B$ move the copied
flags into $f$ and clear $a_2$ and $a_1$, so that before the final $C$ Alice has $f=f_B$ and Bob
has $f=f_A$. Now let $\kappa=\kappa^*$, that is $\kappa+z_1=p_0$. The corrected party's qudit or
message then holds $p_0$, which is $0$ in the cases with equal flags and the teleported message
$\mu(x_B)$ or $\mu(x_A)$ otherwise; this gives the column ``before $C$'' of \cref{tab:zs-cases},
with all other coordinates $0$. By \cref{lem:zs-rounds-complete}(a), (b), $C$ fixes $(0,0,0)$ and
turns $(0,1,\mu(x))$ with $x\ne0$ into $(x,0,0)$, so the final labels are $(z_A,q_0)$ and
$(z_B,q_0)$ with $(z_A,z_B)=\zs_d(x_A,x_B)$ as in the last column. All other amplitudes are $1$,
so the product of the amplitudes is the product of the column of \cref{tab:zs-scalars}, which at
$\kappa=\kappa^*$ is $d^{-1/2}d^{-1}\frac12$, since $\om d(-a)\om d(a)=1$. This proves (a).

(b) Let $u\ne\bar u$. If $u_1+f_A\ne r_1$ or $u_2+f_B\ne r_2$, the product vanishes by rounds $1$
and $2$. Otherwise $u_1$, $u_2$ are the first two coordinates of $\bar u$, so
$\kappa\ne\kappa^*=p_0-z_1$, and the factor $\ind{p_0=\kappa+z_1}$ of the measuring Bell
measurement vanishes; the labels up to that factor were computed above for arbitrary $\kappa$.

(c) $\card{\mathcal R_d}=2\cdot2\cdot d=4d$. Since
$M_{\xi_A,\zeta}N_{\xi_B,\zeta'}=\amp_M(\zeta)\amp_N(\zeta')
\ind{\tgt_M(\zeta)=\xi_A}\ind{\tgt_N(\zeta')=\xi_B}$, the terms with $u\ne\bar u$ vanish by (b),
and the term $u=\bar u$ is $d^{-1/2}d^{-1}\frac12\ind{\xi_A=(z_A,q_0)\text{ and }\xi_B=(z_B,q_0)}$
by (a). Finally $(4d)^{-1/2}\cdot d^{-1/2}d^{-1}\frac12=(4d^2)^{-1}$.
\end{proof}

\subsection{\texorpdfstring{$k$}{k} copies and the upper bound}\label{sec:zs-protocol-k}

For $k$ copies the local index set of each party is
$\mathcal L^{(k)}_d=\TI dk\times Q_d^{\nset k}$, the index set $S^{\nset k}\times Q^{\nset k}$ of
\cref{def:tensor-power} for $S=\nset{d+1}$ and $Q=Q_d$, with the system indices first; $\piK$ is
the tensor power defined there.

\begin{proposition}\label{prop:zs-k-copies}
Let $d\ge1$ and $k\in\N$. For $\rho\in\Omega_d^{\nset k}$ and $u\in\mathcal R_d^{\nset k}$ put
\[
K^{(k)}_A(\rho)=\piK_{i\in\nset k}K_A(\rho_i),\qquad
K^{(k)}_B(\rho)=\piK_{i\in\nset k}K_B(\rho_i),\qquad
q^{(k)}(u)=\bigl(i\mapsto q(u_i)\bigr)\in Q_d^{\nset k}.
\]
\begin{enumerate}[label=(\alph*)]
\item There is an LOCC protocol $\Lambda\in\LOCCp(\mathcal L^{(k)}_d,\mathcal L^{(k)}_d)$ with
\[
\Lambda(X)=\sum_{\rho\in\Omega_d^{\nset k}}\Ad_{K^{(k)}_A(\rho)\otimes K^{(k)}_B(\rho)}(X)
\qquad\text{for every }X.
\]
\item $\card{\Omega_d}=16d^4$, and $\sum_{\rho\in\Omega_d^{\nset k}}\abs{(4d^2)^{-k}}^2=1$.
\item The map $q^{(k)}$ is injective.
\item For all $\rho\in\Omega_d^{\nset k}$, $v,w\in\TI dk$ and
$\xi_A=(\xi_{A,1},\xi_{A,2})$, $\xi_B=(\xi_{B,1},\xi_{B,2})$ in $\mathcal L^{(k)}_d$,
\begin{multline*}
\card{\mathcal R_d^{\nset k}}^{-1/2}\sum_{u\in\mathcal R_d^{\nset k}}
K^{(k)}_A(\rho)_{\xi_A,(v,q^{(k)}(u))}\,K^{(k)}_B(\rho)_{\xi_B,(w,q^{(k)}(u))}\\
=(4d^2)^{-k}\,(\Pzs dk)_{(\xi_{A,1},\xi_{B,1}),(v,w)}\,
\ind{\xi_{A,2}=\xi_{B,2}=(i\mapsto q_0)}.
\end{multline*}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We apply the six-round construction of \cref{lem:locc-build}(e). Its input consists of finite
outcome sets $O_1,\dots,O_5$, matrices $M^{(k)}_1(o_1)$, $M^{(k)}_3(o_2,o_3)$, $M^{(k)}_5(o_4,o_5)$
on Alice's index set and $M^{(k)}_2(o_1,o_2)$, $M^{(k)}_4(o_3,o_4)$, $M^{(k)}_6(o_5)$ on Bob's, such
that the first five are complete families in their last argument, for every value of the
earlier outcome, while each $M^{(k)}_6(o_5)$ is a correction chosen by $o_5$ with
$\ct{M^{(k)}_6(o_5)}M^{(k)}_6(o_5)=\Id$ (it is not a complete family indexed by $o_5$); it yields
an LOCC protocol $\Lambda$ with
$\Lambda(X)=\sum_{(o_1,\dots,o_5)}\Ad_{(M^{(k)}_5M^{(k)}_3M^{(k)}_1)\otimes
(M^{(k)}_6M^{(k)}_4M^{(k)}_2)}(X)$, the arguments being those displayed. Take
$O_1=O_2=O_5=(\Zm2)^{\nset k}$, $O_3=\mathcal B_d^{\nset k}$,
$O_4=(\mathcal B_d\times\Zm2)^{\nset k}$, and $M^{(k)}_j$ the tensor power over $i\in\nset k$ of
the rounds $M_j$ of \cref{def:zs-rounds} at the $i$-th coordinates of the arguments, for
instance $M^{(k)}_2(o_1,o)=\piK_iM_2(o_{1,i},o_i)$. By \cref{lem:tensor-powers}(e), (f) and
\cref{lem:zs-rounds-complete}(e) these satisfy the hypotheses. The tensor power is
multiplicative (\cref{lem:tensor-powers}(b)), so
$M^{(k)}_5M^{(k)}_3M^{(k)}_1=K^{(k)}_A(\rho)$ and $M^{(k)}_6M^{(k)}_4M^{(k)}_2=K^{(k)}_B(\rho)$ for
the family $\rho\in\Omega_d^{\nset k}$ with $\rho_i=(o_{1,i},o_{2,i},o_{3,i},o_{4,i},o_{5,i})$. The
map $\rho\mapsto(o_1,\dots,o_5)$ is a bijection $\Omega_d^{\nset k}\to O_1\times\dots\times O_5$;
reindexing the sum along it gives (a).

(b) $\card{\Omega_d}=2\cdot2\cdot d^2\cdot2d^2\cdot2=16d^4$. The sum has $(16d^4)^k$ terms, each
equal to $((4d^2)^{-k})^2=(16d^4)^{-k}$, and $d\ne0$.

(c) $q^{(k)}$ is injective coordinatewise by \cref{lem:zs-rounds-complete}(b).

(d) Since $\card{\mathcal R_d^{\nset k}}=\card{\mathcal R_d}^k$ and $\sqrt{a^k}=(\sqrt a)^k$ for
$a\ge0$, the prefactor is
$\prod_{i\in\nset k}\card{\mathcal R_d}^{-1/2}$. By \cref{def:tensor-power} the product of the two
entries is a product over $i\in\nset k$ of factors
$K_A(\rho_i)_{\xi_A(i),(v(i),q(u_i))}\,K_B(\rho_i)_{\xi_B(i),(w(i),q(u_i))}$, where
$\xi_A(i)=(\xi_{A,1}(i),\xi_{A,2}(i))$ and likewise for $\xi_B$. Each factor depends on one $u_i$,
so the sum over $u$ is the product over $i$ of the sums over $u_i\in\mathcal R_d$, and the
left-hand side is the product over $i$ of the left-hand sides of \cref{prop:zs-one-copy}(c) for
$\rho_i$, $v(i)$, $w(i)$, $\xi_A(i)$ and $\xi_B(i)$. It equals $(4d^2)^{-k}$ times the indicator
that $\xi_A(i)=(\zs_d(v(i),w(i))_1,q_0)$ and $\xi_B(i)=(\zs_d(v(i),w(i))_2,q_0)$ for every $i$,
where $\zs_d(\cdot)_1$, $\zs_d(\cdot)_2$ are the two components. This holds if and only if
$(\xi_{A,1}(i),\xi_{B,1}(i))=\zs_d(v(i),w(i))$ for every $i$, $\xi_{A,2}=(i\mapsto q_0)$ and
$\xi_{B,2}=(i\mapsto q_0)$, and the indicator of the first condition is the entry of $\Pzs dk$
given by \cref{def:zero-swap}.
\end{proof}

\begin{theorem}\label{thm:zs-upper}
Let $d\ge1$ and $k\in\N$. There are $m\in\N$, $c_0,\dots,c_{m-1}\in\R$ and LOCC channels
$\Lambda_0,\dots,\Lambda_{m-1}\in\Op{\TI dk\times\TI dk}$ such that
\[
\Pzs dk\,X\,\ct{\Pzs dk}=\sum_{t\in\nset m}c_t\Lambda_t(X)\quad\text{for every }
X\in\Mat{\TI dk\times\TI dk},\qquad\sum_{t\in\nset m}\abs{c_t}=2(4d)^k-1.
\]
\end{theorem}

\begin{proof}
Apply \cref{thm:resource} with Alice's system $A=\TI dk$ and ancilla $A'=Q_d^{\nset k}$, Bob's
system $B=\TI dk$ and ancilla $B'=Q_d^{\nset k}$, the outcome set $R=\Omega_d^{\nset k}$, the
finite nonempty set $\iota=\mathcal R_d^{\nset k}$, the LOCC protocol $\Lambda$ of
\cref{prop:zs-k-copies}(a) with its Kraus operators $K^{(k)}_A(\rho)\otimes K^{(k)}_B(\rho)$, the
injections $i_A=i_B=q^{(k)}$ (\cref{prop:zs-k-copies}(c)), the labels $o_A=o_B=(i\mapsto q_0)$, the
matrix $U=\Pzs dk$, and the constant coefficients $\lambda_\rho=(4d^2)^{-k}$ in place of the
coefficients $c_\rho$ of \cref{thm:resource}, which satisfy $\sum_\rho\abs{\lambda_\rho}^2=1$ by
\cref{prop:zs-k-copies}(b). The hypothesis of \cref{thm:resource} on the Kraus operators is
\cref{prop:zs-k-copies}(d). The theorem gives LOCC channels $\Lambda_t$ and real $c_t$ with
$\Pzs dkX\ct{\Pzs dk}=\sum_tc_t\Lambda_t(X)$ for every $X$ and $\sum_t\abs{c_t}=2\card\iota-1$, and
$\card\iota=\card{\mathcal R_d}^k=(4d)^k$ by \cref{prop:zs-one-copy}(c).
\end{proof}

\begin{proof}[Proof of \cref{thm:zeroswap}]
Part (a) is \cref{thm:zs-lower}, and part (b) is \cref{thm:zs-upper}. For part (c), by
\cref{thm:zs-lower} every $\LOs$-decomposition of $\Uzs dk$ has weight at least $d^{2k}$, and so
has the infimum of these weights in $\Rext$ (\cref{def:cost}); for $d\ge1$, the decomposition of
\cref{thm:zs-upper} and \cref{lem:decompositions}(a) give $\gam{\LOCC}{\Uzs dk}\le2(4d)^k-1$.
\end{proof}

\section{The controlled phase: protocol and separable bound}\label{sec:cp}

This section and the next concern the controlled phase of \cref{def:controlled-phase}. Here we
prove parts (b) and (c) of \cref{thm:cphase}; part (d) is proved in \cref{sec:cp-local}. The lower
bound of part (c) applies \cref{lem:decompositions}(f) to the sum-linear functional $\wit=8\wph-\wtr$
of \cref{prop:cp-witness-sep}, which takes the value $7$ at $\cUph$ and has absolute value at most
$1$ on $\SEPs$. The upper bound of part (b) comes from the implementation of a controlled unitary
with a maximally entangled resource of Schmidt rank $4$ discussed in \cref{sec:intro}: on each of
its $16$ branches the protocol maps every input basis vector to $\frac14$ times its image under
$\Uph$ (\cref{lem:cp-rounds-complete}), and \cref{thm:resource} turns it into an LOCC decomposition
of weight $2\cdot4-1=7$. The moments of \cref{lem:cp-moments} and the values in
\cref{prop:cp-witness-sep} are used again in \cref{sec:cp-local}.

\begin{definition}\label{def:controlled-phase}
For $w\in\Tgt$ and $j\in\nset4$ let $\zph jw=\iu^{\,n_j}$, where $(n_0,n_1,n_2,n_3)=(0,w(0),w(1),w(2))$.
The matrix $\Uph\in\Mat{\nset4\times\Tgt}$ is the diagonal matrix with the entries
$(\Uph)_{(j,w),(j,w)}=\zph jw$, and $\cUph\in\Op{\nset4\times\Tgt}$ is the map
$\cUph(X)=\Uph X\ct\Uph$. Since every $\zph jw$ has modulus $1$, $\ct\Uph\Uph=\Id$ and
$\Uph\ct\Uph=\Id$.
\end{definition}

Alice's index set $\nset4$ is that of $\C^4$ and Bob's index set $\Tgt$ is that of
$\C^{\Tgt}\cong\C^{64}$, so $\Uph$ acts on eight qubits. To make this precise, let
$\mathbb F_2=\{0,1\}$ with addition modulo $2$, let $S$ be the disjoint union of $\nset2$ and
$\nset3\times\nset2$, and for $j\in\nset4$ let $h_0(j)=\lfloor j/2\rfloor$ and
$h_1(j)=j-2h_0(j)$. The map $\epsilon\colon\nset4\times\Tgt\to\mathbb F_2^S$ with
$\epsilon(j,w)(b)=h_b(j)$ for $b\in\nset2$ and $\epsilon(j,w)(c,b)=h_b(w(c))$ for
$(c,b)\in\nset3\times\nset2$ is a bijection. For $v,z\in\mathbb F_2^S$ let
$X^vZ^z\in\Mat{\mathbb F_2^S}$ have the entries
$(X^vZ^z)_{x,y}=\ind{x=y+v}\,(-1)^{\sum_{q\in S}z(q)y(q)}$. A matrix $M\in\Mat{\mathbb F_2^S}$ is a
Clifford matrix if $\ct MM=\Id$ and for all $v,z\in\mathbb F_2^S$ there are $c\in\C$ and
$v',z'\in\mathbb F_2^S$ with $M\,X^vZ^z\,\ct M=c\,X^{v'}Z^{z'}$.

\begin{proposition}\label{prop:not-clifford}
The matrix $U'\in\Mat{\mathbb F_2^S}$ with $U'_{\epsilon(p),\epsilon(q)}=(\Uph)_{p,q}$ for all
$p,q\in\nset4\times\Tgt$ is not a Clifford matrix.
\end{proposition}

\begin{proof}
Suppose it is, and let $v=\epsilon(1,w_0)$ with $w_0=(0,0,0)$, so that
$\epsilon(1,w)=\epsilon(0,w)+v$ for every $w\in\Tgt$. Take $c,v',z'$ for $v$ and $z=0$. Since $U'$
is diagonal with the entry $\zph jw$ at $\epsilon(j,w)$, the entry of $U'X^vZ^0\ct{U'}$ at
$(\epsilon(1,w),\epsilon(0,w))$ is $\zph1w\cj{\zph0w}=\iu^{\,w(0)}\ne0$. The same entry of
$c\,X^{v'}Z^{z'}$ is therefore nonzero, and it equals $c(-1)^n$ for some $n\in\N$, so
$c^2=\iu^{2w(0)}$. This is $1$ for $w=w_0$ and $-1$ for $w=(1,0,0)$, a contradiction.
\end{proof}

Throughout \cref{sec:cp,sec:cp-local} we identify $\nset4$ with $\Zm4$: an element $j\in\nset4$
is also read as its class in $\Zm4$, and an element $u\in\Zm4$ as $\val u\in\nset4$. In
particular, for $w\in\Tgt$ and $t\in\nset3$ the value $w(t)$ is an element of $\Zm4$, and for
$u\in\Zm4$ we write $\zph uw=\zph{\val u}w$. For $w\in\Tgt$ let $z(w)\in\C^{\nset4}$ be the vector
with entries $z(w)_j=\zph jw$, and for $a=(j,w)\in\nset4\times\Tgt$ write $z_a=\zph jw$. For
$u,v\in\C^{\nset4}$ we write $\ip uv=\sum_{j\in\nset4}\cj{u_j}v_j$ and
$\sqn u=\sum_{j\in\nset4}\abs{u_j}^2$. The set $\nset4\times\Tgt$ has $256$ elements.

\subsection{Characters and moments}\label{sec:cp-sep-chars}

\begin{lemma}\label{lem:cp-moments}
For $j\in\nset4$ and $t\in\nset3$ let $\delta_{j,t}\in\Zm4$ be $1$ if $j=t+1$ and $0$ otherwise.
\begin{enumerate}[label=(\alph*)]
\item For every $c\in\C^{\nset4}$ and every $w\in\Tgt$,
  \[
  \Bigl|\sum_{j\in\nset4}c_j\,\zph jw\Bigr|^2
  =\sum_{j\in\nset4}\sum_{k\in\nset4}c_j\,\cj{c_k}\,\cj{\zph kw}\,\zph jw,
  \qquad
  \sum_{w\in\Tgt}\Bigl|\sum_{j\in\nset4}c_j\,\zph jw\Bigr|^2=64\sum_{j\in\nset4}\abs{c_j}^2.
  \]
\item For all $\kappa,\xi\in\C^{\nset4}$,
  \[
  \sum_{w\in\Tgt}\abs{\ip\kappa{z(w)}}^2\abs{\ip\xi{z(w)}}^2
  =64\Bigl(\sqn\kappa\,\sqn\xi+\abs{\ip\xi\kappa}^2
  -\sum_{j\in\nset4}\abs{\kappa_j}^2\abs{\xi_j}^2\Bigr).
  \]
\item For all $w\in\Tgt$ and $j\in\nset4$,
  $\zph jw=\om4\bigl(\sum_{t\in\nset3}w(t)\delta_{j,t}\bigr)$, $\abs{\zph jw}=1$ and
  $\cj{\zph jw}\,\zph jw=1$.
\item For all $a,b\in\nset4\times\Tgt$, $(\Uph)_{ab}=z_a$ if $a=b$ and $(\Uph)_{ab}=0$ otherwise.
\item For every $n\colon\nset3\to\Zm4$,
  \[
  \sum_{w\in\Tgt}\om4\Bigl(\sum_{t\in\nset3}w(t)\,n(t)\Bigr)
  =\begin{cases}64&\text{if }n(t)=0\text{ for every }t\in\nset3,\\0&\text{otherwise.}\end{cases}
  \]
\item For all $j,k\in\nset4$, $\sum_{w\in\Tgt}\cj{\zph jw}\,\zph kw=64\,\ind{j=k}$.
\item For all $j,k,l,m\in\nset4$,
  \[
  \sum_{w\in\Tgt}\cj{\zph jw}\,\zph kw\,\cj{\zph lw}\,\zph mw
  =64\,\ind{(j=k\text{ and }l=m)\text{ or }(j=m\text{ and }l=k)}.
  \]
\item For every $a\colon\nset4\to\Zm4$ there are $w\in\Tgt$ and $e\in\Zm4$ such that
  $\om4(a(j))=\om4(e)\,\zph jw$ for every $j\in\nset4$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove (c)--(h) first.

(c) Since $\iu=\exp(2\pi\iu/4)$, $\iu^{\val u}=\om4(u)$ for $u\in\Zm4$, so
$\zph jw=\om4(n_j)$ with $n_j$ as in \cref{def:controlled-phase}. Further
$n_j=\sum_tw(t)\delta_{j,t}$: for $j=0$ both sides vanish, and for $j=s+1$ only the term $t=s$
survives. Every value of $\om4$ has modulus $1$, and $\cj zz=\abs z^2$.

(d) This is \cref{def:controlled-phase}.

(e) Since $\om4$ is a homomorphism from the additive group of $\Zm4$, the summand is
$\prod_t\om4(w(t)n(t))$, and the sum over the functions $w\colon\nset3\to\nset4$ of this product is
$\prod_t\sum_{u\in\Zm4}\om4(u\,n(t))=\prod_t4\ind{n(t)=0}$ by \cref{lem:unitary-tables}(a).

(f) By (c) and $\cj{\om4(u)}=\om4(-u)$, $\cj{\zph jw}\,\zph kw=\om4\bigl(\sum_tw(t)(\delta_{k,t}-\delta_{j,t})\bigr)$,
so by (e) the sum is $64$ if the vectors $\delta_j=(\delta_{j,t})_t$ and $\delta_k$ of
$(\Zm4)^{\nset3}$ agree and $0$ otherwise. Since $\delta_0=0$ and $\delta_1,\delta_2,\delta_3$ are
the three unit vectors, $\delta_j=\delta_k$ if and only if $j=k$.

(g) In the same way the summand is $\om4\bigl(\sum_tw(t)\,n(t)\bigr)$ with
$n=\delta_k+\delta_m-\delta_j-\delta_l$, and by (e) the sum is $64$ if $n=0$ and $0$ otherwise.
Read with entries $0$ and $1$ in $\Z$, every coordinate of $\delta_k+\delta_m-\delta_j-\delta_l$
lies in $\{-2,\dots,2\}$, where only $0$ is divisible by $4$; so $n=0$ if and only if
$\delta_k+\delta_m=\delta_j+\delta_l$ in $\Z^{\nset3}$. This holds if and only if the multisets
$\{k,m\}$ and $\{j,l\}$ coincide: the number of zero indices on each side is determined by the
coordinate sum, and the nonzero indices by the unit vectors. Equality of the multisets is the
stated condition.

(h) Put $e=a(0)$ and $w(t)=a(t+1)-a(0)$. By (c), $\om4(e)\,\zph jw=\om4(a(0)+n_j)$ with $n_0=0$ and
$n_{s+1}=a(s+1)-a(0)$, so $a(0)+n_j=a(j)$ for every $j$.

(a) The first identity is $\abs y^2=y\cj y$ for $y=\sum_jc_j\zph jw$, expanded as a double sum.
Summed over $w$, the term $(j,k)$ becomes $64\,c_j\cj{c_k}\ind{k=j}$ by (f), and these add up to
$64\sum_j\abs{c_j}^2$.

(b) By the first identity of (a), with $c=\cj\kappa$ and indices $j,k$, and with $c=\cj\xi$ and
indices $l,m$,
\[
\abs{\ip\kappa{z(w)}}^2\abs{\ip\xi{z(w)}}^2
=\sum_{j,k,l,m\in\nset4}\cj{\kappa_j}\,\kappa_k\,\cj{\xi_l}\,\xi_m\;
\cj{\zph kw}\,\zph jw\,\cj{\zph mw}\,\zph lw .
\]
Summing over $w$, (g) with the indices $(k,j,m,l)$ replaces the product of the four phases by
$64\ind{(k=j\text{ and }m=l)\text{ or }(k=l\text{ and }m=j)}$. This indicator is the sum of the
indicators of the two conditions minus the indicator of their conjunction $j=k=l=m$. The
quadruples with $k=j$ and $m=l$ contribute $\sum_{j,l}\abs{\kappa_j}^2\abs{\xi_l}^2=\sqn\kappa\sqn\xi$,
those with $k=l$ and $m=j$ contribute
$\sum_{j,l}\cj{\kappa_j}\xi_j\,\kappa_l\cj{\xi_l}=\abs{\ip\xi\kappa}^2$, and those with $j=k=l=m$
contribute $\sum_j\abs{\kappa_j}^2\abs{\xi_j}^2$.
\end{proof}

\subsection{The witness}\label{sec:cp-sep-witness}

The witness $\wit$ compares two quantities of a map $\mathcal N$: the normalised trace
$\wtr(\mathcal N)$ of $\mathcal N(\Id)$ and the process fidelity $\wph(\mathcal N)$, which weighs
the entries $\mathcal N(\munit ab)_{ab}$ with the phases of $\Uph$. Both equal $1$ at $\cUph$, so
$\wit=8\wph-\wtr$ takes the value $7$ there. On a map $\Ad_{K\otimes L}$ the normalised trace becomes
the product mass $\ptrace(K,L)$ and the process fidelity becomes $\frac18$ of the overlap $\pov(K,L)$; the bounds
$0\le\pov\le2\ptrace$ then bound $\abs\wit$ on a member of $\SEPs$ by the sum of the product masses
of its Kraus operators, which is $1$.

\begin{proposition}\label{prop:cp-witness-sep}
For $\mathcal N\in\Op{\nset4\times\Tgt}$ put
\[
\wtr(\mathcal N)=\frac1{256}\sum_{a\in\nset4\times\Tgt}\mathcal N(\Id)_{aa},\qquad
\wph(\mathcal N)=\frac1{65536}\sum_{a,b\in\nset4\times\Tgt}\cj{z_a}\,z_b\,
\mathcal N(\munit ab)_{ab},\qquad
\wit(\mathcal N)=8\wph(\mathcal N)-\wtr(\mathcal N),
\]
the normalised trace, the process fidelity and the witness. For $K\in\Mat{\nset4}$,
$L\in\Mat{\Tgt}$ and $j\in\nset4$ put
\[
\dhalf(K)_j=\frac{K_{jj}}2,\qquad
\pcoef(L)_j=\frac1{64}\sum_{w\in\Tgt}\cj{\zph jw}\,L_{ww},\qquad
\nrmA(K)=\frac14\sum_{i,j\in\nset4}\abs{K_{ij}}^2,\qquad
\nrmB(L)=\frac1{64}\sum_{v,w\in\Tgt}\abs{L_{vw}}^2,
\]
and let the overlap and the product mass be
\[
\pov(K,L)=2\,\Bigl|\sum_{j\in\nset4}\dhalf(K)_j\,\pcoef(L)_j\Bigr|^2,\qquad
\ptrace(K,L)=\nrmA(K)\,\nrmB(L).
\]
Let $K\in\Mat{\nset4}$, $L\in\Mat{\Tgt}$ and $M\in\Mat{\nset4\times\Tgt}$.
\begin{enumerate}[label=(\alph*)]
\item The functions $\wtr$, $\wph$ and $\wit$ on $\Op{\nset4\times\Tgt}$ are sum-linear. More
  generally, for every set $\iota$, every set $Q$, every finite subset $s\subseteq Q$, all
  $c_q\in\C$, $Y_q\in\Mat\iota$ and $p_q,p'_q\in\iota$ for $q\in Q$, the function
  $\mathcal N\mapsto\sum_{q\in s}c_q\,\mathcal N(Y_q)_{p_qp'_q}$ on $\Op\iota$ is sum-linear.
\item $\wtr(\Ad_M)=\frac1{256}\sum_{a,b}\abs{M_{ab}}^2$ and
  $\wph(\Ad_M)=\frac1{65536}\bigl|\sum_a\cj{z_a}M_{aa}\bigr|^2$.
\item $\wtr(\cUph)=1$, $\wph(\cUph)=1$ and $\wit(\cUph)=7$.
\item $\sum_{a\in\nset4\times\Tgt}\cj{z_a}\,(K\otimes L)_{aa}=128\sum_j\dhalf(K)_j\pcoef(L)_j$,
  $\wtr(\Ad_{K\otimes L})=\ptrace(K,L)$, $8\wph(\Ad_{K\otimes L})=\pov(K,L)$ and
  $\wit(\Ad_{K\otimes L})=\pov(K,L)-\ptrace(K,L)$.
\item $\abs{\dhalf(K)_j}^2=\abs{K_{jj}}^2/4$ for every $j$, and $\sqn{\dhalf(K)}\le\nrmA(K)$.
  Further $\sum_{w}\abs{L_{ww}}^2\le\sum_{v,w}\abs{L_{vw}}^2$,
  \[
  \sum_{w\in\Tgt}\Bigl|L_{ww}-\sum_{j}\pcoef(L)_j\,\zph jw\Bigr|^2
  =\sum_{w\in\Tgt}\abs{L_{ww}}^2-64\,\sqn{\pcoef(L)},
  \]
  $\sqn{\pcoef(L)}\le\nrmB(L)$, and for every $w\in\Tgt$
  \[
  \Bigl|L_{ww}-\sum_{j}\pcoef(L)_j\,\zph jw\Bigr|^2\le64\bigl(\nrmB(L)-\sqn{\pcoef(L)}\bigr).
  \]
\item $\nrmA(K)\ge0$, $\nrmB(L)\ge0$,
  $0\le\pov(K,L)\le2\,\sqn{\dhalf(K)}\,\sqn{\pcoef(L)}$, $\pov(K,L)\le2\,\ptrace(K,L)$, and
  $\abs{\pov(K,L)-\ptrace(K,L)}\le\ptrace(K,L)$.
\item For all $P\in\Mat{\nset4}$ and $Q\in\Mat{\Tgt}$,
  \[
  \frac1{256}\sum_{a\in\nset4\times\Tgt}\bigl((\ct PP)\otimes(\ct QQ)\bigr)_{aa}=\ptrace(P,Q),
  \]
  and $\abs{\wit(G)}\le1$ for every $G\in\Op{\nset4\times\Tgt}$ in $\SEPs$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Each function $\mathcal N\mapsto c_q\mathcal N(Y_q)_{p_qp'_q}$ is sum-linear by
\cref{lem:decompositions}(e)(i) and (ii), and so is their finite sum by
\cref{lem:decompositions}(e)(ii). The function $\wtr$ is $\frac1{256}$ times such a sum with
$Y_q=\Id$, $\wph$ is $\frac1{65536}$ times such a sum over the pairs $(a,b)$ with
$c_{(a,b)}=\cj{z_a}z_b$ and $Y_{(a,b)}=\munit ab$, and $\wit=8\wph+(-1)\wtr$.

(b) The diagonal entries of $M\Id\ct M=M\ct M$ are $\sum_b\abs{M_{ab}}^2$. For the second identity,
$(M\munit ab\ct M)_{xy}=M_{xa}\cj{M_{yb}}$, so $\Ad_M(\munit ab)_{ab}=M_{aa}\cj{M_{bb}}$ and
$\sum_{a,b}\cj{z_a}z_b\,M_{aa}\cj{M_{bb}}=\bigl|\sum_a\cj{z_a}M_{aa}\bigr|^2$.

(c) Apply (b) to $M=\Uph$. By \cref{lem:cp-moments}(c), (d), row $a$ of $\Uph$ has the single
nonzero entry $z_a$, of modulus $1$, so $\wtr(\cUph)=256/256=1$; and $\cj{z_a}z_a=1$ gives
$\sum_a\cj{z_a}(\Uph)_{aa}=256$ and $\wph(\cUph)=256^2/65536=1$. Hence $\wit(\cUph)=8-1=7$.

(d) For $a=(j,w)$, $(K\otimes L)_{aa}=K_{jj}L_{ww}$, so
$\sum_a\cj{z_a}(K\otimes L)_{aa}=\sum_jK_{jj}\sum_w\cj{\zph jw}L_{ww}=\sum_j2\dhalf(K)_j\cdot64\,\pcoef(L)_j$.
By (b), $\wtr(\Ad_{K\otimes L})=\frac14\sum_{i,j}\abs{K_{ij}}^2\cdot\frac1{64}\sum_{v,w}\abs{L_{vw}}^2=\ptrace(K,L)$
and $8\wph(\Ad_{K\otimes L})=\frac8{65536}\cdot128^2\bigl|\sum_j\dhalf(K)_j\pcoef(L)_j\bigr|^2=\pov(K,L)$.
The last identity is the definition of $\wit$.

(e) The first identity is $\abs{K_{jj}/2}^2=\abs{K_{jj}}^2/4$, and
$\sqn{\dhalf(K)}=\frac14\sum_j\abs{K_{jj}}^2\le\nrmA(K)$ because the diagonal terms are among the
nonnegative terms of $\nrmA(K)$; the inequality $\sum_w\abs{L_{ww}}^2\le\sum_{v,w}\abs{L_{vw}}^2$
holds for the same reason. Write $p=\pcoef(L)$ and $y_w=\sum_jp_j\zph jw$. By the definition of
$p$, $\sum_w\cj{\zph jw}L_{ww}=64p_j$, so $\sum_wy_w\cj{L_{ww}}=\sum_wL_{ww}\cj{y_w}=64\sqn p$, and
by \cref{lem:cp-moments}(f), $\sum_w\abs{y_w}^2=64\sqn p$. Expanding
$\abs{L_{ww}-y_w}^2=\abs{L_{ww}}^2-L_{ww}\cj{y_w}-y_w\cj{L_{ww}}+\abs{y_w}^2$ and summing over $w$
gives the displayed identity. Its left side is nonnegative and
$\sum_w\abs{L_{ww}}^2\le64\,\nrmB(L)$, so $\sqn p\le\nrmB(L)$; and a single term of the left side
is at most the whole sum, which is at most $64\nrmB(L)-64\sqn p$.

(f) $\nrmA(K)$ and $\nrmB(L)$ are sums of squares, and $\pov(K,L)\ge0$ by definition. The
Cauchy--Schwarz inequality gives $\pov(K,L)\le2\sqn{\dhalf(K)}\sqn{\pcoef(L)}$, which is at most
$2\nrmA(K)\nrmB(L)=2\ptrace(K,L)$ by (e), all four factors being nonnegative. Finally
$0\le\pov\le2\ptrace$ gives $-\ptrace\le\pov-\ptrace\le\ptrace$.

(g) The identity: for $a=(j,w)$ the diagonal entry of the Kronecker product is
$(\ct PP)_{jj}(\ct QQ)_{ww}$, and $\sum_j(\ct PP)_{jj}=\sum_{i,j}\abs{P_{ij}}^2$,
$\sum_w(\ct QQ)_{ww}=\sum_{v,w}\abs{Q_{vw}}^2$; so the left side is $\nrmA(P)\nrmB(Q)$.

Now let $r$, $P_{i,l}$, $Q_{i,l}$ and $s_i$ ($i\in\N$, $l\in\nset r$) be as in
\cref{def:sepstar} for $G$, and let $G_i$ be the map
$X\mapsto s_i\sum_{l\in\nset r}\Ad_{P_{i,l}\otimes Q_{i,l}}(X)$. Since $\sum_{i\in\N}G_i(X)=G(X)$
for every $X$, condition (c) of \cref{def:sum-linear} for $\wit$, which is sum-linear by (a), gives
$\sum_{i\in\N}\wit(G_i)=\wit(G)$. By \cref{lem:decompositions}(e)(iii) and part (d),
\[
\wit(G_i)=y_i:=s_i\sum_{l\in\nset r}\bigl(\pov(P_{i,l},Q_{i,l})-\ptrace(P_{i,l},Q_{i,l})\bigr).
\]
Let $g_i=\sum_{l\in\nset r}\ptrace(P_{i,l},Q_{i,l})$, which is nonnegative by (f). By (f) and
$\abs{s_i}\le1$, $\abs{y_i}\le\sum_l\abs{\pov-\ptrace}\le g_i$. The normalisation
$\sum_i\sum_l(\ct P_{i,l}P_{i,l})\otimes(\ct Q_{i,l}Q_{i,l})=\Id$ converges in every entry; summing
its $256$ diagonal entries and multiplying by $\frac1{256}$ gives, by the identity just proved,
$\sum_{i\in\N}g_i=1$, first in $\C$ and hence in $\R$. Since $g_i\ge0$, every finite partial sum of
$g$ is at most $1$, and \cref{lem:instruments}(d) gives $\abs{\wit(G)}\le1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:cphase}(c)]
Apply \cref{lem:decompositions}(f) to the sum-linear functional $\wit$, the set $\SEPs$ of maps in
$\Op{\nset4\times\Tgt}$, on which $\abs\wit\le1$, and the map $\cUph$, with the real value
$\wit(\cUph)=7$ (\cref{prop:cp-witness-sep}(a), (g), (c)).
\end{proof}

\subsection{The protocol}\label{sec:cp-sep-protocol}

The protocol is written with column-monomial matrices (\cref{def:column-monomial}) and the Fourier
table $\famp(s,t)=\frac12\om4(-st)$, $s,t\in\Zm4$, of \cref{def:tables}. Alice's local index set is
$\nset4\times\Zm4$ and Bob's is $\Tgt\times\Zm4$; the second coordinate is the ancilla, which holds
Alice's and Bob's halves of the resource $\frac12\sum_{u\in\Zm4}e_u\otimes e_u$. In the first round
Alice measures $u-j$; in the second Bob, given the outcome $r$, applies the phase $\zph{u-r}w$,
which equals $\zph jw$ on the branch $u=r+j$, and measures his ancilla in the Fourier basis; in the
third Alice corrects the phase of the outcome $s$. The Kraus operators of round $i$ are written
$M_i(\cdot)$, as in \cref{lem:locc-build}(d).

\begin{definition}\label{def:cp-rounds}
For $r,s\in\Zm4$ let $M_1(r)$, $M_2(r,s)$ and $M_3(s)$ be the column-monomial matrices from the
index set to itself with the following targets and amplitudes:
\begin{center}
\begin{tabular}{llll}
\hline
matrix & index set & target & amplitude\\
\hline
$M_1(r)$ & $\nset4\times\Zm4$ & $(j,u)\mapsto(j,0)$ & $(j,u)\mapsto\ind{u-j=r}$\\
$M_2(r,s)$ & $\Tgt\times\Zm4$ & $(w,u)\mapsto(w,0)$ & $(w,u)\mapsto\zph{u-r}w\,\famp(s,u-r)$\\
$M_3(s)$ & $\nset4\times\Zm4$ & $(j,u)\mapsto(j,u)$ & $(j,u)\mapsto\om4(sj)$\\
\hline
\end{tabular}
\end{center}
\end{definition}

\begin{lemma}\label{lem:cp-rounds-complete}
\begin{enumerate}[label=(\alph*)]
\item $\sum_{r\in\Zm4}\ct{M_1(r)}M_1(r)=\Id$.
\item For every $r\in\Zm4$, $\sum_{s\in\Zm4}\ct{M_2(r,s)}M_2(r,s)=\Id$.
\item For every $s\in\Zm4$, $\ct{M_3(s)}M_3(s)=\Id$.
\item For all $\rho=(r,s)\in\Zm4\times\Zm4$, $j\in\nset4$, $w\in\Tgt$,
  $\xi_A=(\xi_{A,1},\xi_{A,2})\in\nset4\times\Zm4$ and
  $\xi_B=(\xi_{B,1},\xi_{B,2})\in\Tgt\times\Zm4$,
  \[
  \card{\Zm4}^{-1/2}\sum_{u\in\Zm4}\bigl(M_3(s)\circ M_1(r)\bigr)_{\xi_A,(j,u)}\,M_2(r,s)_{\xi_B,(w,u)}
  =\frac14\,(\Uph)_{(\xi_{A,1},\xi_{B,1}),(j,w)}\,\ind{\xi_{A,2}=0\text{ and }\xi_{B,2}=0}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) By \cref{lem:column-monomial}(c): the targets do not depend on the outcome, and for
$(j,u)$, $(j,u')$ with the same target $\sum_r\ind{u-j=r}\ind{u'-j=r}=\ind{u=u'}$, while for
$(w,u)$, $(w,u')$ the orthonormality of the columns of $\famp$ (\cref{lem:unitary-tables}(d)) and
$\abs{\zph{u-r}w}=1$ (\cref{lem:cp-moments}(c)) give $\ind{u=u'}$. (c) By
\cref{lem:column-monomial}(d), since $\abs{\om4(sj)}=1$.

(d) By \cref{def:column-monomial}, $M_3(s)\circ M_1(r)$ has the target
$(j,u)\mapsto(j,0)$ and amplitude $(j,u)\mapsto\om4(sj)\ind{u-j=r}$. Hence the summand for $u$ is
\[
\ind{\xi_A=(j,0)}\,\om4(sj)\,\ind{u=r+j}\cdot\ind{\xi_B=(w,0)}\,\zph{u-r}w\,\famp(s,u-r),
\]
and only $u=r+j$, where $u-r=j$, contributes. With $\card{\Zm4}^{-1/2}=\frac12$ and
$\om4(sj)\famp(s,j)=\frac12$, the left side is $\frac14\zph jw\,\ind{\xi_A=(j,0)\text{ and }\xi_B=(w,0)}$,
which is the right side by \cref{lem:cp-moments}(d).
\end{proof}

\begin{proof}[Proof of \cref{thm:cphase}(b)]
By \cref{lem:cp-rounds-complete}(a)--(c), \cref{lem:locc-build}(d) applies to Alice's index set
$\nset4\times\Zm4$, Bob's index set $\Tgt\times\Zm4$, the outcome sets $O_1=O_2=\Zm4$ and the
matrices $M_1(r)$, $M_2(r,s)$, $M_3(s)$. It gives an LOCC protocol $\Lambda$ on
$(\nset4\times\Zm4)\times(\Tgt\times\Zm4)$ with
$\Lambda(X)=\sum_{(r,s)\in\Zm4\times\Zm4}\Ad_{(M_3(s)M_1(r))\otimes M_2(r,s)}(X)$ for every $X$.
Now apply \cref{thm:resource} with $A=\nset4$, $A'=\Zm4$, $B=\Tgt$, $B'=\Zm4$,
$R=\Zm4\times\Zm4$, $\iota=\Zm4$, this protocol with the Kraus operators $M_3(s)M_1(r)$, which
is the matrix of $M_3(s)\circ M_1(r)$ by \cref{lem:column-monomial}(a), and $M_2(r,s)$ at
$\rho=(r,s)$, $i_A=i_B$ the identity of $\Zm4$, $o_A=o_B=0$, $U=\Uph$ and
$c_\rho=\frac14$, so that $\sum_\rho\abs{c_\rho}^2=16\cdot\frac1{16}=1$. Its hypothesis on the Kraus
operators is \cref{lem:cp-rounds-complete}(d), and it gives the decomposition of part (b) with
$\sum_t\abs{c_t}=2\card{\Zm4}-1=7$.
\end{proof}

\section{The controlled phase: the bound for local operations}\label{sec:cp-local}

This section proves part (d) of \cref{thm:cphase} and completes the proof of the theorem. We keep
the notation of \cref{sec:cp}: $\pov(K,L)$ is the overlap, $\ptrace(K,L)$ the product mass and
$\wtr$ the normalised trace of \cref{prop:cp-witness-sep}. The witness $\wit$ of \cref{sec:cp} has
the value $\pov(K,L)-\ptrace(K,L)$ at a product term $\Ad_{K\otimes L}$, and
$\abs{\pov(K,L)-\ptrace(K,L)}\le\ptrace(K,L)$; the bound it gives is its value $7$ at $\cUph$. We add a small
multiple of the normalised trace, $\wrob=\wit+2^{-16}\,\wtr$, whose value at $\Ad_{K\otimes L}$ is
$\pov(K,L)-(1-2^{-16})\ptrace(K,L)$ and whose value at $\cUph$ is $7+2^{-16}$. The modulus of this
value exceeds $(1-2^{-16})\ptrace(K,L)$ only if Bob's operator $L$ is nearly diagonal, with its
diagonal nearly in the span of the four vectors $(\zph jw)_{w\in\Tgt}$, $j\in\nset4$
(\cref{prop:robust}(b)). In a family without communication every Kraus operator of Alice is paired
with every Kraus operator of Bob, and the Gram bound (\cref{prop:gram-bound}) shows that the total
overlap of the pairs with such an operator of Bob is less than $1$. This pays for the loss
$2^{-16}$ on all pairs (\cref{prop:robust}(d)), so $\abs{\wrob}\le1$ on $\LOs$, and weak duality
gives part (d). The Gram bound rests on the moments of \cref{lem:cp-moments}, an alignment lemma
for the vectors $z(w)$ (\cref{lem:alignment}) and an elementary inequality between real numbers
(\cref{lem:four-bounds}).

\subsection{Two auxiliary lemmas}\label{sec:cp-local-aux}

\begin{lemma}\label{lem:alignment}
\begin{enumerate}[label=(\alph*)]
\item For every $b\in\C$ there is $a\in\Zm4$ with
  $\frac7{10}\abs b\le\operatorname{Re}\bigl(b\,\om4(a)\bigr)$.
\item For every $v\in\C^{\nset4}$ there is $w\in\Tgt$ with
  $\frac{31}{40}\sum_{j\in\nset4}\abs{v_j}\le\bigl|\sum_{j\in\nset4}\cj{v_j}\,\zph jw\bigr|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $\om4(0)=1$, $\om4(1)=\iu$, $\om4(2)=\iu^2=-1$ and $\om4(3)=-\iu$, and
$\abs b^2=(\operatorname{Re}b)^2+(\operatorname{Im}b)^2$. Suppose first
$(\operatorname{Im}b)^2\le(\operatorname{Re}b)^2$. Then
$(\operatorname{Re}b)^2\ge\frac12\abs b^2\ge\bigl(\frac7{10}\abs b\bigr)^2$, so
$\abs{\operatorname{Re}b}\ge\frac7{10}\abs b$; take $a=0$ if $\operatorname{Re}b\ge0$ and $a=2$,
for which $\operatorname{Re}(b\om4(a))=-\operatorname{Re}b$, otherwise. If
$(\operatorname{Re}b)^2<(\operatorname{Im}b)^2$, then in the same way
$\abs{\operatorname{Im}b}\ge\frac7{10}\abs b$; take $a=3$, for which
$\operatorname{Re}(b\om4(a))=\operatorname{Re}(-\iu b)=\operatorname{Im}b$, if
$\operatorname{Im}b\ge0$, and $a=1$, for which $\operatorname{Re}(\iu b)=-\operatorname{Im}b$,
otherwise.

(b) Choose $j_0\in\nset4$ with $\abs{v_{j_0}}\ge\abs{v_j}$ for every $j$. If $v_{j_0}=0$, then
$v=0$ and any $w$ will do. Otherwise let $\mu=v_{j_0}/\abs{v_{j_0}}$, so that $\abs\mu=1$ and
$\mu\cj{v_{j_0}}=\abs{v_{j_0}}$. For $j\ne j_0$ choose by (a) an $a(j)\in\Zm4$ with
$\operatorname{Re}\bigl(\mu\cj{v_j}\om4(a(j))\bigr)\ge\frac7{10}\abs{\mu\cj{v_j}}=\frac7{10}\abs{v_j}$,
and put $a(j_0)=0$, for which $\operatorname{Re}(\mu\cj{v_{j_0}}\om4(0))=\abs{v_{j_0}}
=\frac7{10}\abs{v_{j_0}}+\frac3{10}\abs{v_{j_0}}$. Summing over $j$,
\[
\operatorname{Re}\Bigl(\mu\sum_j\cj{v_j}\,\om4(a(j))\Bigr)
\ge\frac7{10}\sum_j\abs{v_j}+\frac3{10}\abs{v_{j_0}}
\ge\frac7{10}\sum_j\abs{v_j}+\frac3{40}\sum_j\abs{v_j}=\frac{31}{40}\sum_j\abs{v_j},
\]
where $\sum_j\abs{v_j}\le4\abs{v_{j_0}}$ was used. The left side is at most
$\abs{\mu}\,\bigl|\sum_j\cj{v_j}\om4(a(j))\bigr|=\bigl|\sum_j\cj{v_j}\om4(a(j))\bigr|$. By
\cref{lem:cp-moments}(h) there are $w\in\Tgt$ and $e\in\Zm4$ with $\om4(a(j))=\om4(e)\zph jw$ for
every $j$, so $\sum_j\cj{v_j}\om4(a(j))=\om4(e)\sum_j\cj{v_j}\zph jw$, and both sums have the same
modulus because $\abs{\om4(e)}=1$.
\end{proof}

\begin{lemma}\label{lem:four-bounds}
Let $P,B,x,\beta,c_T\in\R$ with $c_T>0$, $B\ge0$, $\beta\ge0$, $x\le1$, and
\[
P\le c_T-\tfrac34B,\qquad P\le xB,\qquad P\le(2x-1)\beta+(1-x)B,\qquad
3844\,x\beta^2\le1600\,\beta c_T.
\]
Then $P\le\frac{23}{50}c_T$.
\end{lemma}

\begin{proof}
If $x<\frac12$, the second and the first bound give $P\le xB\le\frac12B\le\frac23(c_T-P)$, so
$P\le\frac25c_T\le\frac{23}{50}c_T$. Let $\frac12\le x\le1$. The fourth bound gives
$12x\beta\le\frac{12\cdot1600}{3844}c_T\le5c_T$ (divide by $\beta$ if $\beta>0$; for $\beta=0$
there is nothing to prove). Multiply the third bound by $12x\ge0$ and insert $12x\beta\le5c_T$
(with the factor $2x-1\ge0$) and $B\le\frac43(c_T-P)$ from the first bound (with the factor
$12x(1-x)\ge0$):
\[
12xP\le5(2x-1)c_T+16x(1-x)(c_T-P),\qquad\text{that is}\qquad
(28x-16x^2)P\le(26x-5-16x^2)c_T ,
\]
where $28x-16x^2=4x(7-4x)>0$. If $P>\frac{23}{50}c_T$, this gives
$\frac{23}{50}(28x-16x^2)c_T<(26x-5-16x^2)c_T$, and since
$50(26x-5-16x^2)-23(28x-16x^2)=-2\,(216x^2-328x+125)$, it says
$(216x^2-328x+125)c_T<0$. This is impossible, as
$216x^2-328x+125=216\bigl(x-\frac{41}{54}\bigr)^2+\frac{13}{27}>0$ and $c_T>0$.
\end{proof}

\subsection{The Gram bound}\label{sec:cp-local-gram}

In the application (Step 2 of the proof of \cref{prop:robust}(d)) the vector $\kappa_l$ is the
halved diagonal of Alice's $l$-th Kraus operator, $\xi_m$ is the conjugate of the phase coefficient
vector of Bob's $m$-th Kraus operator, and the sum that the proposition bounds is half the total
overlap of the pairs $(l,m)$ with $m$ in the set $\mathcal G$ of Step 2, Bob's nearly diagonal operators. The first hypothesis says that Alice's diagonal mass is at most $\frac14$ in every
coordinate; the second, that the squared overlaps of Bob's vectors with each single phase vector
$z(w)$ add up to at most $c_T$. The Cauchy--Schwarz inequality and the second moment
(\cref{lem:cp-moments}(a)) bound the sum by $c_T$. The proof diagonalises Alice's Gram matrix $R=\sum_l\kappa_l\ct{\kappa_l}$, with eigenvalues
$\alpha_\rho$ and unit eigenvectors $c_\rho$, and lets $x$ be the largest eigenvalue. If $x$ is
small, the sum is at most $xB$, where $B$ is the total mass of Bob's vectors. If $x$ is large, the
first hypothesis forces the entries of the eigenvector $c_\sigma$ of $x$ to be small, so Bob's mass
$\beta_\sigma$ along $c_\sigma$ is controlled by the $\ell^1$ norm of a vector $v$ in the span of
Bob's vectors; \cref{lem:alignment}(b) turns this $\ell^1$ norm into the overlap of $v$ with one
phase vector, which the second hypothesis bounds. Comparing $x$ with the other eigenvalues bounds
the sum by $(2x-1)\beta_\sigma+(1-x)B$, and the fourth moment (\cref{lem:cp-moments}(b)) bounds it
by $c_T-\frac34B$, both for every $x$; \cref{lem:four-bounds} combines the four inequalities to the
constant $\frac{23}{50}$.

\begin{proposition}\label{prop:gram-bound}
Let $\iota_R$ and $\iota_T$ be sets, $s_R\subseteq\iota_R$ and $s_T\subseteq\iota_T$ finite
subsets, $\kappa_l\in\C^{\nset4}$ for $l\in\iota_R$, $\xi_m\in\C^{\nset4}$ for $m\in\iota_T$, and
$c_T\in\R$ with $c_T>0$, such that
\[
\sum_{l\in s_R}\abs{\kappa_{l,j}}^2\le\frac14\quad\text{for every }j\in\nset4,\qquad
\sum_{m\in s_T}\abs{\ip{\xi_m}{z(w)}}^2\le c_T\quad\text{for every }w\in\Tgt.
\]
Then
\[
\sum_{l\in s_R}\sum_{m\in s_T}\abs{\ip{\xi_m}{\kappa_l}}^2\le\frac{23}{50}\,c_T.
\]
Moreover, for every finite subset $s_R\subseteq\iota_R$, all $\kappa_l\in\C^{\nset4}$ and every
$v\in\C^{\nset4}$,
$\operatorname{Re}\sum_{i,k\in\nset4}\cj{v_i}\bigl(\sum_{l\in s_R}\kappa_{l,i}\cj{\kappa_{l,k}}\bigr)v_k
=\sum_{l\in s_R}\abs{\ip v{\kappa_l}}^2$.
\end{proposition}

\begin{proof}
The last identity: the double sum equals
$\sum_{l\in s_R}\bigl(\sum_i\cj{v_i}\kappa_{l,i}\bigr)\cj{\bigl(\sum_k\cj{v_k}\kappa_{l,k}\bigr)}
=\sum_l\abs{\ip v{\kappa_l}}^2$, which is real.

For the bound, let $R\in\Mat{\nset4}$ have the entries $R_{ik}=\sum_{l\in s_R}\kappa_{l,i}\cj{\kappa_{l,k}}$.
It is positive semidefinite, since $R=\ct XX$ for the matrix $X$ with rows indexed by $s_R$ and
entries $X_{l,i}=\cj{\kappa_{l,i}}$. By the spectral theorem for Hermitian matrices (proved in
Mathlib) there are an orthonormal basis $(c_\rho)_{\rho\in\nset4}$ of $\C^{\nset4}$ and real
numbers $\alpha_\rho\ge0$ with $R_{ik}=\sum_\rho\alpha_\rho c_{\rho,i}\cj{c_{\rho,k}}$; the
eigenvalues are nonnegative because $R$ is positive semidefinite. For every $v\in\C^{\nset4}$ this
gives the spectral identity and Parseval's identity
\[
\sum_{i,k}\cj{v_i}R_{ik}v_k=\sum_\rho\alpha_\rho\abs{\ip{c_\rho}v}^2,\qquad
\sum_\rho\abs{\ip{c_\rho}v}^2=\sqn v,
\]
and $\sqn{c_\rho}=1$ for every $\rho$. Put
\[
P=\sum_{l\in s_R}\sum_{m\in s_T}\abs{\ip{\xi_m}{\kappa_l}}^2,\quad
B=\sum_{m\in s_T}\sqn{\xi_m},\quad
A=\sum_{l\in s_R}\sqn{\kappa_l},
\]
\[
\beta_\rho=\sum_{m\in s_T}\abs{\ip{c_\rho}{\xi_m}}^2,\quad
D=\sum_{j}\Bigl(\sum_{l\in s_R}\abs{\kappa_{l,j}}^2\Bigr)\Bigl(\sum_{m\in s_T}\abs{\xi_{m,j}}^2\Bigr).
\]
We collect the following facts.
\begin{enumerate}[label=(\arabic*)]
\item $P=\sum_\rho\alpha_\rho\beta_\rho$: for each $m$, the identity proved first and the spectral
  identity, both with $v=\xi_m$, give
  $\sum_l\abs{\ip{\xi_m}{\kappa_l}}^2=\sum_\rho\alpha_\rho\abs{\ip{c_\rho}{\xi_m}}^2$; sum over $m$.
\item $B=\sum_\rho\beta_\rho$, by Parseval's identity with $v=\xi_m$.
\item $\sum_\rho\alpha_\rho\abs{c_{\rho,j}}^2=\sum_l\abs{\kappa_{l,j}}^2$ for every $j$: both sides
  are the diagonal entry $R_{jj}$.
\item $A\le1$, by summing the first hypothesis over the four values of $j$; and
  $A=\sum_\rho\alpha_\rho$, by (3) and $\sum_j\abs{c_{\rho,j}}^2=1$.
\item $\beta_\rho\ge0$ for every $\rho$, and $B\ge0$.
\item $B\le c_T$: summing the second hypothesis over the $64$ elements $w\in\Tgt$ and using
  \cref{lem:cp-moments}(a) with $c=\cj{\xi_m}$, which gives
  $\sum_w\abs{\ip{\xi_m}{z(w)}}^2=64\sqn{\xi_m}$, we get $64B\le64c_T$.
\item $AB+P-D\le c_TA$: by the second hypothesis and \cref{lem:cp-moments}(a),
  \[
  \sum_{l\in s_R}\sum_{m\in s_T}\sum_{w}\abs{\ip{\kappa_l}{z(w)}}^2\abs{\ip{\xi_m}{z(w)}}^2
  \le\sum_{l\in s_R}\sum_w\abs{\ip{\kappa_l}{z(w)}}^2\,c_T=64\,c_TA,
  \]
  and by \cref{lem:cp-moments}(b) the left side is
  $64\sum_l\sum_m\bigl(\sqn{\kappa_l}\sqn{\xi_m}+\abs{\ip{\xi_m}{\kappa_l}}^2
  -\sum_j\abs{\kappa_{l,j}}^2\abs{\xi_{m,j}}^2\bigr)=64(AB+P-D)$.
\item $D\le B/4$, by the first hypothesis.
\item $P\le c_T-\frac34B$: by (7) and (8), $P\le c_TA-AB+\frac14B$, and
  $c_T-\frac34B-\bigl(c_TA-AB+\frac14B\bigr)=(1-A)(c_T-B)\ge0$ by (4) and (6).
\end{enumerate}
Choose $\sigma\in\nset4$ with $\alpha_\sigma\ge\alpha_\rho$ for every $\rho$, and put
$x=\alpha_\sigma$.
\begin{enumerate}[label=(\arabic*),resume]
\item $P\le xB$, by (1), (2) and $\beta_\rho\ge0$.
\item $x\le1$: $\alpha_\sigma\le\sum_\rho\alpha_\rho=A\le1$ by (4), since all $\alpha_\rho\ge0$.
\item $P\le(2x-1)\beta_\sigma+(1-x)B$: for $\rho\ne\sigma$,
  $\alpha_\rho\le\sum_{\rho'\ne\sigma}\alpha_{\rho'}=A-\alpha_\sigma\le1-x$, so by (1) and (2)
  \[
  P=x\beta_\sigma+\sum_{\rho\ne\sigma}\alpha_\rho\beta_\rho
  \le x\beta_\sigma+(1-x)\sum_{\rho\ne\sigma}\beta_\rho=x\beta_\sigma+(1-x)(B-\beta_\sigma).
  \]
\item $3844\,x\beta_\sigma^2\le1600\,\beta_\sigma c_T$. Put $y_m=\ip{\xi_m}{c_\sigma}$ for
  $m\in s_T$ and $v=\sum_{m\in s_T}y_m\xi_m\in\C^{\nset4}$. Then
  $\beta_\sigma=\sum_m\abs{y_m}^2$, and for every $u\in\C^{\nset4}$,
  $\ip vu=\sum_m\cj{y_m}\ip{\xi_m}u$. With $u=c_\sigma$ this gives $\ip v{c_\sigma}=\beta_\sigma$.
  With $u=z(w)$ the Cauchy--Schwarz inequality and the second hypothesis give
  $\abs{\ip v{z(w)}}^2\le\sum_m\abs{y_m}^2\sum_m\abs{\ip{\xi_m}{z(w)}}^2\le\beta_\sigma c_T$ for
  every $w$. By (3) and the first hypothesis,
  $\alpha_\sigma\abs{c_{\sigma,i}}^2\le\sum_\rho\alpha_\rho\abs{c_{\rho,i}}^2\le\frac14$, so
  $4x\abs{c_{\sigma,i}}^2\le1$ for every $i$. Choose $i_0$ with
  $\abs{c_{\sigma,i_0}}\ge\abs{c_{\sigma,i}}$ for every $i$ and put $S=\sum_i\abs{v_i}$. Then
  $\beta_\sigma=\abs{\ip v{c_\sigma}}\le\sum_i\abs{v_i}\abs{c_{\sigma,i}}\le\abs{c_{\sigma,i_0}}S$.
  By \cref{lem:alignment}(b) there is $w$ with $\frac{31}{40}S\le\abs{\ip v{z(w)}}$. Hence
  \[
  4x\beta_\sigma^2\le4x\abs{c_{\sigma,i_0}}^2S^2\le S^2\le\Bigl(\frac{40}{31}\Bigr)^2
  \abs{\ip v{z(w)}}^2\le\frac{1600}{961}\,\beta_\sigma c_T,
  \]
  using $x\ge0$; multiplying by $961$ gives the claim.
\end{enumerate}
By (5), (6), (9) to (13) the numbers $P$, $B$, $x$, $\beta_\sigma$ and $c_T$ satisfy the
hypotheses of \cref{lem:four-bounds}, which gives $P\le\frac{23}{50}c_T$.
\end{proof}

\subsection{The robust estimate}\label{sec:cp-local-robust}

Part (b) below is the pointwise mechanism. Since $0\le\pov(K,L)\le2\ptrace(K,L)$, the number
$\pov(K,L)-(1-\theta)\ptrace(K,L)$ has modulus at most $(1-\theta)\ptrace(K,L)$ unless
$\pov(K,L)>2(1-\theta)\ptrace(K,L)$; as $\pov(K,L)\le2\nrmA(K)\sqn{\pcoef(L)}$, this can happen only
if $\sqn{\pcoef(L)}>(1-\theta)\nrmB(L)$, that is if all but a fraction $\theta$ of the mass of $L$
lies on its diagonal and, there, in the span of the four vectors $(\zph jw)_{w\in\Tgt}$ of
$\C^{\Tgt}$, $j\in\nset4$. For such an $L$ the diagonal entry $L_{ww}$ is close to
$\sum_j\pcoef(L)_j\zph jw$, so the completeness of Bob's family gives the second hypothesis of
\cref{prop:gram-bound} with $c_T$ slightly above $1$. Part (d) collects the losses: at most
$(1-\theta)$ times the total product mass, which is at most $1$, plus $\theta$ times the total
overlap of the exceptional pairs, which the Gram bound makes less than $1$.

\begin{proposition}\label{prop:robust}
\begin{enumerate}[label=(\alph*)]
\item For $K\in\Mat{\nset4}$, $L\in\Mat{\Tgt}$, $j\in\nset4$ and $w\in\Tgt$:
  $\nrmA(K)=\frac14\sum_{i}\operatorname{Re}(\ct KK)_{ii}$,
  $\nrmB(L)=\frac1{64}\sum_{v}\operatorname{Re}(\ct LL)_{vv}$,
  $\abs{L_{ww}}^2\le\operatorname{Re}(\ct LL)_{ww}$ and
  $\abs{\dhalf(K)_j}^2\le\frac14\operatorname{Re}(\ct KK)_{jj}$.
\item Let $\theta\in\R$ with $0\le\theta\le1$, $K\in\Mat{\nset4}$ and $L\in\Mat{\Tgt}$. Then
  \[
  \bigl|\pov(K,L)-(1-\theta)\ptrace(K,L)\bigr|\le(1-\theta)\ptrace(K,L)+\theta\,\pov(K,L)\,
  \ind{\nrmB(L)-\sqn{\pcoef(L)}\le\theta\,\nrmB(L)}.
  \]
\item Let $\iota_K$ and $\iota_L$ be sets, $s_K\subseteq\iota_K$ and $s_L\subseteq\iota_L$
  finite subsets, and $K_l\in\Mat{\nset4}$ for $l\in\iota_K$ and $L_m\in\Mat{\Tgt}$ for
  $m\in\iota_L$. If $\sum_{l\in s_K}\operatorname{Re}(\ct K_lK_l)_{jj}\le1$ for every
  $j\in\nset4$, then $\sum_{l\in s_K}\nrmA(K_l)\le1$; if
  $\sum_{m\in s_L}\operatorname{Re}(\ct L_mL_m)_{ww}\le1$ for every $w\in\Tgt$, then
  $\sum_{m\in s_L}\nrmB(L_m)\le1$.
\item In the situation of (c), if both hypotheses of (c) hold, then
  \[
  \sum_{l\in s_K}\sum_{m\in s_L}\bigl|\pov(K_l,L_m)-(1-2^{-16})\,\ptrace(K_l,L_m)\bigr|\le1.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) All four follow from $\operatorname{Re}(\ct CC)_{xx}=\sum_z\abs{C_{zx}}^2$ for every matrix
$C$ and column index $x$: summed over $x$ it gives the first two, and $\abs{C_{xx}}^2$ is one of
its nonnegative terms, which gives the third and, with
$\abs{\dhalf(K)_j}^2=\abs{K_{jj}}^2/4$ (\cref{prop:cp-witness-sep}(e)), the fourth.

(b) Write $\pov=\pov(K,L)$ and $\ptrace=\ptrace(K,L)$; by \cref{prop:cp-witness-sep}(f),
$0\le\pov\le2\ptrace$ and $\ptrace\ge0$. The lower bound
$\pov-(1-\theta)\ptrace\ge-(1-\theta)\ptrace$ holds because $\pov\ge0$, and the last term on the
right is nonnegative. For the upper bound, if
$\nrmB(L)-\sqn{\pcoef(L)}\le\theta\nrmB(L)$ we need
$\pov-(1-\theta)\ptrace\le(1-\theta)\ptrace+\theta\pov$, that is
$(1-\theta)\pov\le2(1-\theta)\ptrace$, which holds. Otherwise
$\sqn{\pcoef(L)}<(1-\theta)\nrmB(L)$, and by \cref{prop:cp-witness-sep}(e), (f)
\[
\pov\le2\sqn{\dhalf(K)}\sqn{\pcoef(L)}\le2\nrmA(K)\sqn{\pcoef(L)}
\le2(1-\theta)\nrmA(K)\nrmB(L)=2(1-\theta)\ptrace,
\]
so $\pov-(1-\theta)\ptrace\le(1-\theta)\ptrace$.

(c) Sum the hypotheses over the $4$ values of $j$, respectively the $64$ values of $w$, and use
the first two formulas of (a).

(d) Put $\theta=2^{-16}$ and let $\mathcal G=\{m\in s_L:\nrmB(L_m)-\sqn{\pcoef(L_m)}\le\theta\,\nrmB(L_m)\}$.

Step 1. $\sum_{l\in s_K}\sum_{m\in s_L}\ptrace(K_l,L_m)
=\bigl(\sum_l\nrmA(K_l)\bigr)\bigl(\sum_m\nrmB(L_m)\bigr)\le1$, by (c) and the nonnegativity of
$\nrmA$ and $\nrmB$.

Step 2. We apply \cref{prop:gram-bound} with $s_R=s_K$, $s_T=\mathcal G$,
$\kappa_l=\dhalf(K_l)$, $\xi_m=\cj{\pcoef(L_m)}$ (the entrywise conjugate) and
$c_T=\frac{1089}{1024}$. The first hypothesis holds by (a):
$\sum_l\abs{\dhalf(K_l)_j}^2\le\frac14\sum_l\operatorname{Re}(\ct K_lK_l)_{jj}\le\frac14$. For the
second, fix $w$ and write $y_m=\ip{\xi_m}{z(w)}=\sum_j\pcoef(L_m)_j\zph jw$. For every $m$,
$\abs{y_m}\le\abs{L_{m,ww}}+\abs{y_m-L_{m,ww}}$, where $L_{m,ww}$ is the diagonal entry of $L_m$
at $w$, and $2ab\le\frac{a^2}{32}+32b^2$ for real $a,b$ (equivalently
$32(\frac a{32}-b)^2\ge0$); hence
\[
\abs{y_m}^2\le\tfrac{33}{32}\abs{L_{m,ww}}^2+33\,\abs{y_m-L_{m,ww}}^2 .
\]
For $m\in\mathcal G$, \cref{prop:cp-witness-sep}(e) gives
$\abs{y_m-L_{m,ww}}^2\le64(\nrmB(L_m)-\sqn{\pcoef(L_m)})\le64\,\theta\,\nrmB(L_m)$. With (a),
\[
\sum_{m\in\mathcal G}\abs{y_m}^2
\le\sum_{m\in\mathcal G}\Bigl(\tfrac{33}{32}\operatorname{Re}(\ct L_mL_m)_{ww}
+33\cdot64\,\theta\,\nrmB(L_m)\Bigr)
\le\sum_{m\in s_L}\Bigl(\tfrac{33}{32}\operatorname{Re}(\ct L_mL_m)_{ww}
+33\cdot64\,\theta\,\nrmB(L_m)\Bigr),
\]
since the terms are nonnegative, and by the hypothesis on $(L_m)$ and (c) this is at most
$\frac{33}{32}+\frac{33\cdot64}{65536}=\frac{33}{32}+\frac{33}{1024}=\frac{1089}{1024}$. Since
$\ip{\xi_m}{\kappa_l}=\sum_j\pcoef(L_m)_j\dhalf(K_l)_j$, we have
$\pov(K_l,L_m)=2\abs{\ip{\xi_m}{\kappa_l}}^2$, and \cref{prop:gram-bound} gives
\[
\sum_{l\in s_K}\sum_{m\in\mathcal G}\pov(K_l,L_m)\le2\cdot\frac{23}{50}\cdot\frac{1089}{1024}.
\]

Step 3. By (b) for each pair $(l,m)$, and since the indicator in (b) is that of
$m\in\mathcal G$,
\[
\sum_{l\in s_K}\sum_{m\in s_L}\bigl|\pov(K_l,L_m)-(1-\theta)\ptrace(K_l,L_m)\bigr|
\le(1-\theta)\sum_{l,m}\ptrace(K_l,L_m)+\theta\sum_{l\in s_K}\sum_{m\in\mathcal G}\pov(K_l,L_m)
\le(1-\theta)+\theta\cdot\frac{50094}{51200},
\]
by Steps 1 and 2 and $1-\theta\ge0$, $\theta\ge0$; here $2\cdot23\cdot1089=50094$ and
$50\cdot1024=51200$. The right side is at most $1$.
\end{proof}

\subsection{The bound for local operations}\label{sec:cp-local-witness}

\begin{proof}[Proof of \cref{thm:cphase}(d)]
For $\mathcal N\in\Op{\nset4\times\Tgt}$ put
$\wrob(\mathcal N)=\wit(\mathcal N)+2^{-16}\,\wtr(\mathcal N)$, with $\wit$ and $\wtr$ as in
\cref{prop:cp-witness-sep}. We show that $\wrob$ is sum-linear, that $\wrob(\cUph)=7+2^{-16}$ and
that $\abs{\wrob(G)}\le1$ for every $G\in\LOs$. Then weak duality (\cref{lem:decompositions}(f)),
applied to $\wrob$, the set $\LOs$ of maps in $\Op{\nset4\times\Tgt}$ and the map $\cUph$, shows
that every $\LOs$-decomposition of $\cUph$ has weight at least $7+2^{-16}$, which is part (d).

The functions $\wit$ and $\wtr$ are sum-linear (\cref{prop:cp-witness-sep}(a)), and so are constant
multiples and sums of sum-linear functions (\cref{lem:decompositions}(e)(ii)); hence $\wrob$ is
sum-linear. By \cref{prop:cp-witness-sep}(c), $\wrob(\cUph)=7+2^{-16}\cdot1$, and by
\cref{prop:cp-witness-sep}(d), for all $K\in\Mat{\nset4}$ and $L\in\Mat{\Tgt}$,
\[
\wrob(\Ad_{K\otimes L})=\pov(K,L)-\ptrace(K,L)+2^{-16}\ptrace(K,L)
=\pov(K,L)-(1-2^{-16})\,\ptrace(K,L).
\]

Let $G\in\LOs$, and let $r,s$, $K_{i,l}$, $L_{j,m}$ and $a_{ij}$ be as in \cref{def:lostar} for
$G$. For $(i,j)\in\N\times\N$ let $G_{ij}$ be the map
$X\mapsto a_{ij}\sum_{l\in\nset r}\sum_{m\in\nset s}\Ad_{K_{i,l}\otimes L_{j,m}}(X)$. Then
$\sum_{(i,j)}G_{ij}(X)=G(X)$ for every $X$, so property (c) of \cref{def:sum-linear} gives
$\sum_{(i,j)\in\N\times\N}\wrob(G_{ij})=\wrob(G)$, and by \cref{lem:decompositions}(e)(iii) and
the value just computed,
\[
\wrob(G_{ij})=y_{ij}:=a_{ij}\sum_{l\in\nset r}\sum_{m\in\nset s}
\bigl(\pov(K_{i,l},L_{j,m})-(1-2^{-16})\,\ptrace(K_{i,l},L_{j,m})\bigr).
\]
Put $g_{ij}=\sum_l\sum_m\bigl|\pov(K_{i,l},L_{j,m})-(1-2^{-16})\ptrace(K_{i,l},L_{j,m})\bigr|\ge0$;
since $\abs{a_{ij}}\le1$, the triangle inequality gives $\abs{y_{ij}}\le g_{ij}$. Every finite
partial sum of $g$ is at most $1$. Indeed, let $F\subseteq\N\times\N$ be finite and let $F_1$ and
$F_2$ be its images under the two projections. Since $F\subseteq F_1\times F_2$ and all terms are
nonnegative,
\[
\sum_{(i,j)\in F}g_{ij}\le\sum_{(i,l)\in F_1\times\nset r}\;\sum_{(j,m)\in F_2\times\nset s}
\bigl|\pov(K_{i,l},L_{j,m})-(1-2^{-16})\,\ptrace(K_{i,l},L_{j,m})\bigr|,
\]
and the right side is at most $1$ by \cref{prop:robust}(d), applied to the finite sets
$s_K=F_1\times\nset r$ and $s_L=F_2\times\nset s$ and the families $(i,l)\mapsto K_{i,l}$ and
$(j,m)\mapsto L_{j,m}$. Its two hypotheses hold by \cref{lem:instruments}(c), applied to the finite
sets $F_1$ and $F_2$ and to Alice's family $(K_{i,l})$ and Bob's family $(L_{j,m})$, both of which
satisfy the normalisation of \cref{def:lostar}. Now \cref{lem:instruments}(d) gives
$\abs{\wrob(G)}\le1$.

In the Lean development $\wrob$ is \texttt{robustWitness}, the steps above are
\texttt{robustWitness\_isSumLinear}, \texttt{robustWitness\_controlledPhase},
\texttt{robustWitness\_ad}, \texttt{sum\_abs\_robustWitness\_ad\_le\_finset} and
\texttt{witness\_loStar}, and part (d) is \texttt{phase\_lower\_loStar}
(\texttt{B0059/ControlledPhase/Local.lean}).
\end{proof}

\begin{proof}[Proof of \cref{thm:cphase}]
Part (a) is \cref{prop:locc-sep}(b) for $A=\nset4$ and $B=\Tgt$. Parts (b) and (c) are proved in
\cref{sec:cp}, and part (d) above. For part (e), part (b) and \cref{lem:decompositions}(a) give
$\gam{\LOCC}{\cUph}\le7$, and part (a) and \cref{lem:decompositions}(c) give
$\gam{\SEPs}{\cUph}\le\gam{\LOCC}{\cUph}$. By part (c) every $\SEPs$-decomposition of $\cUph$ has
weight at least $7$, so the infimum of \cref{def:cost} satisfies $7\le\gam{\SEPs}{\cUph}$. Hence
$7\le\gam{\SEPs}{\cUph}\le\gam{\LOCC}{\cUph}\le7$. In the same way part (d) gives
$7+2^{-16}\le\gam{\LOs}{\cUph}$, so $\gam{\LOCC}{\cUph}=7<\gam{\LOs}{\cUph}$.
\end{proof}

\section{Signed local operations and the elementary bound}\label{sec:elementary}

This section proves the bound $ab$ of \cref{thm:product}. \Cref{prop:filler} realises signed sums
of product Kraus terms by maps in $\LOpm$ and decomposes a single such term; it is used
again in \cref{sec:product}. A map in $\SEPs$ is then split into a finite head, which is decomposed
term by term, and a tail, which is additive, homogeneous and Hermiticity preserving and has small
matrix entries; the tail is decomposed by a bound valid for every such map
(\cref{prop:linear-maps}).

Throughout this section $A$, $B$, $A'$ and $B'$ are finite sets, $a=\card A$ and $b=\card B$. For
finite sets $V$ and $W$ and for $x\in W$ and $y\in V$ we write $\munit xy\in\Matr WV$ for the matrix
whose entry at $(x,y)$ is $1$ and whose other entries are $0$; for $W=V$ this is the matrix unit of
\cref{sec:defs}. For $x\in\R$ we put $x^+=\max(x,0)$ and $x^-=\max(-x,0)$, so that $x^+-x^-=x$ and
$x^++x^-=\abs x$. A map $\mathcal N\in\Map\iota\kappa$ is \emph{additive} if
$\mathcal N(X+Y)=\mathcal N(X)+\mathcal N(Y)$ for all $X,Y\in\Mat\iota$, \emph{homogeneous} if
$\mathcal N(zX)=z\mathcal N(X)$ for all $z\in\C$ and $X\in\Mat\iota$, and \emph{Hermiticity
preserving} if $\mathcal N(\ct X)=\ct{\mathcal N(X)}$ for all $X\in\Mat\iota$. We use the standard
identities $\Ad_{zM}(X)=\abs z^2\Ad_M(X)$ and $\ct{(zM)}(zM)=\abs z^2\ct MM$ for $z\in\C$,
$\ct{(C\otimes D)}(C\otimes D)=\ct CC\otimes\ct DD$, and $\tr(\ct MM)=\fro M^2$, which vanishes
only for $M=0$; each $\Ad_M$ is additive, homogeneous and Hermiticity preserving.

\subsection{Signed sums of product Kraus terms}\label{sec:elementary-filler}

The following construction is the source of every $\LOpm$-decomposition in this paper. Positive and
negative parts of the weights are completed by the same filler Kraus operators, which cancel in the
difference of the two completely positive parts while making their sum trace preserving.

\begin{proposition}\label{prop:filler}
Let $A'$ and $B'$ be nonempty.
\begin{enumerate}[label=(\alph*)]
\item Let $\Gamma$ and $\Delta$ be finite sets, and let $C_\pi\in\Matr{A'}A$ and $w_\pi\in\R$ for
$\pi\in\Gamma$ and $D_\rho\in\Matr{B'}B$ and $v_\rho\in\R$ for $\rho\in\Delta$ be such that
\[
\Id-\sum_{\pi\in\Gamma}\abs{w_\pi}\,\ct C_\pi C_\pi\succeq0\qquad\text{and}\qquad
\Id-\sum_{\rho\in\Delta}\abs{v_\rho}\,\ct D_\rho D_\rho\succeq0.
\]
Then the map
$X\mapsto\sum_{\pi\in\Gamma}\sum_{\rho\in\Delta}w_\pi v_\rho\Ad_{C_\pi\otimes D_\rho}(X)$ in
$\Map{A\times B}{A'\times B'}$ is in $\LOpm$.
\item Let $w\in\R$ with $\abs w\le1$, $C\in\Matr{A'}A$ and $D\in\Matr{B'}B$. Then the map
$X\mapsto w\Ad_{C\otimes D}(X)$ in $\Map{A\times B}{A'\times B'}$ has an $\LOpm$-decomposition of
weight at most $\fro C^2\fro D^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) A bijection onto $\nset{r_1}$, $\nset{r_2}$, $\nset{s_1}$, $\nset{s_2}$ reindexes the sums of
\cref{def:signed-lo}, so it suffices to give families $(P_l)$, $(Q_l)$ in $\Matr{A'}A$ and $(R_k)$,
$(S_k)$ in $\Matr{B'}B$, indexed by arbitrary finite sets, with the two normalisations and the
expression for the map of \cref{def:signed-lo}. The positive semidefinite matrix
$\Id-\sum_\pi\abs{w_\pi}\ct C_\pi C_\pi$ is of the form $\ct HH$ with $H\in\Mat A$; for a fixed
$a_0\in A'$ let $E_x\in\Matr{A'}A$, $x\in A$, be the matrix whose row $a_0$ is the row $x$ of $H$
and whose other rows vanish, so that $\sum_x\ct E_xE_x=\ct HH$. In the same way there are
$F_y\in\Matr{B'}B$, $y\in B$, with $\sum_y\ct F_yF_y=\Id-\sum_\rho\abs{v_\rho}\ct D_\rho D_\rho$.
Index $P$ and $Q$ by $\Gamma\sqcup A$ and $R$ and $S$ by $\Delta\sqcup B$, and put
\begin{align*}
P_\pi&=\sqrt{w_\pi^+}\,C_\pi,& Q_\pi&=\sqrt{w_\pi^-}\,C_\pi,& P_x&=Q_x=2^{-1/2}E_x,\\
R_\rho&=\sqrt{v_\rho^+}\,D_\rho,& S_\rho&=\sqrt{v_\rho^-}\,D_\rho,& R_y&=S_y=2^{-1/2}F_y.
\end{align*}
Since $w_\pi^++w_\pi^-=\abs{w_\pi}$, the first normalisation reads
$\sum_\pi\abs{w_\pi}\ct C_\pi C_\pi+\sum_x\ct E_xE_x=\Id$, and the second follows in the same way.
In the expression of \cref{def:signed-lo}, every term containing $P_x$ cancels against the term
containing $Q_x=P_x$ with the same second factor, and every term containing $R_y$ against the term
containing $S_y=R_y$. Since $\Ad_{(\sqrt cM)\otimes(\sqrt{c'}N)}(X)=cc'\Ad_{M\otimes N}(X)$ for real
$c,c'\ge0$, the remaining terms sum to
$\sum_{\pi,\rho}(w_\pi^+-w_\pi^-)(v_\rho^+-v_\rho^-)\Ad_{C_\pi\otimes D_\rho}(X)
=\sum_{\pi,\rho}w_\pi v_\rho\Ad_{C_\pi\otimes D_\rho}(X)$.

(b) If $C=0$ or $D=0$, the map is the zero map, and the empty family is an $\LOpm$-decomposition of
weight $0$. Otherwise apply (a) to the single matrices $\fro C^{-1}C$ and $\fro D^{-1}D$ with the
weights $w$ and $1$. Its hypotheses hold because $\Id-t\ct MM=(1-t\fro M^2)\Id+t(\fro M^2\Id-\ct
MM)\succeq0$ for every matrix $M$ and real $t\ge0$ with $t\fro M^2\le1$, where $\fro M^2\Id-\ct MM\succeq0$
since $\sqn{Mv}\le\fro M^2\sqn v$ by the Cauchy--Schwarz inequality. By the identity for
$\Ad_{zM}$, the resulting map in $\LOpm$, with the coefficient $\fro C^2\fro D^2$, is a
decomposition of $X\mapsto w\Ad_{C\otimes D}(X)$ of weight $\fro C^2\fro D^2$.
\end{proof}

\subsection{Linear maps}\label{sec:elementary-linear}

\begin{proposition}\label{prop:linear-maps}
Let $A'$ and $B'$ be nonempty, and let $\mathcal N\in\Map{A\times B}{A'\times B'}$ be additive,
homogeneous and Hermiticity preserving. Then $\mathcal N$ has an $\LOpm$-decomposition of weight at
most
\[
16\sum_{p',q'\in A\times B}\ \sum_{p,q\in A'\times B'}\abs{\mathcal N(\munit{p'}{q'})_{pq}}.
\]
\end{proposition}

\begin{proof}
Since $\mathcal N$ is additive and homogeneous, it commutes with finite sums, and expanding $X$ and
$\mathcal N(\munit{p'}{q'})$ in matrix units gives
$\mathcal N(X)=\sum_{p',q'\in A\times B}\sum_{p,q\in A'\times B'}\mathcal N(\munit{p'}{q'})_{pq}\,
X_{p'q'}\munit pq$. For $p=(p_1,p_2)$ and $q=(q_1,q_2)$ in $A'\times B'$ and $p'=(p'_1,p'_2)$ and
$q'=(q'_1,q'_2)$ in $A\times B$ we have $X_{p'q'}\munit pq
=(\munit{p_1}{p'_1}\otimes\munit{p_2}{p'_2})\,X\,\ct{(\munit{q_1}{q'_1}\otimes\munit{q_2}{q'_2})}$.
A form $\Phi$ that is additive in both arguments, linear in the first and conjugate linear in the
second satisfies the polarisation identity
$\Phi(x,y)=\sum_{k=0}^{3}\frac{\iu^k}{4}\Phi(x+\iu^ky,x+\iu^ky)$. Applied in the first and then in
the second tensor factor, it gives
\[
X_{p'q'}\munit pq=\sum_{k=0}^3\sum_{k'=0}^3\frac{\iu^{k+k'}}{16}\,
\Ad_{(\munit{p_1}{p'_1}+\iu^k\munit{q_1}{q'_1})\otimes(\munit{p_2}{p'_2}+\iu^{k'}\munit{q_2}{q'_2})}(X).
\]
Hence $\mathcal N(X)=\sum_uz_u\Ad_{C_u\otimes D_u}(X)$ for every $X$, where $u=(p',q',p,q,k,k')$
runs over a finite set, $\abs{z_u}=\abs{\mathcal N(\munit{p'}{q'})_{pq}}/16$, and
$\fro{C_u}^2\le4$ and $\fro{D_u}^2\le4$, since every entry satisfies
$\abs{s+\iu^kt}^2\le2\abs s^2+2\abs t^2$. As $\mathcal N$ and every $\Ad_{C_u\otimes D_u}$ are
Hermiticity preserving, $\mathcal N(X)=\ct{\mathcal N(\ct X)}$ gives the same expansion with
$\cj{z_u}$ in place of $z_u$, and the average of the two expansions has the coefficients
$\operatorname{Re}z_u$. By \cref{prop:filler}(b) with $w=1$ and \cref{lem:decompositions}(b),
$\mathcal N$ has an $\LOpm$-decomposition of weight at most
$\sum_u\abs{z_u}\fro{C_u}^2\fro{D_u}^2\le\sum_u\abs{\mathcal N(\munit{p'}{q'})_{pq}}$, and every
quadruple $(p',q',p,q)$ occurs in $16$ tuples $u$.
\end{proof}

\subsection{Maps in \texorpdfstring{$\SEPs$}{SEP-star}}\label{sec:elementary-sep}

The next proposition makes the head and tail argument precise. Part (c) is used again in
\cref{sec:product}.

\begin{proposition}\label{prop:sep-elementary}
In (a) to (c), let $r\in\N$ and let $P_{i,l}\in\Matr{A'}A$ and $Q_{i,l}\in\Matr{B'}B$ for $i\in\N$ and
$l\in\nset r$.
\begin{enumerate}[label=(\alph*)]
\item If $\sum_{i\in\N}\sum_{l\in\nset r}(\ct P_{i,l}P_{i,l})\otimes(\ct Q_{i,l}Q_{i,l})=\Id$, then
$\sum_{i\in\N}\sum_{l\in\nset r}\fro{P_{i,l}}^2\fro{Q_{i,l}}^2=ab$.
\item Let $A'$ and $B'$ be nonempty and let $s_i\in\R$ with $\abs{s_i}\le1$ for $i\in\N$. For every
$N_0\in\N$ the map $X\mapsto\sum_{i<N_0}s_i\sum_{l\in\nset r}\Ad_{P_{i,l}\otimes Q_{i,l}}(X)$ has an
$\LOpm$-decomposition of weight at most
$\sum_{i<N_0}\sum_{l\in\nset r}\fro{P_{i,l}}^2\fro{Q_{i,l}}^2$.
\item Let $A'$ and $B'$ be nonempty, let $s_i\in\R$ with $\abs{s_i}\le1$ for $i\in\N$, assume
$\sum_{i\in\N}\sum_{l\in\nset r}(\ct P_{i,l}P_{i,l})\otimes(\ct Q_{i,l}Q_{i,l})=\Id$, and let
$G\in\Map{A\times B}{A'\times B'}$ satisfy
$G(X)=\sum_{i\in\N}s_i\sum_{l\in\nset r}\Ad_{P_{i,l}\otimes Q_{i,l}}(X)$ for every
$X\in\Mat{A\times B}$. Then for every real $\eta>0$ there is $N_0\in\N$ such that
$\sum_{i<N_0}\sum_{l\in\nset r}\fro{P_{i,l}}^2\fro{Q_{i,l}}^2\le ab$ and the map
\[
X\mapsto G(X)-\sum_{i<N_0}s_i\sum_{l\in\nset r}\Ad_{P_{i,l}\otimes Q_{i,l}}(X)
\]
has an $\LOpm$-decomposition of weight at most $\eta$.
\item Let $A'$ and $B'$ be nonempty. Every $G\in\SEPs$ in $\Map{A\times B}{A'\times B'}$ has, for
every real $\eta>0$, an $\LOpm$-decomposition of weight at most $ab+\eta$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The trace is continuous and linear, and
$\tr\bigl((\ct PP)\otimes(\ct QQ)\bigr)=\tr(\ct PP)\tr(\ct QQ)=\fro P^2\fro Q^2$, so the series of
the claim, whose terms are real, sums to $\tr\Id=\card{A\times B}=ab$.

(b) Apply \cref{prop:filler}(b) with $w=s_i$ to every pair $(i,l)$ with $i<N_0$ and sum
(\cref{lem:decompositions}(b)).

(c) Put $\omega_i=\sum_l\fro{P_{i,l}}^2\fro{Q_{i,l}}^2\ge0$ and
$D=\card{A\times B}^2\card{A'\times B'}^2$. By (a) there is $N_0$ with
$\tau=\sum_{i\ge N_0}\omega_i<\eta/(16D+1)$; as the $\omega_i$ are nonnegative,
$\sum_{i<N_0}\omega_i\le ab$. The map $T$ of the claim satisfies
$T(X)=\sum_{i\ge N_0}s_i\sum_l\Ad_{P_{i,l}\otimes Q_{i,l}}(X)$. Every term of this series is
additive, homogeneous and, as $s_i$ is real, Hermiticity preserving, and these properties pass to
$T$, because the sum of a convergent series is unique and addition, multiplication by $z\in\C$ and
conjugate transposition are continuous. For a matrix $M$ we have
$\abs{\Ad_M(\munit{p'}{q'})_{pq}}=\abs{M_{pp'}}\abs{M_{qq'}}\le\fro M^2$, and
$\fro{P\otimes Q}^2=\fro P^2\fro Q^2$; so the entry at $(p,q)$ of the term $i$ evaluated at
$\munit{p'}{q'}$ has modulus at most $\omega_i$, and $\abs{T(\munit{p'}{q'})_{pq}}\le\tau$. There
are $D$ quadruples $(p',q',p,q)$, so \cref{prop:linear-maps} gives an $\LOpm$-decomposition of $T$
of weight at most $16D\tau\le\eta$.

(d) Write $G$ as in \cref{def:sepstar}. With $N_0$ from (c), $G$ is the sum of the head map of (b),
which has an $\LOpm$-decomposition of weight at most $ab$, and the map of (c), which has one of
weight at most $\eta$; \cref{lem:decompositions}(b) gives the claim.
\end{proof}

\begin{proof}[Proof of the bound $ab$ in \cref{thm:product}]
Let $A$ and $B$ be nonempty. If $A'$ or $B'$ is empty, every map in $\Map{A\times B}{A'\times B'}$
is the zero map, which has the empty $\LOpm$-decomposition. Together with
\cref{prop:sep-elementary}(d), every $G\in\SEPs$ has, for every real $\eta>0$, an
$\LOpm$-decomposition of weight at most $ab+\eta$. Since $ab>0$, \cref{lem:decompositions}(d) gives
$\gam{\LOpm}{\mathcal N}\le ab\,\gam{\SEPs}{\mathcal N}$ for every
$\mathcal N\in\Map{A\times B}{A'\times B'}$.
\end{proof}

\section{A selection theorem for random positive semidefinite matrices}\label{sec:mixed}\label{sec:stable}

This section states the selection theorem for sums of independent random positive semidefinite
matrices and the weighted partition derived from it, which \cref{sec:product} uses. Throughout,
$n$ is a finite set, and we put $\sqrt x=0$ for $x<0$.

\begin{theorem}\label{thm:selection}
Let $m\in\N$, let $\Omega_i$ be a finite set for every $i<m$, $p_i\colon\Omega_i\to\R$ and
$X_i\colon\Omega_i\to\Mat n$ for $i<m$, and $\varepsilon\in\R$, such that $p_i(\omega)\ge0$,
$\sum_{\omega\in\Omega_i}p_i(\omega)=1$ and $X_i(\omega)\succeq0$ for all $i$ and $\omega$,
\[
\Id-\sum_{i<m}\sum_{\omega\in\Omega_i}p_i(\omega)X_i(\omega)\succeq0,\qquad
\sum_{\omega\in\Omega_i}p_i(\omega)\operatorname{Re}\tr X_i(\omega)\le\varepsilon\quad\text{for every }i<m.
\]
Then there is $\omega\in\prod_{i<m}\Omega_i$ with $p_i(\omega_i)>0$ for every $i<m$ and
\[
(1+\sqrt\varepsilon)^2\cdot\Id-\sum_{i<m}X_i(\omega_i)\succeq0 .
\]
\end{theorem}

Let $\omega_i$ be independent random variables with laws $p_i$, and set $Y_i=X_i(\omega_i)$. The
hypotheses of \cref{thm:selection} say that the $Y_i$ are positive semidefinite,
$\sum_i\mathbb E\,Y_i\preceq\Id$ and
$\mathbb E\operatorname{Re}\tr Y_i\le\varepsilon$ for every $i$, and its conclusion gives an outcome
of positive probability at which $\sum_iY_i\preceq(1+\sqrt\varepsilon)^2\Id$.

Marcus, Spielman and Srivastava proved the selection theorem for rank one
\cite[Theorem~1.4, p.~3]{MarcusSpielmanSrivastava2015}, together with the case of \cref{cor:partition}
with matrices of rank one, $\sum_iA_i=\Id$ and $t_k=1/r$ \cite[Corollary~1.5,
p.~3]{MarcusSpielmanSrivastava2015}, and the bound on
the roots of the mixed characteristic polynomial \cite[Theorem~5.1,
p.~11]{MarcusSpielmanSrivastava2015}. Cohen announced the extension to higher rank \cite{Cohen2016}.
Brändén proved a theorem for hyperbolic polynomials with bounds depending on the rank
\cite[Theorem~6.1, p.~14]{Branden2018}. In the matrix formulation of \cref{thm:selection}, and for
$\varepsilon>0$, the theorem is due to Bownik, who gave a direct proof for matrices of higher rank
\cite[Theorem~2.1, pp.~4--5]{Bownik2026}, restated as Theorem~1.1 of \cite[p.~2]{Bownik2024}; his
proof includes the comparison of the operator norm with the largest root \cite[equation~(2.31),
p.~15]{Bownik2026}, and he derives the weighted partition \cite[Corollary~4.3, equation~(4.6),
p.~25]{Bownik2026}, which is the case $\varepsilon>0$ of \cref{cor:partition}.

The proof follows Marcus, Spielman and Srivastava and Bownik. If $\varepsilon\le0$ and $m\ge1$, the
hypotheses force $\varepsilon=0$ and give, for every $i$, a value of positive probability at which
$Y_i=0$. For $\varepsilon>0$, splitting the residual
$\Id-\sum_i\mathbb E\,Y_i$ into sufficiently many equal summands, each of trace at most
$\varepsilon$, reduces the theorem to the case $\sum_i\mathbb E\,Y_i=\Id$. For positive semidefinite $A_1,\dots,A_m$ the polynomial
$\det(x\Id+\sum_iz_iA_i)$ is real stable, and the mixed characteristic polynomial is
\[
\mu[A_1,\dots,A_m](x)=\prod_{i}(1-\partial_{z_i})\det\Bigl(x\Id+\sum_iz_iA_i\Bigr)\Big|_{z=0}.
\]
When $\sum_iA_i=\Id$ and $\operatorname{Re}\tr A_i\le\varepsilon$ for every $i$, the roots of
$\mu[A_1,\dots,A_m]$ are real, since the operators $1-\partial_{z_i}$ preserve real stability, and a
barrier argument, which applies these operators one at a time and controls the logarithmic
derivatives of the polynomial in each variable at points above its roots, shows that they are at
most $(1+\sqrt\varepsilon)^2$; this is applied to
$A_i=\mathbb E\,Y_i$. The mixed characteristic polynomial is affine in each $A_i$, so the
expectation of one $Y_i$ can be replaced by one of its values of positive probability without
creating a real root above this bound. After $m$ replacements one obtains the outcome $\omega$, and
an induction on the number of matrices shows that positive semidefinite matrices whose mixed
characteristic polynomial has no real root above $\rho$ have sum at most $\rho\Id$.

\begin{corollary}\label{cor:partition}
Let $m,r\in\N$, $A\colon\nset m\to\Mat n$ with $A_i\succeq0$ for every $i$, $t\colon\nset r\to\R$
and $\varepsilon\in\R$, such that $\Id-\sum_{i<m}A_i\succeq0$, $\operatorname{Re}\tr A_i\le\varepsilon$
for every $i$, $t_k>0$ for every $k$ and $\sum_{k<r}t_k=1$. Then there is $g\colon\nset m\to\nset r$
with
\[
t_k\bigl(1+\sqrt{r\varepsilon}\bigr)^2\cdot\Id-\sum_{i<m,\ g(i)=k}A_i\succeq0\qquad\text{for every }k<r.
\]
\end{corollary}

\begin{proof}
On the index set $n\times\nset r$ put $X_i(k)=t_k^{-1}(A_i\otimes\munit kk)$, a positive
semidefinite matrix, and apply \cref{thm:selection} with $\Omega_i=\nset r$, $p_i=t$ and
$r\varepsilon$ in place of $\varepsilon$. Its hypotheses hold: $\sum_kt_kX_i(k)=A_i\otimes\Id$, so
the first is $(\Id-\sum_iA_i)\otimes\Id\succeq0$, and
$\sum_kt_k\operatorname{Re}\tr X_i(k)=r\operatorname{Re}\tr A_i\le r\varepsilon$. The theorem gives
$g\colon\nset m\to\nset r$ with $(1+\sqrt{r\varepsilon})^2\Id-\sum_iX_i(g(i))\succeq0$. For each
$k$ the principal submatrix of this matrix on the indices $(a,k)$, $a\in n$, is
$(1+\sqrt{r\varepsilon})^2\Id-t_k^{-1}\sum_{g(i)=k}A_i$; it is positive semidefinite, and
multiplying by $t_k>0$ gives the claim.
\end{proof}

\section{The bound linear in the local dimensions}\label{sec:product}

This section proves the bound $16(a+b)$ of \cref{thm:product}; the bound $ab$ is proved in
\cref{sec:elementary}, where every Kraus term of a map in $\SEPs$ is decomposed on its own at the
cost $\fro P^2\fro Q^2$. The idea is to normalise the two local effects $\ct PP$ and $\ct QQ$ of each
term by their opposite Frobenius masses $\fro Q^2$ and $\fro P^2$, to partition their block-diagonal
sum by the weighted partition of \cref{cor:partition}, and to remove the unwanted cross terms in
each class by shared signs. The normalised effects satisfy two operator inequalities, obtained from
partial traces of the normalisation (\cref{lem:partial-trace}). On each of the $q$ classes of the
partition the sums of the rescaled effects are at most $4(a+b)\Id$, and averaging over shared
signs (\cref{prop:sign-average}) then costs $16(a+b)^2$ per class, independently of the number of
terms. The tail of a countable family is treated as in \cref{prop:sep-elementary}(c).

Throughout this section $A$, $B$, $A'$ and $B'$ are finite sets, $a=\card A$ and $b=\card B$.

\subsection{Sign averaging}\label{sec:product-signs}

In the notation of the following proposition, for one sign vector $\sigma\in\{1,-1\}^\Gamma$ the
map
$X\mapsto\sum_{\pi,\rho}\sigma_\pi w_\pi\sigma_\rho\Ad_{C_\pi\otimes D_\rho}(X)$ is the tensor
product of two signed local maps, and after normalisation it is in $\LOpm$ by \cref{prop:filler}(a).
Averaging over all $\sigma$ removes the cross terms $\pi\ne\rho$, because distinct coordinates of a
uniformly random sign vector are uncorrelated, and leaves the diagonal terms $\pi=\rho$.

\begin{proposition}\label{prop:sign-average}
Let $A'$ and $B'$ be nonempty, let $\Gamma$ be a finite set, and let $C_\pi\in\Matr{A'}A$,
$D_\pi\in\Matr{B'}B$ and $w_\pi\in\R$ with $\abs{w_\pi}\le1$ for $\pi\in\Gamma$. Let $l,u>0$ be real
numbers with
\[
l\Id-\sum_{\pi\in\Gamma}\ct C_\pi C_\pi\succeq0\qquad\text{and}\qquad
u\Id-\sum_{\pi\in\Gamma}\ct D_\pi D_\pi\succeq0.
\]
Then the map $X\mapsto\sum_{\pi\in\Gamma}w_\pi\Ad_{C_\pi\otimes D_\pi}(X)$ in
$\Map{A\times B}{A'\times B'}$ has an $\LOpm$-decomposition of weight at most $lu$.
\end{proposition}

\begin{proof}
Let $\Sigma=\{1,-1\}^\Gamma$. For $\pi,\rho\in\Gamma$ we have
$\sum_{\sigma\in\Sigma}\sigma_\pi\sigma_\rho=2^{\card\Gamma}\ind{\pi=\rho}$: for $\pi=\rho$ every term
is $1$, and for $\pi\ne\rho$ changing the sign of the coordinate $\pi$ is an involution of $\Sigma$
that changes the sign of every term. For $\sigma\in\Sigma$ let
\[
G_\sigma(X)=\sum_{\pi,\rho\in\Gamma}(\sigma_\pi w_\pi)\,\sigma_\rho\,
\Ad_{(\sqrt{l^{-1}}C_\pi)\otimes(\sqrt{u^{-1}}D_\rho)}(X).
\]
By \cref{prop:filler}(a), with the matrices $\sqrt{l^{-1}}C_\pi$ and weights $\sigma_\pi w_\pi$ for
Alice and the matrices $\sqrt{u^{-1}}D_\rho$ and weights $\sigma_\rho$ for Bob, $G_\sigma$ is in
$\LOpm$. Its hypotheses hold because $\ct{(\sqrt cM)}(\sqrt cM)=c\ct MM$ for $c\ge0$ and
$\abs{\sigma_\pi}=1$: the matrix $\Id-\sum_\pi\abs{w_\pi}l^{-1}\ct C_\pi C_\pi$ equals
$l^{-1}(l\Id-\sum_\pi\ct C_\pi C_\pi)+\sum_\pi(1-\abs{w_\pi})l^{-1}\ct C_\pi C_\pi\succeq0$, and
$\Id-\sum_\rho u^{-1}\ct D_\rho D_\rho=u^{-1}(u\Id-\sum_\rho\ct D_\rho D_\rho)\succeq0$.
The family $(lu/2^{\card\Gamma},G_\sigma)_{\sigma\in\Sigma}$ has weight $lu$, and since
$\Ad_{(\sqrt cC)\otimes(\sqrt dD)}=cd\Ad_{C\otimes D}$ for $c,d\ge0$, the identity above gives
\[
\frac{lu}{2^{\card\Gamma}}\sum_{\sigma\in\Sigma}G_\sigma(X)
=\sum_{\pi,\rho\in\Gamma}\frac{w_\pi}{2^{\card\Gamma}}
\Bigl(\sum_{\sigma\in\Sigma}\sigma_\pi\sigma_\rho\Bigr)\Ad_{C_\pi\otimes D_\rho}(X)
=\sum_{\pi\in\Gamma}w_\pi\Ad_{C_\pi\otimes D_\pi}(X)
\]
for every $X$. After relabelling its index set as $\nset{2^{\card\Gamma}}$, this family is the
required $\LOpm$-decomposition.
\end{proof}

\subsection{Partial traces}\label{sec:product-ptrace}

\begin{lemma}\label{lem:partial-trace}
Let $r\in\N$ and let $P_{i,l}\in\Matr{A'}A$ and $Q_{i,l}\in\Matr{B'}B$ for $i\in\N$ and
$l\in\nset r$ satisfy
$\sum_{i\in\N}\sum_{l\in\nset r}(\ct P_{i,l}P_{i,l})\otimes(\ct Q_{i,l}Q_{i,l})=\Id$. Then for every
$N_0\in\N$
\[
b\Id-\sum_{i<N_0}\sum_{l\in\nset r}\fro{Q_{i,l}}^2\,\ct P_{i,l}P_{i,l}\succeq0
\qquad\text{and}\qquad
a\Id-\sum_{i<N_0}\sum_{l\in\nset r}\fro{P_{i,l}}^2\,\ct Q_{i,l}Q_{i,l}\succeq0 .
\]
\end{lemma}

\begin{proof}
Apply to the normalisation the partial trace $\trB$, given by
$(\trB M)_{xy}=\sum_{z\in B}M_{(x,z),(y,z)}$. It is linear, it preserves convergent families,
$\trB(X\otimes Y)=\tr(Y)\,X$ and $\trB\Id=b\Id$, so with $\tr(\ct QQ)=\fro Q^2$ the result is a family
summing to $b\Id$ whose term $i$ is $\sum_l\fro{Q_{i,l}}^2\ct P_{i,l}P_{i,l}$. The matrix on the left
of the first inequality is the sum of the terms with $i\ge N_0$, a convergent family of positive
semidefinite matrices, and it is positive semidefinite because the positive semidefinite cone is
closed. The second inequality is the first with the two tensor factors exchanged.
\end{proof}

\subsection{The partition step}\label{sec:product-partition}

\begin{proposition}\label{prop:partition-step}
Let $A$, $B$, $A'$ and $B'$ be nonempty, let $J$ be a finite set, and let $C_j\in\Matr{A'}A$,
$D_j\in\Matr{B'}B$ and $s_j,p_j\in\R$ for $j\in J$ satisfy $\abs{s_j}\le1$, $p_j\ge0$,
$\fro{C_j}^2\le a$, $\fro{D_j}^2\le b$,
\[
\Id-\sum_{j\in J}p_j\,\ct C_jC_j\succeq0\qquad\text{and}\qquad\Id-\sum_{j\in J}p_j\,\ct D_jD_j\succeq0 .
\]
Then for every $q\in\N$ with $q\ge1$ the map $X\mapsto\sum_{j\in J}p_js_j\Ad_{C_j\otimes D_j}(X)$
in $\Map{A\times B}{A'\times B'}$ has an $\LOpm$-decomposition of weight at most
\[
16(a+b)+\frac{\card J\,ab}{q(a+b)} .
\]
\end{proposition}

\begin{proof}
For $X\in\Mat A$ and $Y\in\Mat B$ let $\diag(X,Y)\in\Mat{A\sqcup B}$ be the block diagonal matrix
with diagonal blocks $X$ and $Y$. It is positive semidefinite if and only if $X$ and $Y$ are: if
$X=\ct FF$ and $Y=\ct GG$, as every positive semidefinite matrix can be written, then
$\diag(X,Y)=\ct{\diag(F,G)}\diag(F,G)$, and conversely principal submatrices of a positive
semidefinite matrix are positive semidefinite. Moreover $\tr\diag(X,Y)=\tr X+\tr Y$ and
$c\Id-\sum_i\diag(X_i,Y_i)=\diag(c\Id-\sum_iX_i,\;c\Id-\sum_iY_i)$ for finite families.

We first round the weights. Let $N=q(a+b)>0$ and $n_j=\lfloor Np_j\rfloor\in\N$, so that
$0\le p_j-n_j/N\le1/N$. Let $m=\sum_jn_j$ and let $\pi\colon\nset m\to J$ take each value $j$ exactly
$n_j$ times; then $\sum_{i\in\nset m}f(\pi(i))=\sum_{j\in J}n_jf(j)$ for every function $f$ on $J$
with values in a commutative group.

The matrices to be partitioned are
$M_i=\diag\bigl(N^{-1}\ct C_{\pi(i)}C_{\pi(i)},\;N^{-1}\ct D_{\pi(i)}D_{\pi(i)}\bigr)\in\Mat{A\sqcup B}$
for $i\in\nset m$. They are positive semidefinite, and
\[
\Id-\sum_{i\in\nset m}M_i=\diag\Bigl(\Id-\sum_j\tfrac{n_j}{N}\ct C_jC_j,\;\Id-\sum_j\tfrac{n_j}{N}\ct D_jD_j\Bigr)\succeq0,
\]
because $\Id-\sum_j\frac{n_j}N\ct C_jC_j=(\Id-\sum_jp_j\ct C_jC_j)+\sum_j(p_j-\frac{n_j}N)\ct C_jC_j$
is a sum of positive semidefinite matrices, and likewise for $D$. Finally
$\tr M_i=N^{-1}(\fro{C_{\pi(i)}}^2+\fro{D_{\pi(i)}}^2)\le(a+b)/N=1/q$.

By \cref{cor:partition}, applied to the matrices $M_i$ with $r=q$, $t_k=1/q$ for $k\in\nset q$ and
$\varepsilon=1/q$, there is $g\colon\nset m\to\nset q$ such that for every $k$
\[
\frac1q\Bigl(1+\sqrt{q\cdot\tfrac1q}\Bigr)^2\Id-\sum_{i:\,g(i)=k}M_i\succeq0,
\qquad\text{where }\frac1q\Bigl(1+\sqrt{q\cdot\tfrac1q}\Bigr)^2=\frac4q=\frac{4(a+b)}N .
\]
The left-hand side is block diagonal, so both blocks are positive semidefinite, and multiplying them
by $N$ gives, for every $k\in\nset q$,
\[
4(a+b)\Id-\sum_{i:\,g(i)=k}\ct C_{\pi(i)}C_{\pi(i)}\succeq0\qquad\text{and}\qquad
4(a+b)\Id-\sum_{i:\,g(i)=k}\ct D_{\pi(i)}D_{\pi(i)}\succeq0 .
\]

For each $k\in\nset q$, \cref{prop:sign-average} with $\Gamma=\{i:g(i)=k\}$, the matrices
$C_{\pi(i)}$ and $D_{\pi(i)}$, the weights $s_{\pi(i)}$ and $l=u=4(a+b)$ gives an
$\LOpm$-decomposition of $X\mapsto\sum_{i:\,g(i)=k}s_{\pi(i)}\Ad_{C_{\pi(i)}\otimes D_{\pi(i)}}(X)$ of
weight at most $16(a+b)^2$. By \cref{lem:decompositions}, summing over $k$ and multiplying by $1/N$
gives an $\LOpm$-decomposition of weight at most $q\cdot16(a+b)^2/N=16(a+b)$ of the map
\[
X\mapsto\frac1N\sum_{i\in\nset m}s_{\pi(i)}\Ad_{C_{\pi(i)}\otimes D_{\pi(i)}}(X)
=\sum_{j\in J}\frac{n_j}N\,s_j\Ad_{C_j\otimes D_j}(X).
\]

It remains to treat the rounding remainder. By \cref{prop:filler}(b) with $w=s_j$, each map
$X\mapsto s_j\Ad_{C_j\otimes D_j}(X)$ has an $\LOpm$-decomposition of weight at most
$\fro{C_j}^2\fro{D_j}^2\le ab$. Multiplying by $p_j-n_j/N\in[0,1/N]$ and summing over $j$
(\cref{lem:decompositions}) gives an $\LOpm$-decomposition of
$X\mapsto\sum_j(p_j-\frac{n_j}N)s_j\Ad_{C_j\otimes D_j}(X)$ of weight at most
$\card J\,ab/N=\card J\,ab/(q(a+b))$. The sum of the last two maps is the map of the proposition,
and \cref{lem:decompositions} gives the bound.
\end{proof}

\subsection{Maps in \texorpdfstring{$\SEPs$}{SEP-star}}\label{sec:product-sep}

\begin{proposition}\label{prop:sep-linear}
Let $A$, $B$, $A'$ and $B'$ be nonempty.
\begin{enumerate}[label=(\alph*)]
\item Every $G\in\SEPs$ in $\Map{A\times B}{A'\times B'}$ has, for every real $\delta>0$, an
$\LOpm$-decomposition of weight at most $16(a+b)+\delta$.
\item Let $J$ be a finite set, and let $P_j\in\Matr{A'}A$, $Q_j\in\Matr{B'}B$ and $s_j\in\R$ with
$\abs{s_j}\le1$ for $j\in J$ satisfy
\[
b\Id-\sum_{j\in J}\fro{Q_j}^2\,\ct P_jP_j\succeq0\qquad\text{and}\qquad
a\Id-\sum_{j\in J}\fro{P_j}^2\,\ct Q_jQ_j\succeq0 .
\]
Then for every $q\in\N$ with $q\ge1$ the map $X\mapsto\sum_{j\in J}s_j\Ad_{P_j\otimes Q_j}(X)$ in
$\Map{A\times B}{A'\times B'}$ has an $\LOpm$-decomposition of weight at most
$16(a+b)+\card J\,ab/(q(a+b))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(b) Write $\alpha_j=\fro{P_j}^2$ and $\beta_j=\fro{Q_j}^2$. Put $C_j=\sqrt{a/\alpha_j}\,P_j$ if
$\alpha_j>0$ and $C_j=0$ otherwise, $D_j=\sqrt{b/\beta_j}\,Q_j$ if $\beta_j>0$ and $D_j=0$ otherwise,
and $p_j=\alpha_j\beta_j/(ab)\ge0$. We check the hypotheses of \cref{prop:partition-step}. Since
$\ct{(\sqrt cM)}(\sqrt cM)=c\ct MM$ for $c\ge0$, we have $\fro{C_j}^2\le a$ and $\fro{D_j}^2\le b$.
If $\alpha_j>0$ then $p_j\ct C_jC_j=\frac{\beta_j}b\ct P_jP_j$, and if $\alpha_j=0$ then $P_j=0$,
because $\fro M=0$ only for $M=0$, and both sides vanish. Hence
$\Id-\sum_jp_j\ct C_jC_j=b^{-1}(b\Id-\sum_j\beta_j\ct P_jP_j)\succeq0$, and in the same way
$p_j\ct D_jD_j=\frac{\alpha_j}a\ct Q_jQ_j$ and $\Id-\sum_jp_j\ct D_jD_j\succeq0$. Finally
$p_j\Ad_{C_j\otimes D_j}=\Ad_{P_j\otimes Q_j}$: if $\alpha_j\beta_j>0$ the left-hand side is
$\frac{\alpha_j\beta_j}{ab}\cdot\frac a{\alpha_j}\cdot\frac b{\beta_j}\Ad_{P_j\otimes Q_j}$, since
$\Ad_{(\sqrt cC)\otimes(\sqrt dD)}=cd\Ad_{C\otimes D}$ for $c,d\ge0$, and otherwise $P_j=0$ or
$Q_j=0$ and both sides vanish. So the map of (b) is the map
$X\mapsto\sum_jp_js_j\Ad_{C_j\otimes D_j}(X)$ of \cref{prop:partition-step}, which gives the bound.

(a) Let $r$, $P$, $Q$ and $s$ be as in \cref{def:sepstar} for $G$. By \cref{prop:sep-elementary}(c)
with $\eta=\delta/2$ there is $N_0$ such that the tail map
$X\mapsto G(X)-\sum_{i<N_0}s_i\sum_l\Ad_{P_{i,l}\otimes Q_{i,l}}(X)$ has an $\LOpm$-decomposition of
weight at most $\delta/2$. The head map is $X\mapsto\sum_{j\in J}s_{j_1}\Ad_{P_j\otimes Q_j}(X)$ with
$J=\nset{N_0}\times\nset r$, where $P_j=P_{j_1,j_2}$ and $Q_j=Q_{j_1,j_2}$ for $j=(j_1,j_2)$. By
\cref{lem:partial-trace} these families satisfy the two inequalities of (b). With
\[
q=\Bigl\lceil\frac{\card J\,ab}{(a+b)\,\delta/2}\Bigr\rceil+1\ge1
\]
we have $\card J\,ab/(q(a+b))\le\delta/2$, so (b) gives an $\LOpm$-decomposition of the head map of
weight at most $16(a+b)+\delta/2$. Since $G$ is the sum of the head map and the tail map,
\cref{lem:decompositions} gives the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:product}]
Let $A$ and $B$ be nonempty and $\mathcal N\in\Map{A\times B}{A'\times B'}$. Every $G\in\SEPs$ in
$\Map{A\times B}{A'\times B'}$ has, for every real $\delta>0$, an $\LOpm$-decomposition of weight at
most $16(a+b)+\delta$: by \cref{prop:sep-linear}(a) if $A'$ and $B'$ are nonempty, and otherwise
because $G$ is then the zero map, which has the empty decomposition. Since $16(a+b)>0$, the transfer
in \cref{lem:decompositions}(d) gives $\gam{\LOpm}{\mathcal N}\le16(a+b)\,\gam{\SEPs}{\mathcal N}$.
The bound $\gam{\LOpm}{\mathcal N}\le ab\,\gam{\SEPs}{\mathcal N}$ is proved in
\cref{sec:elementary}. The two bounds together give the bound with $\min\{ab,16(a+b)\}$.
\end{proof}

\section{Local operations against LOCC}\label{sec:ratio}

This section proves \cref{thm:ratio} and bounds the costs of the zero swap per copy. Part (a) of
\cref{thm:ratio} combines \cref{thm:product} for $A'=A$ and $B'=B$ with the inclusions
$\LOpm\subseteq\LOs$ and $\LOCC\subseteq\SEPs$ of \cref{prop:locc-sep}; part (b) is the case $k=1$ of
\cref{thm:zs-lower,thm:zs-upper}; part (c) follows from (a) and \cref{prop:measure-prepare}, which
concerns the channel that measures Alice's system in the computational basis and prepares the
outcome in Bob's system.

Throughout this section $A$ and $B$ are finite sets, $a=\card A$ and $b=\card B$.

\begin{proposition}\label{prop:measure-prepare}
For $n\in\N$ let $\mathcal M_n\in\Op{\nset n\times\nset n}$ be the map
$\mathcal M_n(X)=\sum_{j\in\nset n}\sum_{w\in\nset n}\Ad_{\munit jj\otimes\munit jw}(X)$.
\begin{enumerate}[label=(\alph*)]
\item For every $n\in\N$, $\mathcal M_n$ is an LOCC channel and $\gam{\LOCC}{\mathcal M_n}\le1$.
\item Let $n\ge1$, $m\in\N$, $c_0,\dots,c_{m-1}\in\R$ and
$G_0,\dots,G_{m-1}\in\Op{\nset n\times\nset n}$ with $G_t\in\LOs$ for every $t$, such that
$\mathcal M_n(X)=\sum_{t\in\nset m}c_tG_t(X)$ for every $X\in\Mat{\nset n\times\nset n}$. Then
$n\le\sum_{t\in\nset m}\abs{c_t}$.
\item For every $n\ge1$, $n\le\gam{\LOs}{\mathcal M_n}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $\sum_j\ct{\munit jj}\munit jj=\Id$ and $\sum_w\ct{\munit jw}\munit jw=\Id$ for every
$j$, rule (i) of \cref{def:locc-protocol} gives for each $j$ the protocol
$X\mapsto\sum_w\Ad_{\Id\otimes\munit jw}(X)$, and \cref{lem:locc-build}(b) with the outcomes
$j\in\nset n$ and $K_j=\munit jj$ gives that $\mathcal M_n$ is an LOCC protocol, by
$\Ad_{\Id\otimes\munit jw}\circ\Ad_{\munit jj\otimes\Id}=\Ad_{\munit jj\otimes\munit jw}$.
Carried by \cref{lem:ancillas}(a) along the bijections $x\mapsto(x,0)$ of $\nset n$ onto
$\nset n\times\nset1$, it gives a protocol on $(\nset n\times\nset1)\times(\nset n\times\nset1)$;
with the vector $(1)\in\C^{\nset1}$ as the ancilla of each party, $\emb(X,(1),(1))$ and $\tranc$
only rename indices, so $\mathcal M_n$ is
an LOCC channel (\cref{def:locc-channel}), and \cref{lem:decompositions}(b)(iv)
and (a) give $\gam{\LOCC}{\mathcal M_n}\le1$.

(b) Fix $o\in\nset n$ and let
$\Phi(N)=\sum_{j\in\nset n}N\bigl(\munit{(j,o)}{(j,o)}\bigr)_{(j,j),(j,j)}$. As in
\cref{prop:msg-lostar}(d), $\Phi$ is sum-linear. Since
$\Ad_M(\munit pq)_{xy}=M_{xp}\cj{M_{yq}}$, the term of $\Phi(\mathcal M_n)$ indexed by $j$ is
$\sum_{i,w}\ind{j=i\text{ and }o=w}=1$, so $\Phi(\mathcal M_n)=n$, and
$\Phi(\Ad_{K\otimes L})=\sum_j\abs{K_{jj}}^2\abs{L_{jo}}^2$ for all $K,L\in\Mat{\nset n}$. Let
$r,s$, $K_{i,l}$, $L_{j',m}$ and $a_{ij'}$ be as in \cref{def:lostar} for some $G\in\LOs$. As in the
proof of \cref{prop:msg-lostar}(i), $\Phi(G)=\sum_{(i,j')}a_{ij'}g_{ij'}$ with
$g_{ij'}=\sum_l\sum_m\sum_j\abs{(K_{i,l})_{jj}}^2\abs{(L_{j',m})_{jo}}^2\ge0$, and
$\abs{a_{ij'}g_{ij'}}\le g_{ij'}$. Let $F\subseteq\N\times\N$ be finite with projections $F_1$
and $F_2$. Since $\abs{(K_{i,l})_{jj}}^2\le\sqn{K_{i,l}e_j}$, \cref{lem:instruments}(b) applied to
$e_j$ gives $\sum_{i\in F_1}\sum_l\abs{(K_{i,l})_{jj}}^2\le1$ for every $j$, and applied to $e_o$
it gives $\sum_{j'\in F_2}\sum_m\sum_j\abs{(L_{j',m})_{jo}}^2\le1$; hence
$\sum_{(i,j')\in F}g_{ij'}\le\sum_{(i,j')\in F_1\times F_2}g_{ij'}\le1$, and
\cref{lem:instruments}(d) gives $\abs{\Phi(G)}\le1$. Weak duality (\cref{lem:decompositions}(f)) gives
$\sum_t\abs{c_t}\ge n$.

(c) follows from (b) as \cref{cor:zs-range}(b) follows from \cref{cor:zs-range}(a).
\end{proof}

\begin{proof}[Proof of \cref{thm:ratio}]
(a) Let $A$ and $B$ be nonempty, $\mathcal N\in\Op{A\times B}$ and $c=\min\{ab,16(a+b)\}$. By
\cref{prop:locc-sep}(f), $\gam{\LOs}{\mathcal N}\le\gam{\LOpm}{\mathcal N}$ and
$\gam{\SEPs}{\mathcal N}\le\gam{\LOCC}{\mathcal N}$. By \cref{thm:product} with $A'=A$ and $B'=B$,
$\gam{\LOpm}{\mathcal N}\le c\,\gam{\SEPs}{\mathcal N}$. Since multiplication by $c$ is monotone on
$\Rext$,
\[
\gam{\LOs}{\mathcal N}\le\gam{\LOpm}{\mathcal N}\le c\,\gam{\SEPs}{\mathcal N}
\le c\,\gam{\LOCC}{\mathcal N}.
\]

(b) Let $d\ge1$. By \cref{thm:zs-upper} with $k=1$, the map $\Pch d=\Uzs d1$ has an
$\LOCC$-decomposition of weight $2\cdot4d-1=8d-1$, so $\gam{\LOCC}{\Pch d}\le8d-1$ by
\cref{lem:decompositions}(a). By \cref{thm:zs-lower} with $k=1$, every $\LOs$-decomposition of
$\Pch d$ has weight at least $d^2$; hence so has the infimum of these weights in $\Rext$, which is
$\gam{\LOs}{\Pch d}$ (\cref{def:cost}).

(c) Let $A$ and $B$ be nonempty and $\mathcal N\in\Op{A\times B}$ with
$0<\gam{\LOCC}{\mathcal N}<\infty$. By (a), and since $\min\{ab,16(a+b)\}\le16(a+b)$,
$\gam{\LOs}{\mathcal N}\le16(a+b)\,\gam{\LOCC}{\mathcal N}$; dividing by the finite nonzero element
$\gam{\LOCC}{\mathcal N}$ of $\Rext$ gives
$\gam{\LOs}{\mathcal N}/\gam{\LOCC}{\mathcal N}\le16(a+b)$. Hence $\rho(A,B)\le16(a+b)$.

Now let $n\ge1$ and $A=B=\nset n$, so that $a=b=n$ and $16(a+b)=32n$; this is the upper bound.
By \cref{prop:measure-prepare}, $\gam{\LOCC}{\mathcal M_n}\le1<\infty$ and
$n\le\gam{\LOs}{\mathcal M_n}$. If $\gam{\LOCC}{\mathcal M_n}$ were $0$, then (a) would give
$\gam{\LOs}{\mathcal M_n}=0<n$. Hence $0<\gam{\LOCC}{\mathcal M_n}<\infty$, and $\mathcal M_n$ is
one of the maps in the supremum defining $\rho(A,B)$. Its quotient is at least $n/1=n$; this is the
lower bound.
\end{proof}

The separation of \cref{thm:zeroswap} persists for the costs per copy; here $x^{1/k}$ for
$x\in\Rext$ is the real power with $\infty^{1/k}=\infty$, and $\Uzs dk$ is the map of
\cref{def:zero-swap}.

\begin{corollary}\label{cor:zs-regularised}
\begin{enumerate}[label=(\alph*)]
\item For every $d\in\N$ and every $k\ge1$, $d^2\le\gam{\LOs}{\Uzs dk}^{1/k}$.
\item For all $d,k\ge1$, $\gam{\LOCC}{\Uzs dk}^{1/k}\le2^{1/k}\cdot4d$.
\item For every $d\ge5$,
$d^2\le\liminf_{k\to\infty}\gam{\LOs}{\Uzs dk}^{1/k}$,
$\limsup_{k\to\infty}\gam{\LOCC}{\Uzs dk}^{1/k}\le4d$ and $4d<d^2$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By \cref{thm:zs-lower}, every $\LOs$-decomposition of $\Uzs dk$ has weight at least $d^{2k}$, so
$d^{2k}\le\gam{\LOs}{\Uzs dk}$ (\cref{def:cost}); the map $x\mapsto x^{1/k}$ is monotone on $\Rext$
and $(d^{2k})^{1/k}=d^2$. (b) By \cref{thm:zs-upper} and \cref{lem:decompositions}(a),
$\gam{\LOCC}{\Uzs dk}\le2(4d)^k-1\le2(4d)^k$, and $(2(4d)^k)^{1/k}=2^{1/k}\cdot4d$. (c) The first
inequality follows from (a), which holds for every $k\ge1$; the second from (b), since
$2^{1/k}\cdot4d\to4d$ as $k\to\infty$; and $4d<d\cdot d$ as $d\ge5$.
\end{proof}

\section{Open questions}\label{sec:open}

Throughout, $\Uzs dk$ and $\cUph$ are the maps of \cref{def:zero-swap,def:controlled-phase}.
The bound $16(a+b)$ of \cref{thm:product} holds for every class contained in $\SEPs$: if $A$ and
$B$ are nonempty and $T$ is a set of maps in $\Map{A\times B}{A'\times B'}$ contained in $\SEPs$,
then $\gam{\LOpm}{\mathcal N}\le16(a+b)\,\gam T{\mathcal N}$ for every
$\mathcal N\in\Map{A\times B}{A'\times B'}$, and, if $A'=A$ and $B'=B$, also
$\gam{\LOs}{\mathcal N}\le16(a+b)\,\gam T{\mathcal N}$, by \cref{lem:decompositions}(c) and
\cref{prop:locc-sep}(e).

\begin{enumerate}[label=(\arabic*)]
\item For integers $d,k\ge1$, what are $\gam{\LOs}{\Uzs dk}$ and $\gam{\LOCC}{\Uzs dk}$?
\item What is $\gam{\LOs}{\cUph}$?
\item For finite nonempty sets $A$ and $B$ with $a=\card A$ and $b=\card B$, let $c(a,b)$ be the
least element of $\Rext$ such that $\gam{\LOs}{\mathcal N}\le c(a,b)\,\gam{\LOCC}{\mathcal N}$
for every $\mathcal N\in\Op{A\times B}$. What is the least constant $C$ with $c(a,b)\le C(a+b)$ for all $a,b\ge1$?
\item What is the least constant $C$ such that
$\gam{\LOpm}{\mathcal N}\le C(a+b)\,\gam{\SEPs}{\mathcal N}$ for all finite sets $A$, $B$,
$A'$, $B'$ with $a=\card A\ge1$ and $b=\card B\ge1$ and every
$\mathcal N\in\Map{A\times B}{A'\times B'}$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\defbibnote{arxivversions}{Page, equation and theorem numbers of a work with an arXiv identifier refer to the arXiv version given in its entry.}
\printbibliography[prenote=arxivversions]

\appendix
\crefalias{section}{appendix}

\section{LOCC protocols}\label{app:locc}

This appendix gives the inductive definition of the LOCC protocols of \cref{def:locc-channel},
the embedding of ancillas and the partial trace over them, and the constructions of protocols used
in the main text: the protocol for the zero swap in \cref{sec:zs-protocol} uses
\cref{lem:locc-build}(e), the protocol for the controlled phase in \cref{sec:cp} uses
\cref{lem:locc-build}(d), and \cref{thm:resource} uses \cref{lem:ancillas}(b). Throughout,
$A$, $B$, $A'$ and $B'$ are finite sets.

\begin{definition}\label{def:locc-protocol}
Let $\alpha$ and $\beta$ be finite sets. The set $\LOCCp(\alpha,\beta)\subseteq\Op{\alpha\times\beta}$
of \emph{LOCC protocols} on $\alpha\times\beta$ is the least set of maps with the following three
properties.
\begin{enumerate}[label=(\roman*)]
\item For $r,s\in\N$, $K_0,\dots,K_{r-1}\in\Mat\alpha$ and $L_0,\dots,L_{s-1}\in\Mat\beta$ with
$\sum_{l\in\nset r}\ct K_lK_l=\Id$ and $\sum_{m\in\nset s}\ct L_mL_m=\Id$, the map
$X\mapsto\sum_{l\in\nset r}\sum_{m\in\nset s}\Ad_{K_l\otimes L_m}(X)$ is in $\LOCCp(\alpha,\beta)$.
\item For $n,r\in\N$, matrices $K_{i,l}\in\Mat\alpha$ for $i\in\nset n$ and $l\in\nset r$ with
$\sum_{i\in\nset n}\sum_{l\in\nset r}\ct K_{i,l}K_{i,l}=\Id$, and
$\Lambda_0,\dots,\Lambda_{n-1}\in\LOCCp(\alpha,\beta)$, the map
$X\mapsto\sum_{i\in\nset n}\Lambda_i\bigl(\sum_{l\in\nset r}\Ad_{K_{i,l}\otimes\Id}(X)\bigr)$
is in $\LOCCp(\alpha,\beta)$.
\item For $n,r\in\N$, matrices $L_{i,l}\in\Mat\beta$ for $i\in\nset n$ and $l\in\nset r$ with
$\sum_{i\in\nset n}\sum_{l\in\nset r}\ct L_{i,l}L_{i,l}=\Id$, and
$\Lambda_0,\dots,\Lambda_{n-1}\in\LOCCp(\alpha,\beta)$, the map
$X\mapsto\sum_{i\in\nset n}\Lambda_i\bigl(\sum_{l\in\nset r}\Ad_{\Id\otimes L_{i,l}}(X)\bigr)$
is in $\LOCCp(\alpha,\beta)$.
\end{enumerate}
\end{definition}

In the explicit protocols of \cref{lem:locc-build}(d) and (e) the final product channel (rule (i))
is a unitary of one party and is counted as a round.

\begin{definition}\label{def:anc}
For $X\in\Mat{A\times B}$, $a\in\C^{A'}$ and $b\in\C^{B'}$, the matrix
$\emb(X,a,b)\in\Mat{(A\times A')\times(B\times B')}$ has the entries
\[
\emb(X,a,b)_{((x,x'),(y,y')),((u,u'),(v,v'))}
=X_{(x,y),(u,v)}\,\bigl(a_{x'}\cj{a_{u'}}\bigr)\bigl(b_{y'}\cj{b_{v'}}\bigr).
\]
For $Y\in\Mat{(A\times A')\times(B\times B')}$ the matrix $\tranc(Y)\in\Mat{A\times B}$ has the
entries
\[
\tranc(Y)_{(x,y),(u,v)}=\sum_{i\in A'}\sum_{j\in B'}Y_{((x,i),(y,j)),((u,i),(v,j))}.
\]
\end{definition}

\begin{lemma}\label{lem:locc-build}
Let $\alpha$ and $\beta$ be finite sets.
\begin{enumerate}[label=(\alph*)]
\item If $P\in\Mat\alpha$ and $Q\in\Mat\beta$ satisfy $\ct PP=\Id$ and $\ct QQ=\Id$, then
  $X\mapsto\Ad_{P\otimes Q}(X)$ is in $\LOCCp(\alpha,\beta)$.
\item Let $O$ be a finite set, $K_o\in\Mat\alpha$ for $o\in O$ with $\sum_{o\in O}\ct K_oK_o=\Id$, and
  $\Lambda_o\in\LOCCp(\alpha,\beta)$ for $o\in O$. Then
  $X\mapsto\sum_{o\in O}\Lambda_o\bigl(\Ad_{K_o\otimes\Id}(X)\bigr)$ is in $\LOCCp(\alpha,\beta)$.
\item Let $O$ be a finite set, $L_o\in\Mat\beta$ for $o\in O$ with $\sum_{o\in O}\ct L_oL_o=\Id$, and
  $\Lambda_o\in\LOCCp(\alpha,\beta)$ for $o\in O$. Then
  $X\mapsto\sum_{o\in O}\Lambda_o\bigl(\Ad_{\Id\otimes L_o}(X)\bigr)$ is in $\LOCCp(\alpha,\beta)$.
\item Let $O_1$ and $O_2$ be finite sets, $M_1(o_1)\in\Mat\alpha$, $M_2(o_1,o_2)\in\Mat\beta$ and
  $M_3(o_2)\in\Mat\alpha$ for $o_1\in O_1$ and $o_2\in O_2$, such that
  $\sum_{o\in O_1}\ct{M_1(o)}M_1(o)=\Id$, $\sum_{o\in O_2}\ct{M_2(o_1,o)}M_2(o_1,o)=\Id$ for every
  $o_1\in O_1$, and $\ct{M_3(o_2)}M_3(o_2)=\Id$ for every $o_2\in O_2$. Then there is
  $\Lambda\in\LOCCp(\alpha,\beta)$ with
  \[
  \Lambda(X)=\sum_{(o_1,o_2)\in O_1\times O_2}\Ad_{(M_3(o_2)M_1(o_1))\otimes M_2(o_1,o_2)}(X)
  \quad\text{for every }X\in\Mat{\alpha\times\beta}.
  \]
\item Let $O_1,\dots,O_5$ be finite sets and let $M_1(o_1)$, $M_3(o_2,o_3)$, $M_5(o_4,o_5)\in\Mat\alpha$
  and $M_2(o_1,o_2)$, $M_4(o_3,o_4)$, $M_6(o_5)\in\Mat\beta$ for $o_j\in O_j$, such that
  \begin{gather*}
  \sum_{o\in O_1}\ct{M_1(o)}M_1(o)=\Id,\qquad
  \sum_{o\in O_{j+1}}\ct{M_{j+1}(o_j,o)}M_{j+1}(o_j,o)=\Id\ \text{ for }j=1,2,3,4\text{ and every }o_j\in O_j,\\
  \ct{M_6(o_5)}M_6(o_5)=\Id\ \text{ for every }o_5\in O_5.
  \end{gather*}
  Then there is $\Lambda\in\LOCCp(\alpha,\beta)$ with
  \[
  \Lambda(X)=\sum_{(o_1,\dots,o_5)\in O_1\times\dots\times O_5}
  \Ad_{(M_5(o_4,o_5)M_3(o_2,o_3)M_1(o_1))\otimes(M_6(o_5)M_4(o_3,o_4)M_2(o_1,o_2))}(X)
  \quad\text{for every }X\in\Mat{\alpha\times\beta}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a)--(c) are rules (i)--(iii) of \cref{def:locc-protocol} with $r=s=1$ and $r=1$; (d) and (e)
follow by applying (a) to the last round and then (b) and (c) alternately backwards, the composed
terms collapsing by $\Ad_{P\otimes Q}(\Ad_{P'\otimes Q'}(X))=\Ad_{PP'\otimes QQ'}(X)$.
\end{proof}

For finite sets $\iota$ and $\iota'$, a bijection $e\colon\iota\to\iota'$ and $M\in\Mat\iota$, let
$M^e\in\Mat{\iota'}$ have the entries $(M^e)_{x'y'}=M_{e^{-1}(x'),e^{-1}(y')}$. For bijections
$e_\alpha\colon\alpha\to\alpha'$ and $e_\beta\colon\beta\to\beta'$, $e_\alpha\times e_\beta$ is the
bijection $(x,y)\mapsto(e_\alpha(x),e_\beta(y))$ of $\alpha\times\beta$ onto $\alpha'\times\beta'$.

\begin{lemma}\label{lem:ancillas}
\begin{enumerate}[label=(\alph*)]
\item Let $\alpha$, $\beta$, $\alpha'$ and $\beta'$ be finite sets, $e_\alpha\colon\alpha\to\alpha'$
  and $e_\beta\colon\beta\to\beta'$ bijections, $e=e_\alpha\times e_\beta$, and
  $\Lambda\in\LOCCp(\alpha,\beta)$. Then the map
  $X\mapsto\bigl(\Lambda(X^{e^{-1}})\bigr)^{e}$ is in $\LOCCp(\alpha',\beta')$.
\item Let $\Lambda\in\LOCCp(A\times A',B\times B')$, and let $a\in\C^{A'}$ and $b\in\C^{B'}$ with
  $\sqn a=1$ and $\sqn b=1$. Then the map $X\mapsto\tranc\bigl(\Lambda(\emb(X,a,b))\bigr)$ is an
  LOCC channel on $A\times B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) follows by induction on \cref{def:locc-protocol}, since reindexing along a bijection commutes
with finite sums, products, conjugate transposition and Kronecker products and fixes $\Id$; (b)
follows from (a) by enumerating $A'$ and $B'$, which reindexes $\emb(X,a,b)$ and leaves $\tranc$
unchanged.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

We first record the costs in two degenerate situations; $A$, $B$, $A'$, $B'$ are finite sets with
$a=\card A$ and $b=\card B$. Every map in $\SEPs$, $\LOpm$, $\LOs$ or $\LOCC$ vanishes at $0$, so a
map $\mathcal N\in\Map{A\times B}{A'\times B'}$ with $\mathcal N(0)\ne0$ has
$\gam{\SEPs}{\mathcal N}=\gam{\LOpm}{\mathcal N}=\infty$, and, if $A'=A$ and $B'=B$, also
$\gam{\LOCC}{\mathcal N}=\gam{\LOs}{\mathcal N}=\infty$.
If $\kappa$ is an empty set, every map in $\Map\iota\kappa$ is the zero map, and its cost with
respect to every set of maps in $\Map\iota\kappa$ is $0$; in particular, if $A'$ or $B'$ is empty,
then every $\mathcal N\in\Map{A\times B}{A'\times B'}$ has
$\gam{\LOpm}{\mathcal N}=\gam{\SEPs}{\mathcal N}=0$, so that
$\gam{\LOpm}{\mathcal N}\le ab\,\gam{\SEPs}{\mathcal N}$ and
$\gam{\LOpm}{\mathcal N}\le16(a+b)\,\gam{\SEPs}{\mathcal N}$.
If $A$ or $B$ is empty and $E\in\Mat{A'\times B'}$ is nonzero, the constant map $\mathcal N$ with
value $E$ has $\gam{\LOpm}{\mathcal N}=\infty$ and $ab\,\gam{\SEPs}{\mathcal N}=0$, so the bound
$ab$ of \cref{thm:product} fails for it.
The bound $\gam{\LOpm}{\mathcal N}\le16(a+b)\,\gam{\SEPs}{\mathcal N}$ holds for every
$\mathcal N\in\Map{A\times B}{A'\times B'}$ as soon as one of $A$ and $B$ is nonempty, and
$\gam{\LOs}{\mathcal N}\le16(a+b)\,\gam{\LOCC}{\mathcal N}$ holds for every
$\mathcal N\in\Op{A\times B}$ without any assumption on $A$ and $B$.

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. The declarations belong to batch \texttt{B0059} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}}, batch \texttt{B0076} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}}, and the Lake projects
\texttt{papers/P0020/lean} and \texttt{papers/P0020/lean-product} of \cite{li2026math}; the path of
the file of a declaration names the batch or the Lake project it belongs to, as explained in the next paragraph.

A path such as \texttt{B0059/Statements/Main.lean} denotes the file
\path{batches/B0059/B0059/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0059}, and the names in it are relative to the namespace \texttt{B0059}. A path such
as \texttt{B0076/Statements/Main.lean} denotes the file
\path{batches/B0076/B0076/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of
the tag \texttt{B0076}, and the names in it are relative to the namespace \texttt{B0076}. Batch
\texttt{B0076} contains, in its directory \path{batches/B0076/B0059}, unchanged copies of those
files of batch \texttt{B0059} that the files of \path{batches/B0076/B0076} import directly or
indirectly; its proofs use the declarations of batch \texttt{B0059} through these copies, and
they are listed under their paths in batch \texttt{B0059}. A path such as
\texttt{P0020/Theorems.lean} denotes the file \path{papers/P0020/lean/P0020/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0020}. A path such as
\texttt{P0020Product/Theorems.lean} denotes the file
\path{papers/P0020/lean-product/P0020Product/Theorems.lean} of \cite{li2026math}, and the names in
it are relative to the namespace \texttt{P0020Product}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:zeroswap}] \path{Statements.ZeroSwapCosts}, \path{zero_swap_costs}, \path{R0124}, \path{thm_zero_swap_costs}, \path{zeroSwapChannel}, \path{cost_loStar_zeroSwapChannel_ge}, \path{cost_locc_zeroSwapChannel_le}, \path{cor_zeroSwap_costs}, \path{cor_zero_swap_cost}, in \path{B0059/Statements/Main.lean}, \path{B0059/ZeroSwap/Main.lean}, \path{B0059/Verify.lean}, \path{P0020/Theorems.lean}, \path{P0020Product/ZeroSwap.lean}, \path{P0020/ZeroSwap.lean}
\item[\cref{cor:zs-range}] \path{fullWitness}, \path{fullWitness_isSumLinear}, \path{fullWitness_zeroSwap}, \path{fullWitness_ad}, \path{fullWitness_loStar}, \path{zeroSwap_lower_succ}, \path{ofReal_succ_pow}, \path{cost_loStar_zeroSwapChannel_ge_succ}, \path{two_pow_le_of_le}, \path{zeroSwap_bounds_nat_succ}, \path{cor_zeroSwap_cost_separation_succ}, in \path{P0020Product/Lower.lean}
\item[\cref{thm:cphase}] \path{Statements.ControlledPhaseCosts}, \path{controlled_phase_costs}, \path{robustWitness}, \path{robustWitness_isSumLinear}, \path{robustWitness_ad}, \path{robustWitness_controlledPhase}, \path{sum_abs_robustWitness_ad_le_finset}, \path{witness_loStar}, \path{R0125}, \path{thm_controlled_phase_costs}, \path{cor_controlled_phase_cost}, \path{cost}, \path{controlledPhaseChannel}, \path{cost_le}, \path{le_cost}, \path{cost_mono}, in \path{B0059/Statements/Main.lean}, \path{B0059/ControlledPhase/Local.lean}, \path{B0059/Verify.lean}, \path{P0020/Theorems.lean}, \path{P0020/ControlledPhase.lean}, \path{P0020/Costs.lean}
\item[\cref{thm:product}] \path{Statements.ProductCostElementary}, \path{Statements.ProductCostBound}, \path{product_cost_elementary}, \path{product_cost_bound}, \path{R0163}, \path{R0164}, \path{thm_product_cost_elementary}, \path{thm_product_cost_bound}, \path{cor_min_bound}, in \path{B0076/Statements/Main.lean}, \path{B0076/Elementary.lean}, \path{B0076/ProductBound.lean}, \path{B0076/Verify.lean}, \path{P0020Product/Theorems.lean}, \path{P0020Product/Costs.lean}
\item[\cref{thm:ratio}] \path{Statements.LocalCostRatio}, \path{local_cost_ratio}, \path{sq_le_cost_swapWithBasisZeroChannel}, \path{R0165}, \path{thm_local_cost_ratio}, \path{cor_min_bound_locc}, \path{maxCostRatio}, \path{maxCostRatio_le}, \path{cor_measurePrepare}, in \path{B0076/Statements/Main.lean}, \path{B0076/Ratio.lean}, \path{B0076/Verify.lean}, \path{P0020Product/Theorems.lean}, \path{P0020Product/Costs.lean}, \path{P0020Product/Measure.lean}
\item[\cref{def:lostar}] \path{Statements.IsLOStar}, in \path{B0059/Statements/Main.lean}
\item[\cref{def:locc-channel}] \path{Statements.IsLOCCChannel}, in \path{B0059/Statements/Main.lean}
\item[\cref{def:sepstar}] \path{Statements.IsSEPStar}, in \path{B0059/Statements/Main.lean}, \path{B0076/Statements/Main.lean}
\item[\cref{def:signed-lo}] \path{Statements.IsSignedLO}, in \path{B0076/Statements/Main.lean}
\item[\cref{def:cost}] \path{HasDecomposition}, \path{Statements.cost}, \path{cost}, in \path{B0076/Cost.lean}, \path{B0076/Statements/Main.lean}, \path{P0020/Costs.lean}
\item[\cref{def:sum-linear}] \path{IsSumLinear}, in \path{B0059/Basic/Sums.lean}
\item[\cref{lem:decompositions}] \path{HasDecomposition}, \path{cost_le_of_hasDecomposition}, \path{HasDecomposition.mono}, \path{HasDecomposition.congr}, \path{hasDecomposition_zero}, \path{hasDecomposition_of_mem}, \path{HasDecomposition.add}, \path{HasDecomposition.smul}, \path{HasDecomposition.sum}, \path{cost_le_mul_cost}, \path{cost_mono}, \path{IsSumLinear}, \path{isSumLinear_entry}, \path{IsSumLinear.const_mul}, \path{IsSumLinear.add}, \path{IsSumLinear.sum}, \path{IsSumLinear.map_zero}, \path{IsSumLinear.map_sum}, \path{IsSumLinear.map_ad_sum}, \path{cost_ge}, \path{hasSum_apply}, in \path{B0076/Cost.lean}, \path{B0076/Ratio.lean}, \path{B0059/Basic/Sums.lean}, \path{B0059/Basic/Matrix.lean}
\item[\cref{lem:instruments}] \path{instr_hasSum_sqn}, \path{instr_finset_le}, \path{instr_diag_le}, \path{norm_le_one_of_majorant}, \path{dotProduct_gram}, \path{star_dotProduct_self}, \path{sqNorm_single}, \path{gram_diag_re}, \path{sqNorm_nonneg}, in \path{B0059/Basic/Sums.lean}, \path{B0059/Basic/Matrix.lean}
\item[\cref{prop:locc-sep}] \path{isSEPStar_of_kraus}, \path{IsLOCCChannel.isSEPStar}, \path{embedVec}, \path{rowSel}, \path{embedVec_kron_mul}, \path{mul_embedVec_kron_conj}, \path{embedAnc_eq_ad}, \path{traceAnc_ad_kron}, \path{traceAnc_sum}, \path{sum_rowSel_gram}, \path{embedVec_gram}, \path{HasKraus}, \path{hasKraus_of}, \path{IsLOCC.hasKraus}, \path{ad_ad}, \path{ad_sum}, \path{ad_kron_ad}, \path{sum_kronecker}, \path{kronecker_sum}, \path{cor_locc_separable}, \path{separable_of_kraus}, \path{cor_sepStar_cost_le_locc}, \path{isLOStar_of_isSignedLO}, \path{hasSum_of_eq_zero_of_two_le}, \path{hasSum_prod_of_eq_zero_of_two_le}, \path{exists_seq_append}, \path{cor_cost_order}, in \path{B0059/Basic/LOCC.lean}, \path{B0059/Basic/Matrix.lean}, \path{P0020/ControlledPhase.lean}, \path{B0076/Ratio.lean}, \path{P0020Product/Costs.lean}
\item[\cref{prop:phase-states}] \path{phaseVec}, \path{PhaseIdx}, \path{phaseCoef}, \path{phaseLeft}, \path{phaseRight}, \path{phase_decomposition}, \path{sum_abs_phaseCoef}, \path{sqNorm_phaseLeft}, \path{sqNorm_phaseRight}, \path{phaseVec_quad}, \path{star_phaseVec}, \path{indic}, \path{eval_sum}, \path{exponent_eq}, \path{phase_theta_sum}, \path{indic_cond}, \path{phase_scalar}, \path{phase_theta_part}, \path{star_single}, \path{phase_pairs_part}, \path{sqNorm_phaseVec}, \path{sqNorm_star}, \path{sqNorm_single}, in \path{B0059/Basic/PhaseStates.lean}, \path{B0059/Basic/Matrix.lean}
\item[\cref{thm:resource}] \path{resource_decomposition}, \path{lift}, \path{lift_apply_of_injective}, \path{lift_apply_of_not_mem}, \path{sqNorm_lift}, \path{ad_smul_left}, \path{traceAnc_smul}, \path{resVec}, \path{resVec_apply}, \path{resVec_of_not_mem_left}, \path{resVec_of_not_mem_right}, \path{resource_entry}, \path{resMat}, \path{outMat}, \path{resMat_mul}, \path{mul_resMat_conj}, \path{ad_resMat_apply}, \path{ad_resMat_decomp}, \path{resMat_eq}, \path{kron_mul_resMat}, \path{outMat_mul}, \path{mul_outMat_conj}, \path{ad_outMat_apply}, \path{traceAnc_ad_outMat}, \path{traceAnc_sum}, \path{isLOCCChannel_of}, \path{ad_ad}, \path{ad_smul}, \path{ad_sum}, \path{cor_resource_cost}, \path{trace_traceAnc}, \path{trace_isLOCC}, \path{trace_mul_matrixUnit}, \path{trace_ad_outMat}, \path{resVec_sqsum}, \path{trace_ad_resMat}, \path{resource_unitary}, \path{cost}, \path{cost_le}, in \path{B0059/Basic/Resource.lean}, \path{B0059/Basic/LOCC.lean}, \path{B0059/Basic/Matrix.lean}, \path{P0020/ControlledPhase.lean}, \path{P0020/Costs.lean}
\item[\cref{def:column-monomial}] \path{ColumnMonomial}, \path{ColumnMonomial.mat}, \path{ColumnMonomial.comp}, \path{ColumnMonomial.mat_apply}, \path{ColumnMonomial.comp_tgt}, \path{ColumnMonomial.comp_amp}, in \path{B0059/Basic/ColumnMonomial.lean}
\item[\cref{lem:column-monomial}] \path{ColumnMonomial.mat_comp}, \path{ColumnMonomial.gram_apply}, \path{ColumnMonomial.complete_of_tgt}, \path{ColumnMonomial.unitary_of}, \path{complete_sandwich}, \path{complete_mul_right}, \path{complete_mul_left}, \path{complete_prod}, in \path{B0059/Basic/ColumnMonomial.lean}
\item[\cref{def:tensor-power}] \path{piKronecker}, \path{piKronecker_apply}, in \path{B0059/Basic/PiKronecker.lean}
\item[\cref{lem:tensor-powers}] \path{sum_pairs_prod}, \path{piKronecker_mul}, \path{piKronecker_conjTranspose}, \path{piKronecker_one}, \path{piKronecker_complete}, \path{piKronecker_unitary}, in \path{B0059/Basic/PiKronecker.lean}, \path{B0059/ZeroSwap/Protocol.lean}
\item[\cref{def:tables}] \path{bellAmp}, \path{hadAmp}, \path{fourierAmp}, in \path{B0059/Basic/Chars.lean}
\item[\cref{lem:unitary-tables}] \path{norm_stdAddChar}, \path{star_stdAddChar}, \path{stdAddChar_neg_mul}, \path{stdAddChar_sum}, \path{sum_stdAddChar_mul}, \path{star_scale_mul}, \path{bell_term}, \path{bell_complete}, \path{hadamard_complete}, \path{fourier_complete}, in \path{B0059/Basic/Chars.lean}
\item[\cref{def:zero-swap}] \path{Statements.TensorIndex}, \path{Statements.zeroSwap}, \path{Statements.zeroSwapPower}, \path{Statements.swapWithBasisZeroChannel}, \path{zeroSwapPower_unitary}, \path{zeroSwap_zeroSwap}, \path{zeroSwapMap_zeroSwapMap}, \path{zeroSwapPower_apply}, \path{zeroSwapPower_eq}, in \path{B0059/Statements/Main.lean}, \path{B0076/Statements/Main.lean}, \path{P0020/Corollaries.lean}, \path{B0059/ZeroSwap/Defs.lean}
\item[\cref{prop:msg-lostar}] \path{zeroSwapMap}, \path{origin}, \path{msgs}, \path{zeroSwapPower_eq}, \path{zeroSwapMap_origin}, \path{card_msgs}, \path{msgWitness}, \path{restrictMsgs}, \path{msgWitness_isSumLinear}, \path{msgWitness_zeroSwap}, \path{mulVec_restrictMsgs}, \path{msgWitness_ad}, \path{sqNorm_restrict_le}, \path{msgWitness_loStar}, \path{ad_matrixUnit_apply}, in \path{B0059/ZeroSwap/Defs.lean}, \path{B0059/ZeroSwap/Lower.lean}, \path{B0059/Basic/Matrix.lean}
\item[\cref{thm:zs-lower}] \path{zeroSwap_lower}, in \path{B0059/ZeroSwap/Lower.lean}
\item[\cref{def:zs-rounds}] \path{Anc}, \path{ancEquiv}, \path{Loc}, \path{Res}, \path{Bell}, \path{Outcome}, \path{resAnc}, \path{zeroAnc}, \path{flag}, \path{msg}, \path{unmsg}, \path{encodeFlagMap}, \path{encodeFlag}, \path{parityA}, \path{xorCopyA}, \path{loadMsgA}, \path{bellMeasureA}, \path{pauliCorrectA}, \path{retrieveMsgA}, \path{hadamardErase}, \path{phaseFixA}, \path{swapFlagA}, \path{xorCopyB}, \path{parityB}, \path{loadMsgB}, \path{bellMeasureB}, \path{pauliCorrectB}, \path{retrieveMsgB}, \path{phaseFixB}, \path{swapFlagB}, \path{round1}, \path{round2}, \path{round3}, \path{round4}, \path{round5}, \path{round6}, \path{krausA}, \path{krausB}, \path{bellAmp}, \path{hadAmp}, in \path{B0059/ZeroSwap/Operators.lean}, \path{B0059/Basic/Chars.lean}
\item[\cref{lem:zs-rounds-complete}] \path{flag_zero}, \path{flag_of_ne}, \path{msg_zero}, \path{unmsg_ne_zero}, \path{msg_unmsg}, \path{unmsg_msg}, \path{encodeFlagMap_input}, \path{encodeFlagMap_decode}, \path{encodeFlagMap_involutive}, \path{resAnc_injective}, \path{zmod2_one_ne_zero}, \path{zmod2_zero_ne_one}, \path{sum_indicator_mul}, \path{unitary_mul}, \path{encodeFlag_unitary}, \path{xorCopy_unitary}, \path{conditionalSwap_unitary}, \path{pauliCorrectA_unitary}, \path{pauliCorrectB_unitary}, \path{phaseFix_unitary}, \path{swapFlag_unitary}, \path{parityA_complete}, \path{parityB_complete}, \path{hadamardErase_complete}, \path{sum_star_inv_mul_inv}, \path{bellMeasureA_complete}, \path{bellMeasureB_complete}, \path{round1_complete}, \path{round2_complete}, \path{round3_complete}, \path{round4_complete}, \path{round5_complete}, \path{round6_unitary}, in \path{B0059/ZeroSwap/Operators.lean}, \path{B0059/ZeroSwap/Rounds.lean}
\item[\cref{prop:zs-one-copy}] \path{kSol}, \path{uSol}, \path{zmod2_add_add_self}, \path{zmod2_add_add_self'}, \path{zmod2_eq_add_of_add_eq}, \path{stdAddChar_two_mul_self}, \path{inv_sqrt_two_mul_self}, \path{round1_amp}, \path{round2_amp}, \path{outcome_case00}, \path{outcome_case01}, \path{outcome_case10}, \path{outcome_case11}, \path{outcome_sol}, \path{amp_eq_zero_of_ne_kSol_00}, \path{amp_eq_zero_of_ne_kSol_01}, \path{amp_eq_zero_of_ne_kSol_10}, \path{amp_eq_zero_of_ne_kSol_11}, \path{amp_product_eq_zero}, \path{card_res}, \path{outcome_scalar}, \path{outcome_single}, in \path{B0059/ZeroSwap/Outcome.lean}
\item[\cref{prop:zs-k-copies}] \path{OutcomeTuple}, \path{outcomeEquiv}, \path{LocK}, \path{krausPowA}, \path{krausPowB}, \path{ancK}, \path{ancK_injective}, \path{zeroSwap_protocol}, \path{card_outcome}, \path{norm_sum_outcomes}, \path{sqrt_pow_eq}, \path{outcome_k}, in \path{B0059/ZeroSwap/Protocol.lean}
\item[\cref{thm:zs-upper}] \path{zeroSwap_upper}, in \path{B0059/ZeroSwap/Protocol.lean}
\item[\cref{def:controlled-phase}] \path{Statements.Target}, \path{Statements.phase}, \path{Statements.controlledPhase}, \path{controlledPhase_unitary}, \path{star_phase_mul_self}, in \path{B0059/Statements/Main.lean}, \path{P0020/Corollaries.lean}, \path{B0059/ControlledPhase/Chars.lean}
\item[\cref{prop:not-clifford}] \path{not_isClifford_controlledPhase}, \path{IsClifford}, \path{pauli}, \path{pauli_apply}, \path{Qubit}, \path{bitOf}, \path{ofBits}, \path{encode}, \path{decode}, \path{ofBits_bitOf}, \path{bitOf_ofBits}, \path{bitsEquiv}, \path{phaseBits}, \path{reindex_controlledPhase}, \path{phaseBits_apply}, \path{wZero}, \path{wOne}, \path{encode_one}, \path{phase_of_val}, \path{phase_ne_zero}, in \path{P0020/Clifford.lean}
\item[\cref{lem:cp-moments}] \path{norm_sq_phase_expand}, \path{sum_sq_phase}, \path{fourth_moment}, \path{toZ4}, \path{ofZ4}, \path{coef}, \path{toZ4_cons}, \path{phase_eq}, \path{norm_phase}, \path{star_phase_mul_self}, \path{controlledPhase_apply}, \path{target_char_sum}, \path{sum_phase2}, \path{sum_phase4}, \path{exists_phase_rep}, \path{I_pow_val}, \path{norm_stdAddChar}, \path{star_stdAddChar}, \path{stdAddChar_sum}, \path{sum_stdAddChar_mul}, in \path{B0059/ControlledPhase/Moment.lean}, \path{B0059/ControlledPhase/Chars.lean}, \path{B0059/Basic/Chars.lean}
\item[\cref{prop:cp-witness-sep}] \path{traceFun}, \path{phaseFun}, \path{witness}, \path{diagHalf}, \path{phaseCoeffs}, \path{normA}, \path{normB}, \path{phaseOverlap}, \path{productTrace}, \path{traceFun_isSumLinear}, \path{isSumLinear_sum_entry}, \path{phaseFun_isSumLinear}, \path{witness_isSumLinear}, \path{traceFun_ad}, \path{phaseFun_ad}, \path{traceFun_controlledPhase}, \path{phaseFun_controlledPhase}, \path{witness_controlledPhase}, \path{kron_diag_sum}, \path{productTrace_ad}, \path{phaseOverlap_ad}, \path{witness_ad}, \path{norm_diagHalf_sq}, \path{sqNorm_diagHalf_le}, \path{phaseCoeffs_mul_sum}, \path{phase_star_sum}, \path{sum_norm_sub_sq}, \path{sum_sq_diag_le}, \path{sqNorm_phaseCoeffs_le}, \path{proj_bound}, \path{phaseOverlap_le}, \path{normA_nonneg}, \path{normB_nonneg}, \path{phaseOverlap_le_productTrace}, \path{abs_witness_ad_le}, \path{ad_matrixUnit_apply}, \path{norm_sum_mul_sq_le}, \path{trace_gram_kron}, \path{witness_sepStar}, in \path{B0059/ControlledPhase/Witness.lean}, \path{B0059/Basic/Matrix.lean}, \path{B0059/ControlledPhase/Separable.lean}
\item[\cref{def:cp-rounds}] \path{aliceRound1}, \path{bobRound2}, \path{aliceRound3}, in \path{B0059/ControlledPhase/Protocol.lean}
\item[\cref{lem:cp-rounds-complete}] \path{aliceRound1_complete}, \path{bobRound2_complete}, \path{aliceRound3_unitary}, \path{phase_outcome}, in \path{B0059/ControlledPhase/Protocol.lean}
\item[\cref{lem:alignment}] \path{exists_re_mul_stdAddChar_ge}, \path{exists_target_phase_aligned}, \path{stdAddChar_one_four}, in \path{B0059/ControlledPhase/Alignment.lean}, \path{B0059/Basic/Chars.lean}
\item[\cref{lem:four-bounds}] \path{le_of_four_bounds}, in \path{B0059/ControlledPhase/GramBound.lean}
\item[\cref{prop:gram-bound}] \path{quad_form_gram}, \path{sum_sq_inner_le_of_phase_bound}, in \path{B0059/ControlledPhase/GramBound.lean}
\item[\cref{prop:robust}] \path{normA_eq_gram}, \path{normB_eq_gram}, \path{diag_sq_le}, \path{diagHalf_diag_le}, \path{abs_phaseOverlap_sub_le}, \path{sum_normA_le}, \path{sum_normB_le}, \path{sum_abs_robustWitness_ad_le}, \path{gram_diag_re}, in \path{B0059/ControlledPhase/Robust.lean}, \path{B0059/Basic/Matrix.lean}
\item[\cref{prop:filler}] \path{isSignedLO_of_weights}, \path{isSignedLO_of_fintype}, \path{sum_sum_equivFin}, \path{sum_sub_sum_sqrt}, \path{sum_gram_sqrt}, \path{hasDecomposition_ad}, in \path{B0076/Kraus/LocalOperation.lean}
\item[\cref{prop:linear-maps}] \path{hasDecomposition_of_linear}, \path{polarization}, \path{single_eq_sum_ad}, \path{trace_gram_single_add_le}, \path{eq_sum_re_smul}, \path{map_finset_sum}, \path{hasDecomposition_of_sum_ad}, \path{eq_sum_single_of_linear}, in \path{B0076/Kraus/Polarization.lean}
\item[\cref{prop:sep-elementary}] \path{hasSum_trace_weights}, \path{hasDecomposition_head}, \path{exists_tail_decomposition}, \path{hasDecomposition_of_isSEPStar}, \path{ad_single_apply}, \path{norm_mul_norm_le_trace_gram}, \path{map_add_of_hasSum}, \path{map_smul_of_hasSum}, \path{map_conjTranspose_of_hasSum}, \path{smul_sum_ad_add}, \path{smul_sum_ad_smul}, \path{smul_sum_ad_conjTranspose}, in \path{B0076/Kraus/Separable.lean}
\item[\cref{thm:selection}] \path{exists_choice_posSemidef_sum}, \path{evalAt_ne_zero_of_roots_le}, \path{evalAt_ne_zero_perm_iff}, \path{exists_summand_root_bound_fin}, \path{isStable_detPoly}, \path{isRealMvPolynomial_detPoly}, \path{IsStable.prodOneSubPderiv}, \path{IsRealMvPolynomial.prodOneSubPderiv}, \path{mixedCharpoly}, \path{mixedCharpoly_roots_le}, \path{IsAboveRoots}, \path{barrier}, \path{barrier_step_ineq}, \path{IsAboveRoots.sub_pderiv}, \path{exists_summand_root_bound}, \path{posSemidef_of_mixedCharpoly_roots_le}, in \path{B0076/Selection.lean}, \path{B0076/Stable/Basic.lean}, \path{B0076/Stable/Evaluation.lean}, \path{B0076/MixedCharpoly/RootBound.lean}, \path{B0076/MixedCharpoly/Barrier.lean}, \path{B0076/MixedCharpoly/Interlacing.lean}, \path{B0076/MixedCharpoly/NormBound.lean}
\item[\cref{cor:partition}] \path{exists_partition_posSemidef}, \path{sub_kronecker}, in \path{B0076/Partition.lean}
\item[\cref{prop:sign-average}] \path{hasDecomposition_of_gram_le}, \path{boolSign}, \path{boolSign_mul_self}, \path{abs_boolSign}, \path{sum_boolSign_mul}, in \path{B0076/Kraus/SignAverage.lean}
\item[\cref{lem:partial-trace}] \path{posSemidef_sub_sum_weighted_gram_left}, \path{posSemidef_sub_sum_weighted_gram_right}, \path{partialTraceRight}, \path{partialTraceRight_kronecker}, \path{partialTraceRight_one}, \path{partialTraceRight_sum}, \path{hasSum_partialTraceRight}, in \path{B0076/Kraus/PartialTrace.lean}
\item[\cref{prop:partition-step}] \path{hasDecomposition_of_partition}, \path{posSemidef_fromBlocks_zero}, \path{posSemidef_of_fromBlocks_zero}, \path{trace_fromBlocks_zero}, \path{smul_one_sub_sum_fromBlocks}, \path{posSemidef_one_sub_sum_of_le}, \path{posSemidef_smul_one_sub_sum}, in \path{B0076/ProductBound.lean}
\item[\cref{prop:sep-linear}] \path{hasDecomposition_of_isSEPStar_le}, \path{hasDecomposition_sum_ad_le}, \path{posSemidef_one_sub_sum_div}, \path{trace_gram_rescale_le}, \path{smul_gram_rescale}, in \path{B0076/ProductBound.lean}
\item[\cref{prop:measure-prepare}] \path{measurePrepare}, \path{matrixUnit_gram}, \path{sum_matrixUnit_diag}, \path{sum_matrixUnit_gram}, \path{isLOCCChannel_of_isLOCC}, \path{measurePrepare_isLOCC}, \path{measurePrepare_isLOCCChannel}, \path{cost_locc_measurePrepare_le}, \path{diagWitness}, \path{diagWitness_isSumLinear}, \path{diagWitness_measurePrepare}, \path{diagWitness_ad}, \path{sum_sq_norm_col}, \path{col_bound}, \path{diag_bound}, \path{sum_reorder}, \path{diag_majorant}, \path{diagWitness_ad_sum}, \path{norm_real_mul_le}, \path{diagWitness_loStar}, \path{measurePrepare_lower}, \path{cost_loStar_measurePrepare_ge}, in \path{P0020Product/Measure.lean}
\item[\cref{cor:zs-regularised}] \path{loStar_zeroSwap_root_ge}, \path{locc_zeroSwap_root_le}, \path{tendsto_two_rpow_inv}, \path{cor_zeroSwap_regularised}, in \path{P0020Product/Corollaries.lean}
\item[\cref{def:locc-protocol}] \path{Statements.IsLOCC}, in \path{B0059/Statements/Main.lean}
\item[\cref{def:anc}] \path{Statements.embedAnc}, \path{Statements.traceAnc}, in \path{B0059/Statements/Main.lean}
\item[\cref{lem:locc-build}] \path{IsLOCC.ad_kron}, \path{IsLOCC.alice_round}, \path{IsLOCC.bob_round}, \path{isLOCC_threeRound}, \path{isLOCC_sixRound}, \path{ad_kron_ad}, in \path{B0059/Basic/LOCC.lean}, \path{B0059/Basic/Matrix.lean}
\item[\cref{lem:ancillas}] \path{IsLOCC.reindex}, \path{reindex_sum}, \path{reindex_ad'}, \path{reindex_one'}, \path{reindex_gram}, \path{finAnc}, \path{traceAnc_reindex}, \path{embedAnc_reindex}, \path{isLOCCChannel_of}, in \path{B0059/Basic/LOCC.lean}
\end{itemize}
\end{small}

\end{document}